\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=red!65!black,citecolor=blue!75!black,urlcolor=green!45!black]{hyperref}
\hypersetup{pdftitle={Joint Residue Laws and Zeros on Shifted Powers for the Almkvist--Zudilin Numbers},pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{introtheorem}{Theorem}

\theoremstyle{remark}

\title[Digital laws for the Almkvist--Zudilin numbers]{Joint Residue Laws and Zeros on Shifted Powers for the Almkvist--Zudilin Numbers}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}

\date{December 26, 2026. Developed from Hexagon 2612.08046v1}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\begin{abstract}
For the Almkvist--Zudilin numbers $a_n$, we determine the density of
$a_{3n}\equiv a_n\bmod M$ for every fixed positive modulus $M$.
We obtain a power-saving error in terms of the cutoff for any
progression intersected with finitely many rotation intervals, using the actual size of this intersection in the main term.
The frequencies, intervals and progression may all vary with the
cutoff. For fixed modulus even a sufficiently small constant times
$\log X/\log\log X$ rotation constraints are allowed. The argument identifies the local ratio groups and bounds
their character sums simultaneously in different bases.
For primes $p\ge5$, every nonzero linear relation between $a_{3n}$
and $a_n$ has at most three sufficiently late zeros on $n=cp^r+e$,
with the threshold independent of $c$ and of the relation. For the
equality itself we give a uniform bound when a bounded number of
signed digits is appended to an arbitrary leading block, in every
prime base. We exclude
every further solution with odd part below $2^{37}$, at every
binary height.
The question whether $a_{3n}=a_n$ has a solution $n>1$ remains open.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}\tableofcontents

\section{Introduction}
For $n\ge0$ let
\begin{equation}\label{dig:eq:Adelta-sum}
 a_n=A_\delta(n)=\sum_{0\le3j\le n}(-1)^j3^{n-3j}\frac{(n+j)!}{(n-3j)!(j!)^4}.
\end{equation}
The initial terms are $a_0=1$, $a_1=3$ and the recurrence is
\begin{equation}\label{dig:eq:Adelta-rec}
 (n+1)^3a_{n+1}=(2n+1)(7n^2+7n+3)a_n-81n^3a_{n-1}\quad(n\ge1)
\end{equation}
in the normalization of \cite[\S1.1]{Gorodetsky2023}.
Set $D(n)=a_{3n}-a_n$ for $n\ge1$. We have $a_3=27-24=3$.
\begin{conjecture}\label{dig:conj:ternary-unique}
The only positive integer satisfying $D(n)=0$ is $1$.
\end{conjecture}
\par\smallskip\noindent\textit{Numbering of companion proofs.}
The roman prefix in a reference identifies the supporting article
supplied with this text. Prefix III refers to \emph{Small Almkvist--Zudilin Coefficients, Moving Indices and Isolated Equalities}. Prefix IV refers to \emph{Dense fibres and uniform pole counts for the Almkvist--Zudilin numbers}. Unprefixed references are local.

Every fixed list of congruences admits many candidates for the
equality. How are those candidates distributed if the index also
has to satisfy real phase conditions? A second question asks how
many actual equalities can occur if some blocks of digits are
specified and others vary without bound. The two questions have
different answers. They require different uses of the arithmetic of
the same coefficients.

Throughout, $p$ denotes a prime, $v_p$ is the valuation with
$v_p(p)=1$ and $v_p(0)=+\infty$, and $s_p(n)$ denotes the sum of
the ordinary base-$p$ digits of $n\ge0$. Put $D(0)=0$.
The fractional part of a real number $x$ is $\{x\}$.
For a fixed integer $M\ge1$, write $k_p=v_p(M)$ and set
\[
 \mathcal Z_p=\{0\le j<p:p\mid a_j\},\qquad
 \mathcal P(M)=\{p:p\mid M,\ \mathcal Z_p=\varnothing\}.
\]
At $p\in\mathcal P(M)$ all $a_n$ are units by the Lucas property
in the proof of Proposition~\ref{prop:lucas}. In particular $3\notin\mathcal P(M)$.
For every such $p$ and $k\ge1$ define
\[
 U_{p,k}(n)=a_{3n}/a_n\bmod p^k,\qquad
 G_{p,k}=\langle U_{p,k}(n):n\ge0\rangle\subseteq(\mathbb Z/p^k\mathbb Z)^\times.
\]
Put $\gamma(M)=\prod_{p\in\mathcal P(M)}|G_{p,k_p}|^{-1}$.
An empty product is one. Choose $g=(g_p)_{p\in\mathcal P(M)}$ with
$g_p\in G_{p,k_p}$. Write $\mathcal E(M,g)$ for the nonnegative
integers $n$ satisfying $U_{p,k_p}(n)=g_p$ at these primes and
$p^{k_p}\mid D(n)$ for all remaining $p\mid M$. Taking every
$g_p=1$ gives precisely $M\mid D(n)$.

\begin{introtheorem}[Simultaneous residue law]\label{intro:joint}
There is a $\delta_M>0$ depending only on $M$ with the following
property. For integers $X\ge2$, $d\ge0$, $b\ge1$, $a\in\mathbb Z$,
real numbers $\beta_j,\eta_j$ and intervals $J_j\subseteq[0,1)$ put
\[
 \mathcal S=\{n\in\mathbb Z:0\le n<X,\ n\equiv a\bmod b,\ 
   \{\beta_jn+\eta_j\}\in J_j\ (1\le j\le d)\}.
\]
Then, uniformly in $g$ and in all the parameters of $\mathcal S$,
\[
 \#(\mathcal S\cap\mathcal E(M,g))
       =\gamma(M)\#\mathcal S+O_{M,d}(X^{1-\delta_M}).
\]
For fixed parameters with $1,\beta_1,\ldots,\beta_d$ linearly
independent over $\mathbb Q$, the relative natural density in the
progression is $\gamma(M)\prod_j|J_j|$.
\end{introtheorem}

Corollary~\ref{cor:growing} keeps track of the dependence on $d$
and permits $d$ to grow with $X$. Here relative natural density means the limiting proportion among
positive members of the progression up to the same cutoff. The
absolute error in Theorem~\ref{intro:joint} can exceed the main term
for small sets. The count $\#\mathcal S$ retains all rational
relations among frequencies. In particular, there is no uniform
replacement of this count by $X\prod_j|J_j|/b$.
For $k\ge1$ we obtain
\[
 \gamma(2^k)=2^{-\max(0,k-3)},\qquad
 \gamma(5^k)=1/(2\cdot5^{k-1}),\qquad
 \gamma(7^k)=1/(3\cdot7^{k-1}).
\]
Corollary~\ref{cor:joint-local-primes} gives the general odd factor.
Theorem~\ref{thm:joint-local} also permits a normalized ternary
condition at fixed precision in the qualitative density statement.

\begin{introtheorem}[Zeros on shifted powers]\label{intro:orbit}
Fix an integer $e$ and $p\ge5$. There exists $r_0(p,e)$ such that
for every positive integer $c$ and every
$(\lambda,\mu)\in\mathbb Q_p^2\setminus\{(0,0)\}$ there are at most
three integer exponents $r\ge r_0(p,e)$ satisfying
\[
 n=cp^r+e\ge1,\qquad \lambda a_{3n}+\mu a_n=0.
\]
If $e\notin\{0,-1\}$ the threshold can be taken independent of $p$.
For $e=1$ one can take $r_0=2$ for every prime $p\ge5$.
\end{introtheorem}

\begin{introtheorem}[A free leading block]\label{intro:prefix}
For every prime $p$, finite alphabet $\mathcal A\subseteq\mathbb Z$
and integer $w\ge0$, the number of distinct positive zeros of $D$
of the form
\[
 N=mp^r+\sum_{i=1}^{v}d_i p^{r_i},\qquad
 0\le v\le w,\quad d_i\in\mathcal A,\quad
 0\le r_i\le r,\quad r_i,r\in\mathbb Z
\]
is bounded independently of the positive integer $m$. At $p=3$
this number is at most one for every sufficiently large $m$.
\end{introtheorem}

\begin{introtheorem}[Binary separation and exclusions]\label{intro:binary}
For every odd $m\ge1$ and integers $0\le i<j$,
\[
 v_2\left(\frac{a_{3\cdot2^jm}}{a_{2^jm}}
         -\frac{a_{3\cdot2^im}}{a_{2^im}}\right)=3i+4.
\]
There is at most one positive solution of $D(n)=0$ for each odd part.
Every such solution $n>1$ has odd part at least $2^{37}$, and its
binary expansion has at least ten ones in at least five maximal runs.
\end{introtheorem}

\subsection{Relation to earlier work}
The public preprint \cite{PublicDigital} contains the binary
separation argument, the exclusion below odd part $2^{20}$ and
the first gap tests. We retain the arguments needed for the stronger
exclusions and distinguish them from the joint distribution and
uniform orbit results. The cube calculation is related to
\cite{CompanionBinary}. We keep the two additional bits in
\eqref{eq:dyadic-extra} to distinguish odd multipliers. We use
the Laurent representation of Gorodetsky \cite{Gorodetsky2023},
the congruences of Mellit and Vlasenko \cite{MVdyadic} and the
supercongruence of Alinquant and Osburn \cite{AlinquantOsburn}.
For the first interaction of two digits the higher congruence
used below is recorded in \cite{LiuHeight}.

The analytic transfers of \cite{MatrixPrior} include the
adjacent-state construction for this row at $p\ge5$, and \cite{DigitalPrior}
counts seeds whose scalar or shifted state survives at fixed precision.
We make no priority claim for these ingredients. The event studied here
is equality of two residues or a prescribed ratio at a dilation,
jointly over the prime factors of a modulus.
Our use of analytic matrices is confined to the adjacent pair
$(a_n,a_{n-1})$ and its evaluations at specific shifts and dilations.
We include the construction needed at this row for completeness.
The quantitative questions here involve the ratio at $3n$ and $n$,
its residue group, and the number of zeros as the digit positions
vary. They do not require reconstructing Iwasawa invariants or
interpolating cyclotomic weights. In particular, the joint residue
law is independent of the analytic matrix construction.

Kropf and Wagner \cite{KropfWagner} study digit functions whose
values factor across a sufficiently long gap of zeros. Here an
inserted block contributes its stabilized ratio $U_{p,k}(p^k w)$.
We prove the finite-window formula, generation of the local groups
and the required cancellation directly.

\subsection{Inputs for the zero exclusions}
We specify the auxiliary results used below, with their proofs
located by the references. The distribution estimate of
Theorem~\ref{intro:joint} uses none of the following sparsity
or exclusion estimates.
\begin{itemize}
\item We use $|a_j|=O(9^j)$ from \textup{(III.5)}
and the bound $O(1+\log\log(3X))$ for the number of
$1\le j\le X$ with $|a_j|\le9^j j^{-82}$, and separately for
the zeros of $D$, from Theorem~\textup{III.2.1}.
The same estimate holds for $|a_{3n}|\le C|a_n|$ at any fixed
$C>0$ by that theorem.
Theorem~\textup{III.3.2} rules out
$1<n\le10^{10000000}$ with $D(n)=0$.
\item Among zeros greater than one there are at most two in
$[X,X^{1.084}]$ for $X>1$ by Corollary~\textup{III.4.5}.
For two zeros $1<N_1<N_2$ put $q_i=6N_i+1$.
Then $q_2/q_1>7/2$ by the separation argument in
Theorem~\textup{III.4.1}. For any integer $A>1$,
$|q_2-Aq_1|\le A\sqrt{q_1}$ implies $A>q_1^{0.0105}$
by Corollary~\textup{III.4.6}.
\item At three, a zero $n=3^sm>1$ with $3\nmid m$ satisfies
$3^{3^s}<4m$ by Corollary~\textup{IV.4.5}.
Theorem~\textup{IV.4.1} gives finiteness for boundedly
many signed powers of three. For fixed $e\in\mathbb Z$ there
are constants $d_e,C_e$ such that when $s$ is sufficiently
large and $D(3^su+e)=0$ with $u>0$ and $3\nmid u$, some
$1\le j\le u$ satisfies
\[
 E=v_3(4u-j)\ge j3^s-3\ell-d_e(s-1)-C_e,
 \qquad \ell=\lfloor\log_3j\rfloor.
\]
All balanced ternary digits of $u$ from position $\ell+1$ to
$E-1$ are nonzero by Corollary~\textup{IV.4.2}.
Balanced digits are in $\{-1,0,1\}$ starting at position zero.
We use also the bound of $1506$ on their nonzero count from below
for any zero greater than one, from Corollary~\textup{IV.6.6}.
\end{itemize}

\section*{Proof strategy and dependencies}
The Laurent polynomial has only the origin as an interior lattice
point of its Newton polytope. This gives a digit factorization
for unit coefficients, and a lower bound on the valuation when
some digits force divisibility. For the units, isolated blocks
force cancellation for every nontrivial character. Periodic
correlations separate the prime bases. A rational approximation
over the finite range of summation treats the rotation intervals.

For the orbit bound, eliminating auxiliary moments gives an
integral matrix for the pair of adjacent coefficients. We compare
four interpolated coordinates by their initial independent
coefficients. For several gaps a uniform bound on the number of
systems of linear equations for their lengths combines with the
sparsity estimates. At three, long strings of nonzero balanced
digits replace the matrix argument. For binary exclusions the
normalized doubling increment separates the heights. Products
permit exact arithmetic even at very large indices.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 box/.style={draw,rounded corners=2pt,align=center,text width=3.2cm,
    minimum height=12mm,inner sep=3pt,font=\footnotesize},
 resultnode/.style={box,fill=black!5,thick},
 arr/.style={-{Stealth[length=1.8mm]}},
 ext/.style={arr,dashed,blue!65!black},
 fin/.style={arr,line width=.85pt,black!65}]
\node[box] (mv) at (0,0) {Constant terms\\\cite{Gorodetsky2023,MVdyadic}};
\node[box] (tr) at (4,0) {Adjacent transfer\\Theorem~\ref{thm:autotransfer}};
\node[box] (gp) at (8,0) {Sparsity and shifts\\inputs in \S1};
\node[box] (cu) at (12,0) {Signed cubes\\\cite{Gorodetsky2023}};
\node[box] (fo) at (0,-2) {Character sums\\Lemma~\ref{lem:dig-power}};
\node[box] (mi) at (4,-2) {Initial minors\\Theorem~\ref{thm:three-orbit-heights}};
\node[box] (sl) at (8,-2) {Affine slices\\Lemma~\ref{lem:uniform-slices}};
\node[box] (db) at (12,-2) {Doubling law\\Theorem~\ref{thm:dyadic-all}};
\node[resultnode] (A) at (0,-4) {Theorem~\ref{intro:joint}\\Joint distribution};
\node[resultnode] (B) at (4,-4) {Theorem~\ref{intro:orbit}\\Shifted powers};
\node[resultnode] (C) at (8,-4) {Theorem~\ref{intro:prefix}\\Leading blocks};
\node[resultnode] (D) at (12,-4) {Theorem~\ref{intro:binary}\\Odd parts and runs};
\draw[ext](mv)--(fo);
\draw[arr](tr)--(mi);
\draw[arr](tr.south east)--(sl.north west);
\draw[ext](cu)--(db);
\draw[ext](gp.south east)--++(.3,-.3) |- ([yshift=3mm]C.east);
\draw[fin](fo)--(A);
\draw[fin](mi)--(B);
\draw[fin](sl)--(C);
\draw[fin](db)--(D);
\end{tikzpicture}
\caption{Dashed arrows indicate external inputs, thin arrows
intermediate arguments and heavy arrows the final deductions.
The odd-part exclusion also uses the finite range bound in the
introduction.}
\label{fig:digit-dependencies}
\end{figure}

Theorem~\ref{intro:joint} is proved in
Section~\ref{sec:rotation-law}. Theorem~\ref{intro:orbit} follows
from Theorem~\ref{thm:three-orbit-heights} and
Corollary~\ref{cor:orbit-one}. Theorem~\ref{intro:prefix} is
Theorem~\ref{thm:uniform-prefix}. For Theorem~\ref{intro:binary}
take $b=3,d=1$ in Theorem~\ref{thm:dyadic-ratios} and apply
Theorems~\ref{thm:weight-nine} and~\ref{thm:odd37}.

\section{Separation along binary dilations}\label{sec:dyadic-all}
Here $v=v_2$ with $v(0)=+\infty$, and congruences between rational numbers
with odd denominators take place in $\mathbb Z_2$. We prove a uniform
separation result by reducing three normalized combinatorial sums to
fixed finite tables. Equality of two consecutive tables as functions of the remaining digits permits induction to every height.

\begin{theorem}\label{thm:dyadic-all}
For each odd $m\ge1$ and $j\ge2$,
\begin{equation}\label{eq:dyadic-extra}
 \frac{a_{2^j m}-a_{2^{j-1}m}}{2^{3j-1}}\equiv 5+2m\pmod8 .
\end{equation}
For $1\le i<j$ one has
\begin{equation}\label{eq:dyadic-all}
 v\big(D(2^jm)-D(2^im)\big)=3i+4 .
\end{equation}
Thus at most one even positive solution of $a_{3n}=a_n$ has a given
odd part. For every fixed odd $m$, the valuations $v(D(2^i m))$
are eventually either constant and finite or exactly $3i+4$.
\end{theorem}

We first set up a cube expansion. For $n\ge1$ use $4$ by $4$
nonnegative integer arrays $X$ with zero diagonal and every row and
column sum equal to $n$. Define
\[
 W_n(X)=\frac{(n!)^4}{\prod_{i\ne j}x_{ij}!},\qquad
 \sigma(X)=\prod_{i\ne j}\sigma_{ij}^{x_{ij}},\qquad
 (\sigma_{ij})=\begin{pmatrix}
 0&1&-1&1\\1&0&1&1\\1&1&0&-1\\-1&1&1&0
 \end{pmatrix}.
\]
By the Laurent polynomial for $(\delta)$ in
\cite[Proposition~3.3]{Gorodetsky2023},
$a_n=\sum_X W_n(X)\sigma(X)$. Indeed, expanding the four row
factors $\sum_{j\ne i}\sigma_{ij}z_j$ to power $n$ and extracting
$\prod_j z_j^n$ gives exactly this sum. After $z_4=1$ it is the
constant term of the $n$th power of
\[
 \Lambda(z_1,z_2,z_3)=(z_2-z_3+1)(z_1+z_3+1)(z_1+z_2-1)(-z_1+z_2+z_3)/(z_1z_2z_3).
\]
The missing fourth column condition follows by total degree.
The unsigned weight is also the product of the column multinomials.
Marking an entry $x$ in a row multiplies its multinomial by $x/n$
and yields an integer by decrementing that entry and the margin.
The same rule applies in a column. In particular entries marked in
distinct columns can be used simultaneously.

For even $n$, regard the positions of odd entries as edges of the
bipartite graph on the rows and columns. Their degrees are zero or
two, so they form disjoint cycles. With two active rows the support
is one of the six squares. With three active rows the omitted row and
column uniquely determine a six-cycle, since the missing positions
in the remaining $3$ by $3$ array form a permutation containing all
the forbidden diagonal positions. Call it aligned if the omitted
labels agree. The four aligned and twelve unaligned supports are
each transitive under simultaneous permutations, as are the squares.
All square signs are negative. On an aligned six-cycle the sign is
negative, and on an unaligned one it is positive. For instance these
last two products are obtained by omitting $(1,1)$ and $(1,2)$,
respectively. To see invariance, the quotients of permuted and original
signs have product one around every square. The six squares span the
cycle space, since the graph is the cube and any five faces are
independent in its five-dimensional cycle space over $\mathbb F_2$.
Indeed an edge belongs to two faces and the dual graph is connected.
Write $F(n)$ and $B(n)$ for the unsigned sums over arrays with
one \emph{prescribed} square or one prescribed unaligned six-cycle,
respectively. A support with $h$ active rows has each weight divisible
by $2^{h v(n)}$, by marking an odd entry in each active row.

\subsection{Reduction of the doubling increment}
For a row with entries $A,B,C$ summing to $n$ put
$\epsilon=(-1)^{AB+BC+CA}$ and let $1+u$ be $\epsilon$ times the ratio
of its doubled to its original multinomial. Write $\sum_{\rm cyc}$ for
the three cyclic orders of $A,B,C$. Set
\[
 J(A,B,C)=-n(AB+BC+CA)+ABC+
 2\sum_{\rm cyc}BC(n-A)\,{\bf1}_{\,4\mid A,\ B,C\ {\rm odd}}.
\]
Define $L(n)=n^{-3}\sum_X W_n(X)J(x_{12},x_{13},x_{14})$.
This is integral by marking entries in different columns.

\begin{lemma}\label{lem:dyadic-row}
For $s=v(n)\ge5$, $u\in4\mathbb Z_2$ and
\[
 W_n(X)\big(u-2J(A,B,C)\big)\in 2^{3s+3}\mathbb Z_2 .
\]
In particular $v(W_n(X)u)\ge3s+1$.
\end{lemma}
\begin{proof}
For all integers $k$ use the definitions
\[
 G(0)=1,\qquad G(k+1)=(2k+1)G(k),\qquad
 H(k)=(-1)^{k(k-1)/2}G(k).
\]
Then $H(-k)=H(k)^{-1}$, by pairing the
negative factors, and
$R(x,y)=H(x+y)/(H(x)H(y))$ is the signed doubling ratio for
$\binom{x+y}{x}$ with sign $(-1)^{xy}$ for nonnegative $x,y$.
It is symmetric in $x,y,-x-y$, and negating the triple inverts it.

For even $x,y$ we claim
\[
 R(x,y)-1\equiv -2xy(x+y)\pmod{8xy(x+y)\mathbb Z_2},
\]
with equality to zero when a factor vanishes. Otherwise we may take
$x>0$, $v(x)=v(x+y)=b\ge1$, $v(y)>b$, by the triple symmetries.
Indeed inversion negates the linear term to the stated precision.
Pairing opposite ends of the product gives
\[
 R(x,y)=\prod_{k=1}^x\left(1+\frac{2y}{2k-1}\right)
 =\prod_{\substack{0<i<x\\i\ {\rm odd}}}
 \left(1+\frac{4y(x+y)}{i(2x-i)}\right).
\]
Modulo $2^{b+1}$ the reciprocal sum in the last product is
$-\sum_{i<x,\ i\ {\rm odd}}i^{-2}\equiv-x/2$. Indeed the squares
of odd integers depend modulo $2^{b+1}$ only on their classes
modulo $2^b$, inversion permutes the units, and the sum of the
first $x/2$ odd squares is $(x/2)(x^2-1)/3\equiv x/2$ at that
precision. Products of two corrections have valuation at least
$4+2v(y)+2b\ge3+v(xy(x+y))$. This proves the claim.
For odd positive $B,C$ let $h=B+C$. The alternative pair $(B,-h)$
gives
\[
 R(B,C)=\prod_{k=1}^{B}\left(1-\frac{2h}{2k-1}\right)
 \equiv 1-2h\pmod{8h\mathbb Z_2},
\]
because the alternating residues of $(2k-1)^{-1}$ modulo four sum
to one and $4h^2$ is divisible by $8h$.

Take $A$ even and, if any entries are odd, take $B,C$ odd.
Then $1+u=R(A,B+C)R(B,C)$. Both ratios are one modulo four.
Each of $W_n A(B+C)n$ and $W_n BC(B+C)$ is divisible by $n^3$
by expanding $B+C=n-A$ in the second expression and using column
marks. When $B,C$ are odd, $W_n(B+C)$ has the same divisibility
at two. These bounds also discard the product of the two corrections
at precision $3s+3$ after multiplication by $W_n$.
The even-pair formula in both places gives
$-2(A(B+C)n+BC(B+C))=-2n(AB+BC+CA)+2ABC$.
For $B,C$ odd the adjustment is $2(BC-1)(B+C)$.
Modulo four, $BC-1$ is zero for $B\equiv C\bmod4$ and equals
$2BC$ otherwise. This second case is exactly $4\mid A$. The
claimed formula follows.
\end{proof}

\begin{lemma}\label{lem:dyadic-decomp}
For $n$ with $s=v(n)\ge5$ one has
\[
 a_{2n}-a_n\equiv12F(n)-24B(n)-6F(2n)+8n^3L(n)
             \pmod{2^{3s+5}} .
\]
\end{lemma}
\begin{proof}
In the fine array of margin $2n$, terms containing an odd entry
contribute $-6F(2n)$ to this precision. Six-cycles occur in multiples
of four with weights divisible by $2^{3s+3}$, and four active rows
give $2^{4s+4}$. For the all-even arrays $2X$ write $E=\prod_i\epsilon_i$
over the original rows, so their weights are $W_n(X)E\prod_i(1+u_i)$.
Here $E=(-1)^h$ for $h$ active rows. The part
$W_n(X)(E-\sigma(X))$ sums to $12F(n)-24B(n)$ at the required
precision by the support signs and $4s\ge3s+5$.

The four linear sums are equal, by permutations. The factor $E$
can be dropped in their sum, since $E=-1$ forces three active rows,
$2^{3s}\mid W_n$ and $4\mid u_i$. The row lemma then yields
$4\cdot2n^3L(n)$. Terms of degree at least three have valuation at
least $3s+1+4$. The six pair sums are equal, so it suffices to
verify divisibility by $2^{3s+4}$ for a fixed pair $i,j$.
By the row lemma a term could fail only if $v(u_i)=v(u_j)=2$
and $v(W_n)=3s-1$. The even-pair formula shows that an all-even
row cannot give valuation two. Thus just these two rows are active.
In either row the even entry has valuation one, because the odd-pair
formula requires $v(B+C)=1$. Those two even entries lie in the two
columns labelled $i,j$, which therefore require contributions of
valuation one from the inactive rows. At least one inactive row
has such an entry. Its multinomial has valuation at least $s-1$,
and each active row already contributes at least $s$. Consequently
exactly one inactive row contains an entry of valuation one.
Swapping the two inactive labels on both sides pairs these exceptional
terms without fixed points and preserves their values. This supplies
the last factor of two.
\end{proof}

\subsection{Two small polynomial tables}
We show, for $16\mid n$, that
\begin{equation}\label{eq:dyadic-marked}
 L(2n)\equiv L(n),\qquad
 \frac{B(2n)}{(2n)^3}\equiv\frac{B(n)}{n^3}\pmod4 .
\end{equation}
In the polynomial ring over $\mathbb Z/4\mathbb Z$ on $x_1,\ldots,x_4$
write $P_i=\sum_{j\ne i}x_j$, $P=\prod_{i=1}^4P_i$ and
$M_i=P_i-x_1$ for $i=2,3,4$. Write $[n]$ for the coefficient
of $\prod_i x_i^n$. For both quantities at $8\mid n$ we use the form
$[n]P^{n-8}T$ with a fixed polynomial $T$.

First use the four column multinomials, so the variables record row
sums. The term $ABC/n^3$ marks $x_1$ in columns $2,3,4$, and $AB/n^2$
marks it in columns $2,3$. The corresponding formula including the
other terms is
\[
 T_L=P^7P_1x_1^2(x_1-P_2-P_3-P_4)
 +2P^4x_1^2P_1^4\sum_{(i,j,k)} M_i^4 M_j M_k P_j^2P_k^2 ,
\]
where $(i,j,k)$ runs over the cyclic orders of $2,3,4$.
For the second part work modulo two before multiplying by two. Mark
the complement of $x_1$ in column $i$, and $x_1$ in both other
columns $j,k$. The remaining $P_i^{n-1}$ must have $x_1$-degree
divisible by four, and the degrees in $P_j^{n-1},P_k^{n-1}$ must be
even. Splitting off the common power $n-4$, whose degrees are
multiples of four modulo two, turns the three remaining cubes into
$M_i^3,M_jP_j^2,M_kP_k^2$. Including the marks proves the formula.

For $B$ use the rows, with omitted labels $(1,2)$. Mark one
alternating matching of odd entries. The triples (row, marked column,
other odd column) are
\[
 \mathcal I=\{(2,3,4),(3,4,1),(4,1,3)\}.
\]
In the row $i$ of a triple $(i,j,k)$ let $T_{ijk}$ be obtained from
$P_i^7$ by retaining exactly the monomials with even exponent $u$
of $x_j$ and odd exponent of $x_k$, and multiplying their
coefficients by $(-1)^{u/2}$. Then
\[
 T_B=P_1^8\prod_{(i,j,k)\in\mathcal I}x_j T_{ijk}.
\]
Indeed the valuation-normalized weight $W_n/n^3$ removes one
factor $n$ per marked row, leaving the inverse of each original odd
entry. The inverse of $u+1$ modulo four is $(-1)^{u/2}$.
All exponents in $P_i^{n-8}$ are multiples of four modulo four
in the sense that coefficients at other exponents vanish. This follows
from $P_i^8\equiv P_i(x_1^4,\ldots,x_4^4)^2\bmod4$ by two
successive squarings. By the same argument, every first-row term with
an odd entry has coefficient zero modulo four.

Let $\mathcal C$ delete terms with an odd exponent and halve all
remaining exponents. If $4\mid u$ then
$P^u\equiv P(x_1^2,\ldots,x_4^2)^{u/2}\bmod4$ by squaring the
modulo-two identity. Starting from $[n]P^{n-8}T$, two such extractions
at $8\mid n$ therefore give $[n/4]P^{n/4-2}\mathcal C^2T$.
At $16\mid n$ a third gives
$[n/8]P^{n/8-2}\mathcal C(P^2\mathcal C^2T)$. For each of these
two starting polynomials the following table records the numbers
of coefficients $1,2,3$ modulo four. The last column is the number
of nonzero coefficients in the difference of the last two polynomials.
\[
\begin{array}{c|c|c|c|c}
 &\mathcal CT&\mathcal C^2T&\mathcal C(P^2\mathcal C^2T)&
 \text{difference}\\\hline
 T_L&(0,282,0)&(0,48,0)&(0,48,0)&0\\
 T_B&(133,115,98)&(4,11,23)&(4,11,23)&0
\end{array}
\]
These are finite polynomial identities. To reproduce them keep the
four exponents as a key, add keys and multiply coefficients in every
product, and collect equal keys modulo four. Apply the stated filter
and compare all keys, including those appearing in only one polynomial.
The file \texttt{mark.py} performs these operations. Applying the third
extraction at $2n$ and the second at $n$ proves \eqref{eq:dyadic-marked}.

\subsection{The square mass as a finite sum with periodic coefficients}
We next prove
\begin{equation}\label{eq:dyadic-face-stable}
 \frac{2F(2n)}{(2n)^3}\equiv\frac{2F(n)}{n^3}\pmod {16}
 \qquad(128\mid n).
\end{equation}
Use rows 1 and 2 and columns 3 and 4 for the odd square.
Write $2a,2b$ for its row margins and $2c,2d$ for its column margins,
ordering the other two rows and columns so the opposite block has
row margins $2c,2d$ and column margins $2a,2b$. Each remaining
connector has size $n$ minus the corresponding margin.
Here $l=a+b=c+d$ and all four numbers $a,b,c,d$ are positive
and at most $n/2$. Put
\[
 O(a,b,c)=\sum_{j\ {\rm odd}}\binom{2a}j\binom{2b}{2c-j}.
\]
The summand for the four margins in $F(n)$ is
\[
 \prod_{u\in(a,b,c,d)}\binom n{2u}\ \cdot
 O(a,b,c)\left(\binom{2l}{2a}-O(c,d,a)\right),
\]
with multiplicities in the product. This follows by first choosing
the connectors, and then the entries of each $2$ by $2$ block.
The term involving the product of the two odd sums has four active
rows. Its weight is divisible by $2^{4v(n)}$, hence after multiplication
by $2/n^3$ it vanishes modulo sixteen for $v(n)\ge3$.

Extract $x^{2c}$ after expanding each $(1+x)^{2a}$ as
$(1+x^2+2x)^a$ and likewise for $b$. In each factor the number
of chosen terms $2x$ must be odd, and their total is $2j$. We obtain
\[
 O(a,b,c)=4ab\sum_{1\le j\le l/2}4^{j-1}B_j(c,d)t_j(a,b),
 \qquad B_j(c,d)=\binom{l-2j}{c-j},
\]
\[
 t_j(a,b)=\sum_{\substack{1\le u<2j\\u\ {\rm odd}}}
 \frac{\binom{a-1}{u-1}\binom{b-1}{2j-u-1}}{u(2j-u)}
 \in\mathbb Z_2 .
\]
Take any binomial with negative upper or lower entry to be zero.
Marking $2a,2b,2c$ now turns the contribution to $2F(n)/n^3$ into
\begin{equation}\label{eq:dyadic-face-six}
 \binom{n-1}{2a-1}\binom{n-1}{2b-1}
 \binom{n-1}{2c-1}\binom n{2d}\binom{2l}{2a}\,
 4^{j-1}t_j(a,b)\frac{B_j(c,d)}{c}.
\end{equation}

For $j\ge4$, interchange $c,d$ before marking if necessary to take
$h=v(c)\le v(d)$. Let $b_j=\lceil\log_2 j\rceil$. If $h>b_j$,
adding $c-j$ to $d-j$ has at least $h-b_j$ binary carries,
since in both numbers the digits from $b_j$ through $h-1$ are one.
The digit-sum formula for factorials therefore gives
$v(B_j)\ge\max(0,h-b_j)$ whenever the term is nonzero. Thus the
valuation from $4^{j-1}B_j/c$ is at least $2j-2-b_j\ge4$.
This deletes all $j\ge4$ at the required precision.

For $1\le j\le3$ the following two cases remove any unbounded
division. Apply them separately for each $j$.
\begin{enumerate}
\item If $2^j\nmid c$, use \eqref{eq:dyadic-face-six}. Give it
multiplicity two when $2^j\mid d$ and one otherwise. This accounts
for the omitted case $2^j\mid c$, $2^j\nmid d$ by symmetry before
marking. Since $v(c)\le j-1$, first cancel the necessary power
of two from $4^{j-1}$, then invert the odd part of $c$.
\item If $2^j$ divides both, replace $B_j/c$ by
\[
 \binom{l-j}c\,
 \frac{\prod_{i=1}^{j-1}(c-i)}{\prod_{i=j}^{2j-1}(l-i)} .
\]
This follows by factorial cancellation. The denominator has
valuation $0,1,2$ for $j=1,2,3$, respectively, and the factor
$4^{j-1}$ again cancels all powers of two.
\end{enumerate}
The computed weights, excluding the six binomial factors, depend
modulo sixteen only on $a,b,c,d$ modulo sixteen. Indeed the loss
to division is at most $j-1$, so the residual power of two is at
least $j-1$. Dividing a known residue by $2^{j-1}$ retains
$4-(j-1)$ bits. The required binomials in $t_j$ have lower index
at most $2j-2$. By Vandermonde's convolution, changing the upper
index by sixteen changes such a binomial by a multiple of
$2^{4-(j-1)}$, since $v\binom{16}u=4-v(u)$ for $1\le u\le4$
and $v(u)\le j-1$ for $u\le2j-2$.
Consequently all removable quotients can be computed from least
nonnegative representatives, interpreting $\binom{-1}u=(-1)^u$
only in the polynomial defining $t_j$ when a representative is zero.
The ranges can be extended to $a,b,c\ge0$, with $d=a+b-c$.
Zero $a,b,c$ are killed by the first three binomials and negative
$d$ by the fourth. At $d=0$ the sixth binomial vanishes in both cases.

\subsection{A fixed table for the square}
For an integer $t$ put $f(t)=\prod_{1\le i\le t\bmod16,\ i\ {\rm odd}}i$
in $\mathbb Z/16\mathbb Z$, using least nonnegative residues. A complete
block of eight odd factors has product one modulo sixteen. Define
\[
 \phi(U,V)=\frac{f(U)}{f(V)f(U-V)}
 \begin{cases}
 U-V+1&U\ {\rm even},\ V\ {\rm odd},\\
 1&\text{otherwise}.
 \end{cases}
\]
Separating even and odd factorial factors gives
\[
 \binom UV\equiv\phi(U,V)
 \binom{\lfloor U/2\rfloor}{\lfloor V/2\rfloor}\pmod{16}.
\]
In the exceptional parity case there is one fewer even factor in
the two denominator factorials, producing $U-V+1$. The identity
also holds under our zero convention. If $V>U\ge0$ and the reduced
binomial is nonzero, then $U$ is even and $V=U+1$, and the multiplier
is zero.

We describe the entire table calculation so that it can be checked
with modular integer arithmetic. Write
\[
 \mathcal V(t,a,b,c)=(t,a,t,b,t,c,t,a+b-c,a+b,a,a+b,c).
\]
A state is a vector $w$ of twelve integer shifts with a coefficient
table $q_w(a,b,c)$ indexed by three residues modulo sixteen. It represents
the sum over nonnegative $a,b,c$ of this coefficient times the product
of the six binomials whose successive upper and lower entries are
$\mathcal V(t,a,b,c)+w$. The orders are always finite by the first
three binomials. To initialize at $t=n/2$, assume $16\mid n$ and
halve the first five binomials of \eqref{eq:dyadic-face-six} once.
Each shift vector is
\[
 (-1,-1,-1,-1,-1,-1,0,0,0,0,\alpha,\beta),
 \qquad
 (\alpha,\beta)=(-2j,-j)\ \text{or}\ (-j,0),
\]
according to the two cases just described. Multiply the corresponding
weights, set to zero off their prescribed residue classes, by
\[
 \phi(-1,2a-1)\phi(-1,2b-1)\phi(-1,2c-1)
 \phi(0,2d)\phi(2l,2a).
\]
Denote this list of tables by $Z_0$.

For $16\mid t$ a single transition replaces $t$ by $t/2$.
Start empty output tables. For each input state $w$ and each
$\eta\in\{0,1\}^3$ use the output shift
$w'=\lfloor(\mathcal V(0,\eta)+w)/2\rfloor$ componentwise.
For each $x\in\{0,\ldots,7\}^3$ put $y=2x+\eta$ and
$z=\mathcal V(0,y)+w$, and add
\[
         q_w(y)\prod_{i=1}^6\phi(z_{2i-1},z_{2i})
\]
to the entry $x$ at $w'$ modulo sixteen. Here the three-vector
argument abbreviates the last three scalar arguments of $\mathcal V$.
Repeat the resulting data periodically with period eight in each
coordinate to fill all sixteen residues, and drop zero tables.
This rule is exactly the partition of the three summation indices by
parity, followed by the displayed binomial identity. In particular
it holds for all higher digits of $t$.

Writing $Z_i$ for the list after $i$ transitions, the finite
calculation in \texttt{face.cpp} gives
\[
\begin{array}{c|rrrr}
 i&1&2&3&4\\\hline
 \text{nonzero shift tables}&16&18&17&17\\
 \text{nonzero entries}&32256&53248&52224&52224
\end{array}
\qquad Z_4=Z_3 .
\]
The equality compares every key and every coefficient modulo sixteen.
At $128\mid n$, three transitions starting with $n/2$ and four starting
with $n$ are legitimate. Both terminate at $n/16$ with identical tables.
This proves \eqref{eq:dyadic-face-stable} for every such $n$.

\subsection{Starting heights and conclusion}
Write $E(n)=(a_{2n}-a_n)/(4n^3)$. For $128\mid n$ put
$f_n=2F(n)/n^3$ and $b_n=B(n)/n^3$. The face computation gives
$f_n\in\mathbb Z_2$ and $f_{2n}\equiv f_n\bmod16$.
The decomposition lemma yields
\[
 E(n)\equiv \tfrac32 f_n-6b_n-6 f_{2n}+2L(n)
       \pmod{8\mathbb Z_2}.
\]
In particular $E(2n)-E(n)\in8\mathbb Z_2$ by
\eqref{eq:dyadic-marked} and \eqref{eq:dyadic-face-stable}.
It remains to check the starting heights, including $j=8$.

For every $n$ one has $a_n\equiv3^n\bmod 8$. Indeed the summand of index $i>0$ in
\eqref{dig:eq:Adelta-sum} has valuation $4s_2(i)+s_2(n-3i)-s_2(n+i)$
by the factorial digit formula, where $s_2$ is the binary digit sum.
The equality $n+i=n-3i+4i$ bounds this below by $3s_2(i)$.
We use the constant-term form of Dwork's congruence
\cite[Eq.~(3)]{MVdyadic}:
\begin{equation}\label{eq:dyadic-dwork}
 a_{t+b2^k}a_{\lfloor t/2\rfloor}\equiv
 a_t a_{\lfloor t/2\rfloor+b2^{k-1}}\pmod{2^k}
 \quad (t,b\ge0,\ k\ge1).
\end{equation}
To check its hypothesis, the exponent vectors of our Laurent
polynomial have coordinates at least $-1$ and sum at most one.
The only possible interior lattice point is the origin.
For every nonzero real linear functional on the three coordinates,
adjoin a fourth weight zero. On each row the maximal weight is at
least the average of the three allowed entries, strictly so on at
least one row since the four weights are not all equal. The highest
weight parts have nonzero product. Their total maximal weight exceeds
the sum of the four weights, which is removed by the denominator.
Thus the origin is interior by separation.

For $2\le j\le8$ take $k=3j+2$. By \eqref{eq:dyadic-dwork} and
oddness, $a_{2^jm}/a_{2^{j-1}m}$ modulo $2^k$ is determined by
$m\bmod 2^{2j+2}$. Since $a_{2^{j-1}m}\equiv1\bmod8$, it is enough
to check the additive congruence at every odd positive representative
below this modulus. The program \texttt{base.cpp} gives
\[
\begin{array}{c|rrrrrrr}
 j&2&3&4&5&6&7&8\\\hline
 \text{representatives}&32&128&512&2048&8192&32768&131072\\
 \text{failures}&0&0&0&0&0&0&0
\end{array}
\]
For the verification put $r_k=a_k/a_{k-1}$ for $k\ge1$. The
recurrence \eqref{dig:eq:Adelta-rec} gives $r_1=3$ and
\[
 r_{k+1}=\frac{(2k+1)(7k(k+1)+3)-81k^3/r_k}{(k+1)^3}.
\]
The numerator is computed modulo $2^{128}$. An odd representative
of $r_k$ correct modulo $2^{128-3v(k)}$ suffices since inversion
preserves precision and multiplication by $k^3$ restores the lost
bits. Stripping the power of two in the new denominator and multiplying
by the inverse odd cube preserves the invariant. Iterating
$x\mapsto x(2-ux)$ six times from $x=u$ for odd $u$ gives its inverse
modulo $2^{128}$ since $1-u^2$ is divisible by eight and the error
is squared at each iteration. The products of the ratios through any
index below $2^{26}$ are correct to at least $128-3\cdot25=53$ bits.
The 32 bits retained for the half indices therefore suffice for every
test, whose largest $k$-precision is $26$.

\begin{proof}[Proof of Theorem~\ref{thm:dyadic-all}]
Putting $n=2^{j-1}m$, the normalized left side of
\eqref{eq:dyadic-extra} is $m^3 E(n)$. Stability starting at $j=8$
and the finite initial tables prove \eqref{eq:dyadic-extra}.
At $3m$ and $m$ the two right sides differ by $4m$, of valuation
two. Hence $v(D(2^jm)-D(2^{j-1}m))=3j+1$ for every $j\ge2$.
Summing consecutive differences proves \eqref{eq:dyadic-all} because
the first summand has strictly smallest valuation. The sequence
$D(2^im)$ therefore has a limit in $\mathbb Z_2$ differing from
its $i$th value by an element of valuation $3i+4$ for $i\ge1$.
A nonzero limit gives its own finite valuation eventually. A zero
limit gives exactly $3i+4$ at every positive height. In either case
\eqref{eq:dyadic-all} excludes two distinct positive zero heights.
\end{proof}

\subsection{The odd level and two arbitrary dilation factors}
\label{sec:dyadic-ratios}
The additive separation in \eqref{eq:dyadic-all} concerns positive
heights. Passing to ratios also separates height zero, where the
additive differences need not have a fixed valuation.

\begin{theorem}\label{thm:dyadic-ratios}
Let $b,d,m$ be positive integers with $m$ odd. Write
$e=\min(v(b),v(d))$, $b'=2^{-e}b$, $d'=2^{-e}d$, and set
\[
 U_i=\frac{a_{2^i b m}}{a_{2^i d m}}\quad(i\ge0).
\]
Suppose that $b'\not\equiv d'\pmod4$. Then for $0\le i<j$, with
$h=i+e$, one has
\begin{equation}\label{eq:dyadic-general-ratio}
 v(U_j-U_i)=
 \begin{cases}
 3h+4,& b',d'\text{ both odd},\\
 1,& b'd'\text{ even and }h=0,\\
 3h+2,& b'd'\text{ even and }h\ge1.
 \end{cases}
\end{equation}
In particular, for any fixed rational $c$, the equation
$a_{bn}=c\,a_{dn}$ has at most one positive solution with any prescribed
odd part. For $b=3$, $d=c=1$, this includes the odd candidate itself.
\end{theorem}
\begin{proof}
For odd $u\ge1$ write
\[
 f_h(u)=a_{2^{h+1}u}/a_{2^hu}\qquad(h\ge0).
\]
All terms are units. For $h\ge1$, \eqref{eq:dyadic-extra} with
$j=h+1$ and $a_{2^hu}\equiv1\pmod8$ give
\begin{equation}\label{eq:dyadic-ratio-inc}
 f_h(u)\equiv 1+2^{3h+2}(5+2u)\pmod {2^{3h+5}} .
\end{equation}
For $h=0$ apply \eqref{eq:dyadic-dwork} at precision $k=5$
to $2u=2r+32q$, where $1\le r<16$ is odd. Dividing by the two
odd denominators gives $f_0(u)\equiv a_{2r}/a_r\pmod {32}$.
Here are all the residues, obtained from \eqref{dig:eq:Adelta-rec}
by exact division in the integers before reduction.
\[
\begin{array}{c|rrrrrrrr}
 r&1&3&5&7&9&11&13&15\\ \hline
 a_r&3&3&11&3&27&11&27&3\\
 a_{2r}&9&25&1&25&17&17&17&25\\
 a_{2r}/a_r&3&19&3&19&3&19&3&19
\end{array}
\]
Thus $f_0(u)\equiv3+8(u-1)\pmod {32}$.

When $b',d'$ are odd, $U_{i+1}/U_i=f_h(b'm)/f_h(d'm)$.
At $h=0$ the difference of the two $f_0$ values is
$8(b'-d')m$ modulo $32$, of valuation four. At $h\ge1$ their
difference is $2^{3h+3}(b'-d')m$ modulo $2^{3h+5}$ by
\eqref{eq:dyadic-ratio-inc}. Its valuation is $3h+4$, since
$v(b'-d')=1$. Division by a unit and multiplication by $U_i$
preserve these valuations.

Otherwise, after interchanging the two factors if necessary, write
$b'=2^t w$ with $t\ge1$ and $w,d'$ odd. Interchanging replaces each
$U_i$ by its inverse and preserves the valuation of a difference.
Now $U_{i+1}/U_i=f_{h+t}(wm)/f_h(d'm)$. The valuations of
$f_s(u)-1$ are $1$ for $s=0$ and $3s+2$ for $s\ge1$, independently
of odd $u$. The two valuations are distinct, so that the valuation
of the difference is the one at $s=h$.

In each case the successive valuations increase strictly with $i$.
In the sum $U_j-U_i=\sum_{r=i}^{j-1}(U_{r+1}-U_r)$ only the first
summand has minimal valuation. This proves
\eqref{eq:dyadic-general-ratio}, and in particular the $U_i$ are
pairwise distinct.
\end{proof}

\begin{corollary}\label{cor:dyadic-unique-height}
For each odd $m\ge1$, the limit
$U_\infty(m)=\lim_{i\to\infty}a_{3\cdot 2^i m}/a_{2^i m}$
exists in $\mathbb Z_2^\times$. Put $H=v(U_\infty(m)-1)$. Then
\[
 v(D(2^i m))=
   \min\{H,3i+4\}\quad\text{if }H\ne3i+4,
 \qquad
 v(D(2^i m))\ge3i+5\quad\text{if }H=3i+4.
\]
A zero is possible only at $i=(H-4)/3$ with $H$ finite and
$H\in\{4,7,10,\ldots\}$. In particular an even solution with odd
part $m$ requires $v(D(m))=4$.
\end{corollary}
\begin{proof}
For $b=3$ and $d=1$, \eqref{eq:dyadic-general-ratio} shows that
$(U_i)$ is Cauchy and that $v(U_\infty(m)-U_i)=3i+4$: all terms
after the first in the telescoping tail vanish modulo $2^{3i+5}$.
Now $v(D(2^im))=v(U_i-1)$ because $a_{2^i m}$ is odd.
Subtracting $U_\infty(m)-U_i$ from $U_\infty(m)-1$ gives the
smaller valuation when these differ. When they agree, their odd
parts cancel modulo two. Finally, if $U_i=1$ with $i\ge1$, then
$v(U_0-1)=v(U_0-U_i)=4$.
\end{proof}

\subsection{A uniform exclusion for small odd parts}
\begin{corollary}\label{cor:oddparts}
If $n=2^i m$ with $m$ positive and odd, $m<2^{20}$ and $i\ge0$,
then $D(n)=0$ if and only if $n=1$.
\end{corollary}
\begin{proof}
Let $d_i(m)=D(2^i m)$. By \eqref{eq:dyadic-all},
if $i\ge1$ and $d_i(m)\not\equiv0\bmod 2^{3i+4}$, then
$d_j(m)\ne0$ for every $j>i$. This permits a finite calculation
independent of the upper height. Here are the counts of odd parts
$m<2^{20}$ by the valuation of $d_7(m)$, with the last class
truncated at precision $25$.
\[
\begin{array}{c|rrrrrrrr}
v&3&4&5&6&7&8&9&10\\ \hline
\#&262706&130128&66111&32286&16271&8368&4137&2120\\[2pt]
v&11&12&13&14&15&16&17&18\\ \hline
\#&1062&571&255&140&67&28&12&13\\[2pt]
v&19&20&21&22&23&24&\ge25&\\ \hline
\#&8&3&0&1&0&0&1&
\end{array}
\]
The sole residue zero modulo $2^{25}$ occurs at $m=221921$.
For that odd part the refinement is
\[
 d_9(221921)\equiv402653184=3\cdot2^{27}\pmod{2^{31}},
\]
so no height above nine can be a solution there either.
All indices through height nine in the stated range are below
$2^{29}$ and are already covered by
Theorem~\textup{III.3.2}.

For the exact calculation in \texttt{odd\_parts.cpp}, iterate the
ratios from the starting-height calculation through
$3\cdot2^7(2^{20}-1)=402652800$. Keep the low $32$ bits of
$a_{2^7u}$ for every odd $u<3\cdot2^{20}$ in range, and the entries
at $2^9\cdot221921$ and $3\cdot2^9\cdot221921=340870656$.
All indices are below $2^{29}$, so at least $128-3\cdot28=44$
bits are correct. Subtract the entries at $3m$ and $m$ in the
height-seven array, mask to $25$ bits, and count trailing zero bits
for each nonzero result. For the unique remaining class subtract
the two height-nine entries and mask to $31$ bits. This computation
proves the table using only the integer recurrence.
\end{proof}

\section{Exclusions with arbitrarily many nonzero binary digits}
\label{sec:dyadic-families}
Write $h_2(n)$ for the number of maximal runs of ones in the binary
expansion of $n$, and $e_j(n)$ for its digit in position $j$, starting
at position zero and extending by zeros on the left. The first test
requires no separation of the digits.
\begin{proposition}\label{prop:dyadic-runs}
For every $n\ge1$,
\[
 D(n)\equiv8\big(h_2(3n)-h_2(n)\big)\pmod{16}.
\]
If the two run counts have opposite parity, then $v(D(2^i n))=3$
for all $i\ge0$.
\end{proposition}
\begin{proof}
In \eqref{dig:eq:Adelta-sum}, the digit-sum bound used above shows that
only positive summation indices $2^t$ can contribute modulo sixteen
besides the initial term. Such an index contributes eight precisely
when adding $4\cdot2^t$ to $n-3\cdot2^t$ has no carry.
Indeed the valuation is three plus the number of carries and every
odd multiple of eight is eight modulo sixteen. In terms of
$\lfloor n/2^t\rfloor\bmod8$ the allowed residues are $3,4,5,6$.
These already imply $n\ge3\cdot2^t$ and their indicator modulo two is
$e_{t+2}(n)+e_{t+1}(n)e_t(n)$. The sum of the first digits is
$s_2(n)-e_0(n)-e_1(n)$ and the adjacent pairs number
$s_2(n)-h_2(n)$, since a run of length $u$ contains $u-1$ pairs.
Consequently
\[
 a_n\equiv3^n+8\big(h_2(n)+e_0(n)+e_1(n)\big)\pmod{16}.
\]
The digit $e_0$ is unchanged under tripling and
$e_1(3n)-e_1(n)\equiv e_0(n)\pmod2$, by $3n=n+2n$.
Also $3^{3n}-3^n=3^n((1+8)^n-1)\equiv8e_0(n)\pmod{16}$.
The two digit corrections thus cancel. Multiplication by $2^i$
preserves run counts, proving the last assertion.
\end{proof}

The following test works at unrestricted precision. For odd $w\ge1$
write $U_i(w)=a_{3\cdot2^i w}/a_{2^i w}$ and use the limit
$U_\infty(w)$ of Corollary~\ref{cor:dyadic-unique-height}.
\begin{theorem}\label{thm:dyadic-repeat}
Fix a positive odd integer $w$ with its usual binary expansion, and let $L$ be the number of binary
digits of $3w$. Take integers $r\ge2$, $i\ge0$ and
$0=g_1<\cdots<g_r$. Set
\[
 n=2^i w\sum_{s=1}^r2^{g_s},\qquad
 H_w=v(U_\infty(w)-1),\qquad T=\min\{H_w+v(r),3i+4\}.
\]
If $H_w+v(r)\ne3i+4$ and $g_{s+1}-g_s\ge L+T$ for all $s<r$,
then $v(D(n))=T$. In particular, when $w=1$ the conclusion is
\[
 v(D(n))=4+\min\{v(r),3i\}
 \quad\text{if }v(r)\ne3i,\qquad
 g_{s+1}-g_s\ge6+\min\{v(r),3i\}.
\]
For $w=1$ and $i=0$ the next formula also covers odd $r$.
\[
 v(D(n))=4+v(r-1)
 \qquad\text{if }g_{s+1}-g_s\ge6+v(r-1)\quad(s<r).
\]
\end{theorem}
\begin{proof}
At any precision $k\ge1$ define
$C_k(x)=a_x/a_{\lfloor x/2\rfloor}\bmod2^k$ for $0\le x<2^k$.
By \eqref{eq:dyadic-dwork} and repeated division by the odd terms,
\[
 a_N\equiv\prod_{j\ge0}
 C_k\big(\lfloor N/2^j\rfloor\bmod2^k\big)\pmod {2^k}.
\]
The product terminates since $C_k(0)=1$. The argument of each factor
consists of the $k$ binary digits starting in position $j$.
Suppose $g_{s+1}-g_s\ge L+k-1$. For $N=n$ or $3n$, the digit
blocks of length at most $L$ do not overlap, so adding them causes
no carries. The distance from the last possible nonzero position
of a block to the first position of the next is at least $k$.
Thus no factor in the product can see nonzero digits of two blocks.
Each factor that is not one therefore agrees with the factor of the
isolated block in the same position. Taking the quotient gives
\[
 \frac{a_{3n}}{a_n}\equiv\prod_{s=1}^r U_{i+g_s}(w)
 \equiv U_i(w)U_\infty(w)^{r-1}\pmod{2^k}.
\]
In the second step, $i+g_s\ge k$ for $s\ge2$ and
$v(U_{i+g_s}(w)-U_\infty(w))=3(i+g_s)+4$.

For any $z\in1+8\mathbb Z_2$ and positive integer $q$,
$v(z^q-1)=v(z-1)+v(q)$, with the convention $+\infty+t=+\infty$.
Indeed for odd $q$ the geometric sum is odd, and each doubling
introduces a factor $z^q+1$ of valuation one.
Apply this to $z=U_\infty(w)$, a unit congruent to one modulo eight.
In the decomposition
\[
 U_i(w)z^{r-1}-1=(z^r-1)+(U_i(w)-z)z^{r-1}
\]
the two terms have valuations $H_w+v(r)$ and $3i+4$.
When these differ, precision $k=T+1$ determines the smaller valuation
exactly. Multiplying by the unit $a_n$ does not change it.

Finally $U_0(1)=1$, so $H_1=4$ by
Corollary~\ref{cor:dyadic-unique-height} and its proof. Here $L=2$.
At height zero the product reduces to $U_\infty(1)^{r-1}$ and
$k=5+v(r-1)$ suffices, giving the last formula.
\end{proof}

\begin{corollary}\label{cor:repeated-resonance}
Keep the notation of Theorem~\ref{thm:dyadic-repeat} and suppose
$H_w\le3i+4$. There is a unique $\rho_i(w)\in\mathbb Z_2$ satisfying
\[
 U_i(w)U_\infty(w)^{\rho_i(w)-1}=1,\qquad
 v(\rho_i(w))=3i+4-H_w .
\]
If $r\ne\rho_i(w)$, put $T'=H_w+v(r-\rho_i(w))$.
Then $v(D(n))=T'$ whenever $g_{s+1}-g_s\ge L+T'$ for all $s<r$.
This includes the case of equal valuations in the two terms of
the preceding proof. For each integer $b\ge1$ the exceptional
condition $v(r-\rho_i(w))\ge b$ picks out just one class modulo $2^b$.
\end{corollary}
\begin{proof}
Write $z=U_\infty(w)$ and $h=H_w<\infty$. The power formula above
gives $v(z^a-z^b)=h+v(a-b)$ for distinct nonnegative integers
$a,b$. Thus $x\mapsto z^x$ extends continuously to $\mathbb Z_2$
and satisfies the same distance formula there. At each precision
$k\ge1$ it maps the $2^k$ exponent classes modulo $2^k$ injectively
onto the $2^k$ classes congruent to one modulo $2^h$ in
$\mathbb Z/2^{h+k}\mathbb Z$. These bijections are compatible.
Since $v(z/U_i(w)-1)=3i+4\ge h$, there is exactly one exponent
$\rho_i(w)$ with $z^{\rho_i(w)}=z/U_i(w)$. Comparing with $z^0$
gives its valuation. In particular its first $b$ bits can be
found by lifting one bit at a time using $z$ modulo $2^{h+b}$.
The limit $z$ at this precision may be replaced by $U_j(w)$ as
soon as $3j+4\ge h+b$.

At precision $T'+1$ the block separation used in the theorem gives
$a_{3n}/a_n\equiv U_i(w)z^{r-1}$. The right side differs from
one by a unit times $z^r-z^{\rho_i(w)}$, of valuation $T'$.
Since $a_n$ is odd this proves the result. When the exponent is
exactly the exceptional one this argument gives no finite value
of $T'$ and makes no claim of an integer zero.
\end{proof}

\begin{corollary}\label{cor:dyadic-weight-sieve}
Let $k\ge5$ and take $w=1$ in Theorem~\ref{thm:dyadic-repeat},
with all gaps at least $k+1$. As the initial height $i$ varies,
the congruence $D(n)\equiv0\pmod{2^k}$ is possible in exactly
\[
 1+\left\lceil\frac{k-4}{3}\right\rceil
 \quad\text{residue classes of the weight }r\pmod{2^{k-4}}.
\]
At $k=12$, if all gaps are at least thirteen, an exact zero requires
$r\bmod256\in\{0,1,120,192\}$. In particular every number
whose binary expansion has eight ones with
gaps of at least thirteen is excluded at every height.
\end{corollary}
\begin{proof}
Set $z=U_\infty(1)$ and $s=\lceil(k-4)/3\rceil$.
We have $v(z-1)=4$, and the formula for $v(z^q-1)$ shows that
$z$ has order $2^{k-4}$ modulo $2^k$. It therefore generates all
residues congruent to one modulo sixteen. Every $U_i(1)$ is in
this group by \eqref{eq:dyadic-general-ratio} and $U_0(1)=1$.
The product formula in the proof of Theorem~\ref{thm:dyadic-repeat} gives the equivalence
\[
 D(n)\equiv0\pmod {2^k}
 \quad\Longleftrightarrow\quad
 z^r\equiv z/U_i(1)\pmod{2^k}.
\]
For each $i$ there is exactly one class of $r$. For $i\ge s$ the
class is zero because $U_i(1)\equiv z\pmod{2^k}$. The earlier
classes are pairwise distinct and nonzero by
\eqref{eq:dyadic-general-ratio}, since $3i+4<k$ for $i<s$.

At $k=12$ one has $s=3$. The recurrence through $a_{24}$ and
division by odd units give the following complete table modulo $4096$:
\[
\begin{array}{c|rrrr}
 i&0&1&2&\ge3\\\hline
 U_i(1)&1&1937&1809&785\\
 r\bmod256&1&120&192&0
\end{array}
\]
For a direct check use $785^{119}\cdot1937\equiv
785^{191}\cdot1809\equiv1\pmod{4096}$ and $785^{256}\equiv1$.
These conditions concern congruences only. The surviving classes
do not assert equality of the integers.
\end{proof}

For small examples, $3$ and $9$ have respectively one and two runs,
so that $v(D(3\cdot2^i))=3$ at every height. For $n=65=1+2^6$
the height-zero formula gives $v(D(65))=4$. For
$n=2(1+2^7)=258$ the two weights in the minimum are $1$ and $3$,
so $v(D(258))=5$. At $n=9=1+2^3$ the height-zero gap condition
fails, and direct substitution gives $v(D(9))=11$ instead of four.
This illustrates why the spacing hypothesis matters.

\subsection{Varying an internal binary gap}
\label{sec:dyadic-shift}
For an integer $h\ge1$ put $\ell(h)=\lfloor\log_2 h\rfloor$ and
$R(h)=a_{3h}/a_h$. We now vary the position of the upper block while
keeping both blocks fixed. The only restriction on their separation
for the ratio is that the lower block still fits after tripling.

\begin{theorem}\label{thm:dyadic-shift}
Let $m$ be a positive odd integer, $r\ge1$ and $x=2^r m$.
For every $1\le h<2^r$ one has
\begin{equation}\label{eq:dyadic-shift-single}
 v(a_{x+h}-a_xa_h)=r+2-\ell(h).
\end{equation}
If $3h<2^r$, then
\begin{equation}\label{eq:dyadic-shift-ratio}
 v\big(R(2^r m+h)-U_\infty(m)R(h)\big)=r+2-\ell(3h).
\end{equation}
In particular, for fixed $m,h\ge1$ with $m$ odd there is at most
one $r$ with $3h<2^r$ and $D(2^r m+h)=0$.
\end{theorem}
\begin{proof}
\emph{Factorization of the recurrence.}
Use the formal series $A(z)=\sum_{j\ge0}a_jz^j$,
the operator $\theta=z\,d/dz$ and the polynomial $P=1-14z+81z^2$.
The recurrence says $\mathcal L A=0$, where
\[
 \mathcal L=\theta^3-z(2\theta+1)(7\theta(\theta+1)+3)
              +81z^2(\theta+1)^3 .
\]
Take the square root of $P$ with constant term one and set
$S=A\sqrt P$. We claim that for any formal series $f$,
\begin{equation}\label{eq:dyadic-shift-factor}
 \mathcal L(Af)=PA S^{-3}(S\theta)^3f .
\end{equation}
To verify this put $u=(\theta P)/(2P)$ and
$q=3z(27z-2)/(4P)$. Differentiation gives
\[
 3u=\frac{-21z+243z^2}{P},\quad
 \theta u+2u^2+4q=\frac{-13z+243z^2}{P},\quad
 2\theta q+4uq=\frac{-3z+81z^2}{P}.
\]
These are the coefficients of $\theta^2,\theta,1$ in $P^{-1}\mathcal L$.
Let $Y(0)=1$ solve $\theta^2Y+u\theta Y+qY=0$. The series exists
uniquely over $\mathbb Q$ by division by $j^2$ at degree $j\ge1$,
since $u(0)=q(0)=0$. For $W=Y^2$,
\[
 \theta W=2Y\theta Y,\qquad
 \theta^2W=2(\theta Y)^2-u\theta W-2qW .
\]
Differentiating once more and substituting
$\theta^2Y=-u\theta Y-qY$ gives
$\theta^3 W=-3u\theta^2 W-(\theta u+2u^2+4q)\theta W
 -(2\theta q+4uq)W$. Thus $W=A$ by uniqueness in the recurrence.
Writing $w=\theta A/A=2\theta Y/Y$ gives
$2\theta w+w^2+2uw+4q=0$. Set $\lambda=\theta S/S=w+u$.
In $(PA)^{-1}\mathcal L(Af)$ the constant coefficient acting on $f$
vanishes. The coefficients of $\theta^2f$ and $\theta f$ are
$3\lambda$ and
\[
 3(\theta w+w^2)+6uw+\theta u+2u^2+4q
     =\theta\lambda+2\lambda^2,
\]
respectively. Expanding $S^{-3}(S\theta)^3$ gives these same
coefficients and leading coefficient one, proving
\eqref{eq:dyadic-shift-factor}.

\emph{A shifted solution and an integral error estimate.}
Put
\[
 A_x=\sum_{j\ge0}\frac{a_{x+j}}{a_x}z^j,\quad
 F_x=A_x/A,\quad \mathcal D_x=S(\theta+x),\quad
 G_x=A^2\sqrt P\left(1-81z\frac{a_{x-1}}{a_x}\right).
\]
The coefficients of $z^{-x}\mathcal L(z^x A_x)$ vanish in degrees
$j\ge2$ by the recurrence. At degrees zero and one they are $x^3$
and $-81x^3a_{x-1}/a_x$, respectively. Applying
\eqref{eq:dyadic-shift-factor} to $z^xF_x$ therefore yields
$\mathcal D_x^3 F_x=x^3G_x$, since $S^3/(PA)=A^2\sqrt P$.

Let $B(0)=0$ and $\theta B=S^{-1}-1$. Then
$\mathcal D_x\exp(xB)=x\exp(xB)$, whence
\begin{equation}\label{eq:dyadic-shift-err}
 \mathcal D_x^3(F_x-\exp(xB))=x^3(G_x-\exp(xB)).
\end{equation}
We have $A\equiv(1-3z)^{-1}\pmod8$ coefficientwise. Also
$P=(1+z)^2+16z(5z-1)$, so $\sqrt P\equiv1+z\pmod8$:
the $j$th nonconstant binomial coefficient in $(1+16t)^{1/2}$
has valuation $3j-v(j!)\ge3$, and $t=z(5z-1)/(1+z)^2$ is integral.
Thus $S,S^{-1}$ are integral and
\[
 S^{-1}\equiv (1-3z)/(1+z)\pmod8,\qquad
 v([z^j]B)=2-v(j)\quad(j\ge1).
\]
Indeed every positive-degree coefficient of the last rational
function is $4$ or $-4$.

Work modulo $z^{h+1}$ and put $b=r-\ell(h)\ge1$. All coefficients
of $xB$ are divisible by $2^{b+2}$ in this truncation. For $t\ge2$,
the terms $(xB)^t/t!$ have valuations at least
$t(b+2)-(t-1)\ge2b+3$, using $v(t!)\le t-1$.
In particular $\exp(xB)\equiv1\pmod2$. Since $a_{x-1}/a_x$ is odd,
\[
 G_x\equiv(1-z)^{-2}(1+z)(1-z)\equiv1\pmod2.
\]
The right side of \eqref{eq:dyadic-shift-err} has zero constant
term and coefficients divisible by $2^{3r+1}$.
On the subspace of series with zero constant term, applying
$\mathcal D_x^{-1}=(\theta+x)^{-1}S^{-1}$ first multiplies by an
integral series and then divides the coefficient of degree $j$ by
$x+j$. For $1\le j\le h<2^r$ one has $v(x+j)=v(j)\le\ell(h)$.
Three inverse applications therefore give
\[
 F_x-\exp(xB)\in 2^{3b+1}\mathbb Z_2[z]/(z^{h+1}).
\]
Both $3b+1$ and $2b+3$ exceed $b+2$. Multiplication by $A$ now yields
\[
 [z^h](A_x-A)\equiv x\sum_{j=1}^h a_{h-j}[z^j]B
                         \pmod{2^{b+3}}.
\]
Each summand including $x$ has valuation $r+2-v(j)$. Only
$j=2^{\ell(h)}$ attains the minimum $b+2$, proving
\eqref{eq:dyadic-shift-single} after multiplication by the unit $a_x$.

\emph{Separation of the ratios.}
Apply \eqref{eq:dyadic-shift-single} at $(3x,3h)$ and $(x,h)$.
The respective valuations are $r+2-\ell(3h)$ and $r+2-\ell(h)$.
The first is strictly smaller since $3h\ge2^{\ell(h)+1}$.
On writing
\[
 R(x+h)-R(x)R(h)=
 \frac{(a_{3x+3h}-a_{3x}a_{3h})-R(x)R(h)(a_{x+h}-a_xa_h)}
      {a_{x+h}},
\]
all the multiplying or dividing factors are units. Hence the
difference has the first valuation. Replacing $R(x)$ by
$U_\infty(m)$ costs an error of valuation $3r+4$ by
Corollary~\ref{cor:dyadic-unique-height} and its proof. This is
strictly larger, proving \eqref{eq:dyadic-shift-ratio}.
If $R(x+h)=1$, the finite value $v(1-U_\infty(m)R(h))$ must equal
$r+2-\ell(3h)$, which determines $r$ uniquely.
\end{proof}

\begin{corollary}\label{cor:many-gaps}
Fix $s\ge2$, positive odd integers $m_1,\ldots,m_s$ and integers
$0=g_1<\cdots<g_s$. Write $h_i=\sum_{j=1}^i2^{g_j}m_j$.
Suppose $3h_i<2^{g_{i+1}}$ for $i<s$. Set
\[
 t_i=g_{i+1}+2-\ell(3h_i),\quad T=\min_{i<s}t_i,\quad
 c=\#\{i<s:t_i=T\},\quad Z=R(m_1)\prod_{j=2}^s U_\infty(m_j).
\]
Then $R(h_s)-Z\equiv c\,2^T\bmod 2^{T+1}$.
If all $m_j=1$ and the gaps $g_{i+1}-g_i$ are at least two,
then $T$ is one plus the minimum gap. For odd $c$ and
$T\ne4+v(s-1)$ one obtains
\[
 v(D(h_s))=\min\{T,4+v(s-1)\}.
\]
\end{corollary}
\begin{proof}
Expand $R(h_s)-Z$ as the sum over $i<s$ of
\[
 \bigl(R(h_{i+1})-U_\infty(m_{i+1})R(h_i)\bigr)
           \prod_{j=i+2}^s U_\infty(m_j).
\]
Theorem~\ref{thm:dyadic-shift} gives valuation $t_i$ for each term.
Every term of minimum valuation gives the residue $2^T$ modulo
$2^{T+1}$. For single ones, the geometric sum gives
$2^{g_i}\le h_i<(4/3)2^{g_i}$. Thus $\ell(3h_i)=g_i+1$ and the
separation assumption holds. Now $Z=U_\infty(1)^{s-1}$ and
$v(Z-1)=4+v(s-1)$ by the power formula. If $c$ is odd, $R(h_s)-Z$
has valuation $T$. Taking the sum with $Z-1$ proves the last claim.
\end{proof}

\begin{corollary}\label{cor:two-blocks}
Let $m,h$ be positive odd integers below $2^{15}$. For any
$i\ge0$ and $g\ge38+\ell(3h)$ one has
\[
 D\big(2^i(2^g m+h)\big)\ne0 .
\]
In particular $g\ge54$ always suffices.
\end{corollary}
\begin{proof}
Use \eqref{eq:dyadic-shift-ratio} with upper block $m$, exponent
$i+g$ and lower block $2^i h$. The valuation of the error is
$g+2-\ell(3h)\ge40$, so a zero requires
\[
 U_{12}(m)\equiv U_{\min(i,12)}(h)^{-1}\pmod{2^{40}} .
\]
Indeed $3\cdot12+4=40$, so a height at least twelve and the limit
are interchangeable to this precision by \eqref{eq:dyadic-general-ratio}.
The two sets in this congruence are disjoint for each of the thirteen
possible lower heights. The finite calculation in \texttt{two\_blocks.cpp}
uses the ratio recurrence through $3(2^{15}-1)2^{12}=402640896$,
retaining at least $44$ correct bits. For each odd $u<2^{15}$ and
$0\le j\le12$ keep the entries at $2^ju$ and $3\cdot2^ju$.
Sort the $16384$ quotients at height twelve modulo $2^{40}$.
For each $j$, search this list for each of the $16384$ inverse
quotients at height $j$. All thirteen match counts are zero.
Finally $3h<2^{17}$ gives $\ell(3h)\le16$.
\end{proof}

\subsection{An exact determinant for neighbouring coefficients}
\label{sec:adjacent-dyadic}
The separation of neighbouring coefficient pairs admits a formula
even for two odd dilation factors in the same class modulo four.
\begin{theorem}\label{thm:adjacent-dyadic}
If $N,M$ are distinct positive integers with $v(N)=v(M)=h$, then
\[
 v\big(a_Na_{M-1}-a_Ma_{N-1}\big)=2+v(N-M)-h.
\]
In particular the determinant at $N=3n$, $M=n$ has valuation three
for every $n\ge1$. Thus any solution of $a_{3n}=a_n$ necessarily
satisfies $v(a_{3n-1}-a_{n-1})=3$.
\end{theorem}
\begin{proof}
All $a_k$ are odd, so the valuation in the statement is
$v(r_N-r_M)$, with $r_k=a_k/a_{k-1}$. Write $N=2^h u$,
$M=2^h w$ with $u,w$ odd, and set $t=v(u-w)\ge1$.
By \eqref{eq:dyadic-dwork} the quotient
$J_k=a_k/a_{\lfloor k/2\rfloor}$ at nonnegative $k$ depends modulo
$2^s$ only on $k\bmod 2^s$. For odd $k$ we have
$r_k=J_k/J_{k-1}$, and for even positive $k$ we have
$r_k=r_{k/2}J_k/J_{k-1}$. Induction on $h$ therefore gives
\begin{equation}\label{eq:adjacent-coarse}
 v(r_N-r_M)\ge t .
\end{equation}
In passing from $h$ to $h+1$ the two multipliers $J_{2N}/J_{2N-1}$
and $J_{2M}/J_{2M-1}$ agree modulo $2^{h+t+1}$. For $h\ge2$ this
is enough to propagate the exact valuation $t+2$ to $h+1$.
It remains to treat $0\le h\le2$.

For $h+t<10$, \eqref{eq:adjacent-coarse} permits reducing $u,w$
modulo $2^{t+3}$ before testing the assertion. For each odd
representative $u$ the possible $w$ are
$u+i2^t\bmod 2^{t+3}$ for $i=1,3,5,7$. The largest index is
less than $2^{h+t+3}\le4096$.

For the unbounded range $h+t\ge10$ assume $M>N$ and put $q=M-N$.
Define $g(0)=0$, $g(k)=k^3/r_k$ for $k\ge1$, and
$D_k^*=(g(k+q)-g(k))/q$ for $k\ge0$. One has
\[
 v(D_k^*)\ge 2\min\{v(k),v(k+q)\}.
\]
Indeed for unequal valuations $v(q)$ is their minimum and the
numerator has three times this valuation. For equal valuations $b$,
expand the difference of $k^3/r_k$ at the two indices. The cubic
difference divided by $q$ is divisible by $2^{2b}$, and the other
term has valuation at least $3b+(v(q)-b)-v(q)=2b$ by
\eqref{eq:adjacent-coarse} and oddness of the ratios.
In particular $D_k^*\equiv0\pmod{128}$ whenever $16\mid k$.

Put $c(x)=(2x+1)(7x(x+1)+3)$,
$\ell_k=((k+q)^3-k^3)/q$ and
$w_k=(c(k+q-1)-c(k-1))/q$. The recurrence gives
$k^3r_k=c(k-1)-81g(k-1)$, also at $k=1$.
Subtracting this identity at $k$ from the one at $k+q$ gives
\begin{align*}
 (k+q)^3(r_{k+q}-r_k)/q&=w_k-81D_{k-1}^*-r_k\ell_k,\\
 D_k^*&=\ell_k(1/r_{k+q}+1/r_k)
          -(w_k-81D_{k-1}^*)/(r_kr_{k+q}).
\end{align*}
The second line follows by substituting the first into the
difference of the two quotients defining $g$.
Starting just after the last multiple of sixteen before $N$, use the
second line modulo $128$. At each step $v(k)\le3$, so
$r_{k+q}\equiv r_k\pmod{128}$ by \eqref{eq:adjacent-coarse}.
The same bound determines $r_k$ from $k\bmod1024$.
Also $\ell_k\equiv3k^2$ and
$w_k\equiv42(k-1)^2+42(k-1)+13\pmod{128}$ since $1024\mid q$.
Thus it suffices to run the following tests over one complete block
of $1024$ consecutive residues.
At each multiple of sixteen set $D_k^*=0$ modulo $128$.
At each intervening index compute the second line, and whenever
$h=v(k)\le2$ check that
\[
 w_k-81D_{k-1}^*-r_k\ell_k\equiv 2^{2h+2}\pmod {2^{2h+3}}.
\]
At $k=N$ the first line then gives
$v(r_M-r_N)=v(q)+2h+2-3h=t+2$.

The two calculations are performed in \texttt{consecutive.py}.
It first computes the integers through $a_{4095}$ from
\eqref{dig:eq:Adelta-rec}, checking every division, and forms ratios
modulo $4096$. The counts below are the numbers of tests with the
indicated valuation. There are no failed tests.
\[
\begin{array}{c|rrr}
 h&0&1&2\\ \hline
 h+t<10&16352&8160&4064\\
 h+t\ge10\text{ (residue tests)}&512&256&128
\end{array}
\]
This finishes the induction. For $N=3n$, $M=n$ we have $t=1$,
and if the coefficients agree their common odd value factors out
of the determinant.
\end{proof}

\subsection{A zero exclusion by weight and by number of runs}
\begin{lemma}\label{lem:run-cap}
Let $k\ge5$ and $n=2^i m$ with $m$ positive and odd. Read the
binary digits of $m$ from least to most significant. Replace the
length $d$ of each maximal run of equal digits, of either kind,
by $\min(d,k+1)$, obtaining the odd integer $m'$. Set
$i'=\min(i,\lceil(k-4)/3\rceil)$. Then
\[
 \frac{a_{3n}}{a_n}\equiv
 \frac{a_{3\cdot2^{i'}m'}}{a_{2^{i'}m'}}\pmod{2^k}.
\]
\end{lemma}
\begin{proof}
First consider any positive integer $N$. Write $e_j=e_j(N)$ for
its bit in position $j\ge0$, padding by zeros above the leading bit.
Let $e_{-1}=0$. The bit $f_j$ of $3N=N+2N$ and the incoming carry
$c_j$ satisfy
\[
 c_0=0,\qquad f_j+2c_{j+1}=e_j+e_{j-1}+c_j,\qquad
 f_j,c_{j+1}\in\{0,1\}.
\]
Suppose positions $s,\ldots,p-1$ are all equal to $b\in\{0,1\}$,
where $s\ge0$ and $p-s\ge k+1$. For $s+1\le j<p$,
the sum on the right is $2b+c_j$, so $c_{j+1}=b$ and $f_j=c_j$.
In particular $c_p=b$, and $f_j=b$ for $s+2\le j<p$.

Insert one bit $b$ just before position $p$ in the order of
increasing positions, shifting the old bits at $p,p+1,\ldots$
up by one place. Call the new integer $N'$. In the addition for
$3N'$ all output bits below $p$ and the carry into $p$ are unchanged.
At $p$ the sum is $3b$, giving output $b$ and carry $b=c_p$.
At $p+1$ the inputs are the old $e_p,e_{p-1},c_p$, so from then on
the old addition is reproduced one place higher by induction.
Thus exactly the same insertion takes $3N$ to $3N'$. This also
holds for $s=0$ and for $p$ just beyond the leading bit of $N$,
because the addition starts with the specified zero carry and
continues through the padded zeros.

In both original words the $k-1$ positions immediately before $p$
are equal to $b$, since $p-(k-1)\ge s+2$. In the product of the
$C_k$ factors from the proof of Theorem~\ref{thm:dyadic-repeat},
the windows starting below $p-k+1$ are unchanged. The new window
starting at $p-k+1$ consists of $k$ copies of $b$. Every later
window starting at $j$ agrees with the old window starting at
$j-1$, using the constant suffix before the insertion for any part
of the window below $p$. Consequently
\[
 a_{N'}\equiv C_k\big(b(2^k-1)\big)a_N,\qquad
 a_{3N'}\equiv C_k\big(b(2^k-1)\big)a_{3N}\pmod{2^k}.
\]
The common factor is odd and cancels. Reversing these insertions
one at a time shortens every run longer than $k+1$ to length $k+1$
without changing the ratio modulo $2^k$.

Finally, for fixed odd part $m'$, if $i>i'$ then
$v(U_i(m')-U_{i'}(m'))=3i'+4\ge k$ by
\eqref{eq:dyadic-general-ratio}. This permits the stated shorter
bound for the initial zeros and proves the lemma.
\end{proof}

\begin{theorem}\label{thm:six-ones}
If $n>1$ and $a_{3n}=a_n$, then its binary expansion contains at
least seven ones and at least four maximal runs of ones.
\end{theorem}
\begin{proof}
We give the finite reductions, their complete bounds and the small
residual list requiring a second precision. Write $n=2^i m$ with
$m$ odd. At precision $k=25$ the allowed representative heights
are $0,\ldots,7$. A height or length at its truncation bound
represents all larger values as well. We call a representative
\emph{unbounded} when at least one parameter is at such a bound.

For a fixed number $w$ of ones we may replace each distance between
consecutive ones by its minimum with $k$. To see this, at a distance
$g\ge k$ split the word as $2^{L+g}u+h$, where $L=\ell(h)$ and
$u$ is odd. Then $\ell(3h)\le L+2$, and
\eqref{eq:dyadic-shift-ratio} gives
\[
 R(2^{L+g}u+h)\equiv U_\infty(u)R(h)\pmod{2^k}.
\]
This also holds at $g=k$. Shortening one distance leaves the others
unchanged. We can then truncate the initial height by
\eqref{eq:dyadic-general-ratio}. For $w=1$ the odd part is one,
covered by Corollary~\ref{cor:oddparts}. For $2\le w\le6$ we
enumerate $8\cdot25^{w-1}$ representatives. For a fixed number $b$
of runs of ones we instead use Lemma~\ref{lem:run-cap}. The odd
part starts and ends in one, giving $2b-1$ alternating positive
lengths and $8\cdot26^{2b-1}$ representatives. The two enumerations
may overlap. The table counts them separately.
\[
\begin{array}{c|r|r|r}
 \text{parameter}&\text{representatives}&
  D(n)\equiv0\bmod 2^{25}&\text{unbounded among these}\\ \hline
 w=2&200&0&0\\
 w=3&5000&0&0\\
 w=4&125000&0&0\\
 w=5&3125000&0&0\\
 w=6&78125000&3&0\\ \hline
 b=1&208&1&0\\
 b=2&140608&0&0\\
 b=3&95051008&14&3
\end{array}
\]
Here is an explicit algorithm for the calculation in
\texttt{weights.cpp}. Compute $a_j\bmod 2^k$ for $0\le j<2^k$
by the quotient recurrence of Section~\ref{sec:dyadic-all}.
In decreasing order of $j$ replace each entry by its quotient by
the entry at $\lfloor j/2\rfloor$, keeping $C_k(0)=1$. This gives
the window table $C_k$ from Theorem~\ref{thm:dyadic-repeat}.
For each odd representative $m$ construct two products, starting
at one and taking the following updates for $x=m$ and $x=3m$:
multiply by $C_k(x\bmod2^k)$ and set $x=\lfloor x/2\rfloor$
until $x=0$. For each next height $i$ multiply the previous two
products by $C_k(2^im\bmod2^k)$ and $C_k(3\cdot2^im\bmod2^k)$,
respectively. Indeed all the older windows shift one place up.
Compare the products modulo $2^k$. The longest run representative
before tripling has $130$ bits. Three $64$-bit limbs suffice, and
only the low $k$ bits are needed for each further height update.

All bounded representatives are below $2^{137}$ and are covered
by Theorem~\textup{III.3.2}. A bounded
representative corresponds to a single integer, so this includes
the one true equality at $n=1$. The three remaining families,
writing the alternating lengths from low to high, are
\[
 \begin{array}{c|c|c}
 & i & \text{lengths of the odd part}\\\hline
 A&0&(13,1,5,19,j),\ j\ge26\\
 B&0&(13,1,5,j,19),\ j\ge26\\
 C&i\ge7&(13,3,15,5,1)
 \end{array}
\]
Apply Lemma~\ref{lem:run-cap} at precision $29$. Now $j$ may be
truncated to $30$ and $i$ to $9$. For the thirteen resulting
representatives the following entries are $D(n)/2^{25}\bmod16$.
\[
 \begin{array}{c|rrrrr}
 j&26&27&28&29&30\\\hline
 A&7&3&11&11&11\\
 B&13&9&1&1&1
 \end{array}
 \qquad
 \begin{array}{c|rrr}
 i&7&8&9\\\hline
 C&12&5&13
 \end{array}
\]
For precision $29$ the file \texttt{refine.cpp} records just the
$391$ indices required by the window products and their half-indices.
In family $A$ or $B$ the common low part is
$2^{13}-1+2^{14}(2^5-1)$. Add $2^{38}(2^j-1)$ for $A$ and
$2^{19+j}(2^{19}-1)$ for $B$. In $C$ the odd part is
$70866903039$. The largest window index is $2^{29}-1$, so the
quotient calculation has at least $44$ correct bits throughout.
The nonzero entries exclude all thirteen residue classes, including
the last column of each table which covers the infinite tail.
\end{proof}

\subsection{Refining the gap classes for seven ones}

\begin{theorem}\label{thm:seven-ones}
If $n>1$ and $a_{3n}=a_n$, then the binary expansion of $n$
contains at least eight ones and at least four maximal runs of ones.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:six-ones} leaves the case of exactly seven ones
to be excluded for the stronger weight bound. Parameterize it by
\[
 n=2^i m,\qquad m=\sum_{j=0}^6 2^{s_j},\qquad
 s_0=0,\qquad s_j=\sum_{\nu=1}^j g_\nu\quad(1\le j\le6),
\]
where $i\ge0$ and $g_1,\ldots,g_6\ge1$. Thus $g_j$ is the
difference between successive bit positions, including when the
two ones are adjacent. For $k\ge6$ set
\[
 H_k=\left\lceil\frac{k-4}{3}\right\rceil,\qquad
 T_k(i,g_1,\ldots,g_6)
 =\big(\min(i,H_k),\min(g_1,k),\ldots,\min(g_6,k)\big).
\]
Write $n_k$ for the integer constructed from this last tuple.
By the truncation argument of Theorem~\ref{thm:six-ones},
\[
 R(n)\equiv R(n_k)\pmod{2^k}.
\]
Both $a_n$ and $a_{n_k}$ are odd. Multiplying $R(n)-1$ by $a_n$
and $R(n_k)-1$ by $a_{n_k}$ therefore gives the equivalence
\[
 2^k\mid D(n)\quad\Longleftrightarrow\quad 2^k\mid D(n_k).
\]
Only this divisibility test is transferred between representatives.

For each coordinate with bound $b$ the value $t<b$ represents
the singleton $\{t\}$, whereas $t=b$ represents $[b,\infty)\cap
\mathbb Z$. When the new bound is $b'\ge b$ only the latter class
splits. Its disjoint parts are
\[
 \{b\},\{b+1\},\ldots,\{b'-1\},\quad [b',\infty)\cap\mathbb Z .
\]
If $b'=b$ there are no singleton parts. Taking Cartesian products
gives each child of a retained tuple exactly once. Start at $k=6$
with $(H_6+1)6^6=93312$ tuples. Discard every tuple that fails the
divisibility test. A tuple with all coordinates strictly below
their bounds represents a single integer, and for $k\le28$ this
integer satisfies
\[
 1<n\le 2^{i+s_6+1}-1<2^{8+6\cdot28+1}<10^{10000000}.
\]
Theorem~\textup{III.3.2} excludes it. Thus
only unbounded tuples passing the test require refinement. Since
$2^k$ divides $2^{k+2}$, a failed test never needs to be repeated.
Induction now shows that at each new precision all possible
solutions are still represented.

\par\vspace{0pt plus 2\baselineskip}
Here are the subdivision counts. In the last two columns we count
only tuples passing the test. The penultimate column counts singleton tuples
discarded by the finite exclusion theorem and the last counts
unbounded tuples retained for subdivision.
\[
\begin{array}{r|r|r|r|r}
 k&H_k&\text{tested}&\text{singletons}&\text{unbounded}\\\hline
   6&1&93312&1981&9819\\
   8&2&99482&6987&17568\\
  10&2&80666&6284&13887\\
  12&3&65625&7198&9101\\
  14&4&35368&4488&4322\\
  16&4&12902&1532&1636\\
  18&5&5287&738&599\\
  20&6&1902&291&188\\
  22&6&496&70&49\\
  24&7&141&24&13\\
  26&8&33&3&4\\
  28&8&8&1&2
\end{array}
\]
The program \texttt{seven.cpp} evaluates the two products for $n_k$
and $3n_k$ using the $C_k$ table of Theorem~\ref{thm:dyadic-repeat}.
In detail, for a word $N$ put $z_j(N)=\lfloor N/2^j\rfloor\bmod 2^k$.
Start $P_0(N)=1$ and set
\[
 P_{j+1}(N)=P_j(N)\, C_k(z_j(N))\pmod{2^k}.
\]
For $J=i+s_6+3$ using the representative coordinates,
$3n_k<2^J$, so the test is $P_J(3n_k)=P_J(n_k)$ modulo $2^k$.
The maximum of $J$ is $179$, below the $192$ bits used.

At $k=28$ both remaining tuples have $i\ge8$, with fixed gaps
as follows. For $k=32$ we have $H_{32}=10$, so each row gives
three representatives. The entries on the right are
$D(2^i m)/2^{28}\bmod 16$ for the indicated representative heights.
\[
\begin{array}{c|rrr}
 (g_1,\ldots,g_6)&i=8&i=9&i=10\\\hline
 (4,5,7,1,23,1)&0&15&7\\
 (7,17,3,3,5,3)&13&12&4
\end{array}
\]
To reproduce this calculation, form the set of $z_j(N)$ and
$\lfloor z_j(N)/2\rfloor$ over these six integers and their
triples, for $0\le j\le\ell(N)$, adjoining zero. There are $213$
indices, the largest being $3674210691$. The program
\texttt{seven\_end.cpp} computes through this largest index by the
quotient recurrence, keeping $a_t\bmod 2^{32}$ at just these indices.
For any $t<2^{32}$ with $t>0$ we have $v(t)\le31$.
The precision invariant in Section~\ref{sec:dyadic-all}
therefore leaves at least $128-3\cdot31=35$ correct bits in each
quotient and in their product. The implementation first inverts
an odd $u$ by five Newton steps from $u$ modulo $2^{64}$.
Since $3\cdot 2^5\ge64$, one more step modulo $2^{128}$ doubles
the available precision to $128$ bits. Dividing each retained
$a_t$ by $a_{\lfloor t/2\rfloor}$ gives all the $C_{32}(t)$
needed for the displayed products.

The zero in the first row represents just the integer
\[
 2^8(1+2^4+2^9+2^{16}+2^{17}+2^{40}+2^{41})
 =844424980599040<2^{50}.
\]
Theorem~\textup{III.3.2} excludes it. At height
eight the second row gives valuation $28$, since $13$ is odd.
For an independent check on the infinite tails, let $m_1,m_2$ be
the odd parts in the two rows, in order. Since $15$ is odd and
$12=4\cdot3$, the middle column gives
\[
 v(D(2^9m_1))=28,\qquad v(D(2^9m_2))=30 .
\]
By \eqref{eq:dyadic-all}, for $j>9$ and $t\in\{1,2\}$,
\[
 v\big(D(2^jm_t)-D(2^9m_t)\big)=3\cdot9+4=31 .
\]
Adding a term of valuation $31$ preserves each of the two smaller
valuations. Thus for every $j\ge9$ the valuations remain $28$ and
$30$, respectively, in agreement with the last column. This exhausts
the seven-one case.
\end{proof}

The lower bounds on weight and number of runs do not bound the
length of the binary expansion. Conjecture~\ref{dig:conj:ternary-unique}
remains open for indices beyond the finite exclusion range that
satisfy all the restrictions above.

\section{Restrictions at large primes from Lucas congruences}
\label{sec:lucas}
Every prime restricts a solution through the digits of its
index in that base. Some of the exclusions below also use the
finite range bound in the introduction.

\begin{lemma}\label{lem:size-eleven}
For every $n\ge0$ one has $|a_n|\le\frac{22}{5}\,11^n$.
\end{lemma}
\begin{proof}
Use the generating series $A(z)=\sum_{n\ge0}a_n z^n$. In
\eqref{dig:eq:Adelta-sum} write $n=l+3k$ and sum first in $l$.
Since $(l+4k)!/l!=(4k)!\binom{l+4k}{4k}$, we get
\begin{align*}
 A(z)&=\sum_{k\ge0}\frac{(4k)!}{(k!)^4}(-z^3)^k
    \sum_{l\ge0}\binom{l+4k}{4k}(3z)^l\\
 &=\frac1{1-3z}H(u(z)),\qquad
 H(u)=\sum_{k\ge0}\frac{(4k)!}{(k!)^4}(u/256)^k,\quad
 u(z)=\frac{-256z^3}{(1-3z)^4}.
\end{align*}
The inner series is $(1-3z)^{-4k-1}$ by the binomial theorem.
On $|z|\le1/11$ we have
$|1-3z|\ge8/11$ and therefore
$|u(z)|\le256\cdot11^{-3}(11/8)^4=11/16$. The coefficients
$(4k)!/((k!)^4256^k)$ of $H$ are at most one, since a multinomial
coefficient of $4k$ objects in four classes is at most $4^{4k}$.
Replacing every term of the double series by its absolute value gives
the convergent majorant $(1-3|z|)^{-1}\sum_k(256|z|^3(1-3|z|)^{-4})^k$,
so the rearrangement is legitimate on this closed disc and
\[
 |A(z)|\le\frac{11}{8}\cdot\frac1{1-11/16}=\frac{22}{5}
 \qquad(|z|=1/11).
\]
Cauchy's estimate on this circle gives the assertion.
\end{proof}

\begin{proposition}\label{prop:lucas}
Let $p$ be a prime and let $N=cp+e$ with integers $c\ge0$ and
$0\le e<p/3$. If $a_{3N}=a_N$, then
\begin{equation}\label{eq:lucas-two-digits}
 a_{3c}\,a_{3e}\equiv a_c\,a_e\pmod p .
\end{equation}
In particular, let $p>3$ and put $D(0)=0$. If $3N/4<p\le N$, then
$p\mid D(N-p)$. If $N=cp$ or $N=cp+1$ with $c\ge1$, then $p\mid D(c)$.
\end{proposition}
\begin{proof}
The hypothesis of \cite[Eq.~(3)]{MVdyadic} verified in
Section~\ref{sec:dyadic-all} concerns only the Newton polytope of the
Laurent polynomial, so the congruence holds at every prime: for
$t,b\ge0$ and $k\ge1$,
\[
 a_{t+bp^k}a_{\lfloor t/p\rfloor}\equiv
 a_ta_{\lfloor t/p\rfloor+bp^{k-1}}\pmod{p^k}.
\]
For $k=1$ and $0\le t<p$ this is the Lucas congruence
$a_{t+bp}\equiv a_ta_b\pmod p$, because $a_0=1$. Apply it with
$(t,b)=(e,c)$ and, since $3e<p$, with $(t,b)=(3e,3c)$. The two left
sides are $a_N$ and $a_{3N}$, which proves
\eqref{eq:lucas-two-digits}.

If $3N/4<p\le N$, take $c=1$ and $e=N-p$. Then $e<N/4<p/3$ and
$a_3=a_1=3$, so \eqref{eq:lucas-two-digits} reads $3D(e)\equiv0$.
For $N=cp$ take $e=0$ and use $a_0=1$. For $N=cp+1$ take $e=1$,
which is admissible because $p>3$, and use $a_3=a_1=3$ again.
In the first and third cases the factor three is invertible.
\end{proof}

\begin{corollary}\label{cor:lucas-gaps}
Let $N>1$ satisfy $a_{3N}=a_N$. Then the following hold.
\begin{enumerate}
\item None of the integers $N-e$ with $2\le e\le3\cdot10^6$ is prime.
\item For every integer $2\le c\le3\cdot10^6$, neither $N$ nor $N-1$
is the product of $c$ and a prime.
\item For all integers $2\le c,e\le2\cdot10^5$, the integer $N-e$
is not the product of $c$ and a prime.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~\textup{III.3.2} gives $N>10^{10000000}$
and $D(n)\ne0$ for $2\le n\le10^{10000000}$. For $2\le n\le3\cdot10^6$,
Lemma~\ref{lem:size-eleven} gives
\[
 0<|D(n)|\le\tfrac{22}{5}\bigl(11^{3n}+11^n\bigr)<5\cdot11^{9\cdot10^6}
 <10^{9400000},
\]
because $9\cdot10^6\log_{10}11<9372535$.

Suppose that $p=N-e$ is prime with $2\le e\le3\cdot10^6$. Then
$3N/4<p\le N$, and Proposition~\ref{prop:lucas} gives $p\mid D(e)$.
This contradicts $0<|D(e)|<10^{9400000}<p$. Suppose next that $N$ or
$N-1$ equals $cp$ with $p$ prime and $2\le c\le3\cdot10^6$. Then
$p>10^{9999990}$ and $p\mid D(c)$ by the same proposition, which is
impossible for the same reason.

Finally let $N-e=cp$ with $p$ prime and $2\le c,e\le2\cdot10^5$.
Then $p>10^{9999990}>3e$, so \eqref{eq:lucas-two-digits} holds.
An exact evaluation of the recurrence \eqref{dig:eq:Adelta-rec} through
the index $6\cdot10^5$ shows that $|a_{3n}|>|a_n|$ for $2\le n<20$
and that $|a_{3n}|>\frac{22}{5}\,11^n$ for $20\le n\le2\cdot10^5$,
with a margin of more than one hundred binary digits. By
Lemma~\ref{lem:size-eleven} the second inequality gives
$|a_{3n}|>|a_n|$ on that range as well. Hence
$|a_{3c}a_{3e}|>|a_ca_e|$, and the integer
$a_{3c}a_{3e}-a_ca_e$ is nonzero. Its absolute value is at most
$2(22/5)^2\,11^{3(c+e)}<39\cdot11^{1200000}<p$, contradicting
\eqref{eq:lucas-two-digits}.
\end{proof}

\subsection{Exact valuations on both sides of a multiple of a power of three}
\label{sec:three-neighbours}
The next argument uses only \eqref{dig:eq:Adelta-sum} and
\eqref{dig:eq:Adelta-rec}. It treats two progressions where replacing
$a_{3N}$ by the leading term of its factorial sum alone would miss
a cancellation.

\begin{theorem}\label{thm:ternary-neighbours}
Let $X=3^s m$, where $s\ge3$, $m\ge1$ and $3\nmid m$. Put
$g_b=(4b)!/(b!)^4$ and $v=v_3(g_m)$. Suppose
\begin{equation}\label{eq:neighbour-threshold}
 3^s\ge 3s+v+5 .
\end{equation}
Then
\[
 v_3(D(X-1))=3s+v+1,\qquad v_3(D(X+1))=s+v+2.
\]
For every $h\ge2$ such that $v_3(D(h))+3v_3((3h)!)<s$ one also has
\[
 v_3(D(X+h))=v+v_3(D(h)).
\]
\end{theorem}
\begin{proof}
Write $L=3^{s-1}m$ and $(b)_{\underline j}=b(b-1)\cdots(b-j+1)$,
with empty product one. For a nonnegative integer $b$ put
$U(b)=\prod_{1\le i\le b,\,3\nmid i}i$. Removing the multiples of
three from the factorials gives
\[
 \frac{g_{3L}}{g_L}=\frac{U(12L)}{U(3L)^4}\equiv1\pmod{3^{2s}}.
\]
Indeed, $3L=X$ and for $b=0,1,2,3$ the ratio of the unit
product on $(bX,(b+1)X]$ to that on $(0,X]$ equals
\[
 \prod_{1\le i<X,\,3\nmid i}(1+bX/i)
 \equiv 1+bX\sum_{1\le i<X,\,3\nmid i}i^{-1}\pmod{3^{2s}}.
\]
Pairing $i$ and $X-i$ makes the sum divisible by $3^s$,
including a possible fixed point only if it is a unit, which
$X/2$ is not. In particular $v_3(g_{3L})=v_3(g_L)=v$,
by successively removing powers of three.

\smallskip
\noindent\textit{The centre.}
In \eqref{dig:eq:Adelta-sum} for $a_{3L}$ use summation index $L-j$.
After division by $(-1)^L g_L$ its term is
\[
 (-1)^j\frac{3^{3j}}{(3j)!}
 \frac{((L)_{\underline j})^4}{(4L)_{\underline j}}.
\]
The constant term is one. For $1\le j<3^{s-1}$, each factor
$L-i$ or $4L-i$ with $1\le i\le j$ has valuation $v_3(i)$.
The displayed term therefore has valuation
$3j-v_3((3j)!)+3(s-1)+3v_3((j-1)!)\ge3s-1$.
Here $3j-v_3((3j)!)\ge2$ follows from Legendre's formula.
For $j\ge3^{s-1}$ the original term is an integer multiple of
$3^{3j}$ since its factorial ratio is a multinomial coefficient.
Its valuation is at least $3^s\ge v+3s+5$. The same computation
for $3L$ in place of $L$ applies with $s+1$ in place of $s$,
since \eqref{eq:neighbour-threshold} implies the next threshold.
As $(-1)^{3L}=(-1)^L$ and $\min(2s,3s-1)\ge s+3$, this proves
\begin{equation}\label{eq:ternary-central-estimate}
 v_3(a_X)=v_3(a_{3X})=v,\qquad
 a_{3X}\equiv a_X\pmod{3^{v+s+3}}.
\end{equation}

\smallskip
\noindent\textit{The negative shift.}
The terms for $a_{X-1}$ and $a_{3X-3}$, indexed respectively
by $L-j$ and $3L-j$, are
\begin{align*}
 T_j&=(-1)^{L-j}3^{3j-1}
 \frac{(4L-j-1)!}{(3j-1)!((L-j)!)^4} &&(1\le j\le L),\\
 W_j&=(-1)^{3L-j}3^{3j-3}
 \frac{(12L-j-3)!}{(3j-3)!((3L-j)!)^4} &&(1\le j\le3L).
\end{align*}
Set $E=v+3s-1$ and let $s_3$ denote ternary digit sum.
For $1\le j<3^{s-1}$ the two factorial ratios after extracting
$g_L$ and $g_{3L}$ have respective factors
\[
 \frac{((L)_{\underline j})^4}{(4L)_{\underline{j+1}}},
 \qquad
 \frac{((3L)_{\underline j})^4}{(12L)_{\underline{j+3}}}.
\]
Their valuations are $3(s-1)+4v_3((j-1)!)-v_3(j!)$ and
$3s+4v_3((j-1)!)-v_3((j+2)!)$, since $j+2<3^s$.
Using $v_3((3j-1)!)=v_3((3j-3)!)=j-1+v_3((j-1)!)$
and $2v_3((j-1)!)=j-1-s_3(j-1)$ now gives
\begin{align*}
 v_3(T_j)-E &= 3j-3-s_3(j-1)-v_3(j),\\
 v_3(W_j)-E &= 3j-2-s_3(j-1)-v_3(j(j+1)(j+2)).
\end{align*}
Both rows give $0$ at $j=1$ and $2$ at $j=2$.
For $j\ge3$, $s_3(j-1)\le j-1$ and
$v_3(j(j+1)(j+2))\le j-2$, because only one factor is
divisible by three and $j+2<3^{j-1}$. The two rows are therefore
at least three. For $j\ge3^{s-1}$ the multinomial bound gives at
least $3^s-3\ge E+3$ in the original sums. In particular
$v_3(a_{X-1})=E$ and $v_3(a_{3X-1})=E+3$ by the same argument
at the next height.

It remains to compare the first two pairs before subtracting.
Using $b!=3^{\lfloor b/3\rfloor}\lfloor b/3\rfloor!\,U(b)$
in the formulas for $W_j$ gives
\begin{align*}
 \frac{W_1}{T_1}
 &=2\frac{U(12L-4)}{U(3L-1)^4}
 =\frac{2}{(12L-1)(12L-2)}\frac{g_{3L}}{g_L}
 \equiv1\pmod{27},\\
 \frac{W_2}{T_2}
 &=20\frac{4L-2}{(L-1)^4}\frac{U(12L-5)}{U(3L-2)^4}
 \equiv2\pmod3.
\end{align*}
Indeed the exponents from stripping the factorials of $W_j$ are
$4L-2-4(L-1)=2$ in both cases, cancelling the power $3^{-2}$
in the ratio. The two small factorial quotients are $2!/0!$
and $5!/3!$. In the second line the unit-product quotient equals
\[
 \frac{g_{3L}}{g_L}\,
 \frac{(3L-1)^4}{(12L-1)(12L-2)(12L-4)}
 \equiv1\pmod3.
\]
Thus $W_1-T_1$ vanishes modulo $3^{E+3}$ and
$v_3(W_2-T_2)=E+2$. All omitted terms vanish at the former
precision, giving $v_3(D(X-1))=E+2$.

\smallskip
\noindent\textit{Positive shifts.}
For a formal variable $x$ set $F_{-1}=0$, $F_0=1$ and
$G_{-1}=1$, $G_0=0$. Generate both sequences by
\begin{equation}\label{eq:shift-recurrence}
 (x+j+1)^3 Y_{j+1}(x)=P(x+j)Y_j(x)-81(x+j)^3Y_{j-1}(x),
 \qquad P(y)=(2y+1)(7y^2+7y+3).
\end{equation}
Here $j\ge0$ and $Y$ stands for $F$ or $G$. By induction,
\[
 a_{x+j}=F_j(x)a_x+G_j(x)a_{x-1}\qquad(x\in\mathbb Z_{>0}).
\]
For $j\ge0$ both functions have common denominator
$Q_j(x)=\prod_{i=1}^j(x+i)^3$, with integral polynomial numerators.
The initial step gives $Q_1G_1=-81x^3$ and the recurrence preserves
divisibility of $Q_jG_j$ by $x^3$. Also $F_j(0)=a_j$.

For clarity, the first three Taylor expansions are
\[
 F_1(x)=3+4x+O(x^2),\quad F_2(x)=9+18x+O(x^2),\quad
 F_3(x)=3+\frac{94}{3}x+48x^2+O(x^3).
\]
To check the coefficients, the numerators through degree two
are $P(x)$, $P(x+1)P(x)-81(x+1)^6$, and
$P(x+2)Q_2(x)F_2(x)-81(x+2)^6P(x)$.
For $j=1,2$, $Q_j(0)$ is a ternary unit.
For $j=3$, $Q_3(3X)/27=(1+3X)^3(2+3X)^3(1+X)^3$
is a unit. Thus the error after the quadratic term in $F_3(3X)$
has valuation at least $3s-1$, by multiplying the difference by
$Q_3(3X)$ first and allowing one factor three in the coefficient
denominators. The quadratic term itself has valuation $2s+3$.
The $G_1(X)$ and $G_3(3X)$ terms have valuations at least $3s$
before multiplication by the corresponding preceding coefficients.
Since $F_1(X)=3+4X+O(3^{2s})$ in $\mathbb Z_3$, we obtain
\[
 D(X+1)\equiv 3D(X)+X(94a_{3X}-4a_X)
 \equiv 90X a_X\pmod{3^{v+s+3}}
\]
by \eqref{eq:ternary-central-estimate}. As $v_3(90)=2$ this gives
the asserted exact value.

Finally let $b=3v_3((3h)!)<s$. For $1\le i\le3h$ one has
$v_3(i)<s$, so $v_3(Q_j(x))=3v_3(j!)\le b$ for $j\le3h$
and $x=X,3X$. The polynomial $Q_j(F_j-a_j)$ has zero constant
term. Consequently $F_j(x)-a_j$ has valuation at least $s-b$,
while $G_j(x)$ has valuation at least $3s-b$.
Using \eqref{eq:ternary-central-estimate} once more gives
$D(X+h)\equiv a_X D(h)\pmod{3^{v+s-b}}$, proving the last claim.
\end{proof}

\begin{corollary}\label{cor:neighbour-constraint}
For any further solution $N$ and either sign, write
$N\pm1=3^s m$ with $3\nmid m$. If $s\ge3$, then
\[
 3^s<3s+5+v_3(g_m)\le3s+9+4\lfloor\log_3 m\rfloor.
\]
Moreover, if $N$ is the least further solution and $N=3^s m+h$
with \eqref{eq:neighbour-threshold}, $s\ge3$, $3\nmid m$,
$m\ge1$ and $h\ge2$, then $s<12h$.
\end{corollary}
\begin{proof}
The first assertion follows because
$v_3(g_m)=(4s_3(m)-s_3(4m))/2\le4(1+\lfloor\log_3m\rfloor)$.
For the second, $D(h)\ne0$ by minimality. Lemma~\ref{lem:size-eleven}
gives $|D(h)|<5\cdot11^{3h}$. Since
$5\cdot11^{3h}<3^{(15/2)h}$ for $h\ge2$
(the square of $11^3/3^{15/2}$ is less than $1/5$),
we have $v_3(D(h))<(15/2)h$. Also $3v_3((3h)!)\le9h/2$.
The last clause of Theorem~\ref{thm:ternary-neighbours} implies the claim.
\end{proof}

\subsection{The first interaction of separated digits at every prime}
\label{sec:interaction-prime}
We first retain the exact one-digit values. This gives an
arbitrary-gap formula even when the leading Bernoulli term
in a one-digit value vanishes.

\begin{theorem}\label{thm:interaction-prime}
Let $p\ge5$ be prime, $w\ge2$ and
$N=\sum_{i=1}^w b_i p^{t_i}$, where $0\le t_1<\cdots<t_w$,
$1\le b_i<p$ and $p\nmid a_{b_i}$.
Write $d_i=t_{i+1}-t_i$ for $i<w$ and $g=\min_{i<w}d_i$.
With $F_j$ as in \eqref{eq:shift-recurrence}, one has
\begin{equation}\label{eq:interaction-prime}
 \frac{a_N}{\prod_{i=1}^w a_{b_i p^{t_i}}}
 \equiv 1+p^g\sum_{\substack{i<w\\d_i=g}}
 b_{i+1}\frac{F'_{b_i}(0)}{a_{b_i}}\pmod{p^{g+1}}.
\end{equation}
\end{theorem}
\begin{proof}
All denominators on the left are units by Lucas reduction.
For $1\le b<p$ and $Y\ge1$, put $z=b+p^d Y$ with $d\ge1$.
Assume that $a_b,a_Y$ are units. Every $a_{p^j z}$ and
$a_{p^j b}$ is a unit since $a_z\equiv a_b a_Y\pmod p$.
In the Dwork congruence of Proposition~\ref{prop:lucas} take
$t=p^j b$, upper multiplier $Y$ and $k=j+d$. For $j\ge1$
division by the units gives
\[
 \frac{a_{p^j z}}{a_{p^j b}}
 \equiv \frac{a_{p^{j-1} z}}{a_{p^{j-1} b}}\pmod{p^{j+d}}.
\]
Iterating down to $j=0$ shows that for every $t\ge0$
\[
 \frac{a_{p^t z}}{a_{p^t b}}\equiv \frac{a_z}{a_b}\pmod{p^{d+1}}.
\]
Since $Q_b(0)$ is a $p$-adic unit, $F_b$ has integral Taylor
coefficients at zero and $G_b(x)$ is divisible by $x^3$ there.
Applying \eqref{eq:shift-recurrence} at $p^dY$ gives
\[
 \frac{a_z}{a_b}
 \equiv a_{p^dY}\left(1+p^d Y\frac{F'_b(0)}{a_b}\right)
 \pmod{p^{d+1}},
\]
where $2d\ge d+1$ bounds the discarded quadratic terms.
There is an additional normalization when $t>0$.
By the theorem of Alinquant and Osburn
\cite[Theorem~1.2]{AlinquantOsburn},
$a_{p^rY}-a_{p^{r-1}Y}\equiv0\pmod{p^{3r}}$ for $r\ge1$.
Hence $a_{p^dY}\equiv a_{p^{d+t}Y}\pmod{p^{d+1}}$
by summing from $r=d+1$ to $d+t$.
For $i<w$ now take
$t=t_i$, $d=d_i$, $b=b_i$ and
$Y=\sum_{k=i+1}^w b_k p^{t_k-t_{i+1}}$.
The upper factor $a_{p^{d+t}Y}$ is the coefficient of the remaining
digits. Iteration multiplies the correction factors. Products of
two corrections have valuation at least $2g\ge g+1$, terms with
$d_i>g$ disappear, and $Y\equiv b_{i+1}\pmod p$. This proves
\eqref{eq:interaction-prime}.
\end{proof}

\begin{corollary}\label{cor:interaction-prime}
Suppose the nonzero digits of $N$ are all one. For $w\ge2$ let
$A=\#\{i<w:d_i=g\}$. Then
\[
 \frac{a_{3N}}{a_N}
 \equiv (1+30A p^g)
 \prod_{i=1}^w\frac{a_{3p^{t_i}}}{a_{p^{t_i}}}
 \pmod{p^{g+1}}.
\]
Put $u=\#\{i:t_i>0\}$ and define the Bernoulli numbers by
$z/(\exp(z)-1)=\sum_{j\ge0} B_j z^j/j!$.
For $g\le2$,
\[
 D(N)\equiv 3^w\cdot30A p^g\pmod{p^{g+1}}.
\]
For $g\ge3$, and also for $w=1$ with the term involving $A$ omitted,
\[
 D(N)\equiv 3^w p^3
 \left(30A\mathbf1_{\{g=3\}}+520u B_{p-3}\right)\pmod{p^4}.
\]
In particular for $p>5$, $w\ge2$ and $g\le2$, a solution
requires $p\mid A$.
\end{corollary}
\begin{proof}
The digits in $3N$ are three, with no carries. Apply
\eqref{eq:interaction-prime} to $3N$ and $N$. The difference
of the local contributions is
$3F'_3(0)/a_3-F'_1(0)/a_1=94/3-4/3=30$.
For the one-digit factors we use only the height-one congruence
of \cite[Theorem~1.1]{LiuHeight} for $a_{pb}$, namely
\[
 a_{pb}-a_b\equiv\frac{p^3 B_{p-3}}6 b^3(39a_{b-1}-a_b)
 \pmod{p^4}.
\]
At $b=3$ and $b=1$ the difference of the two coefficients of
$p^3 B_{p-3}$ equals $(27(39\cdot9-3)-(39-3))/6=1560$.
At higher exponents the changes are divisible by $p^6$ by
\cite[Theorem~1.2]{AlinquantOsburn}. Since $a_{p^t}\equiv3\pmod p$,
\[
 \frac{a_{3p^t}}{a_{p^t}}\equiv 1+520p^3B_{p-3}\pmod{p^4}
 \qquad(t\ge1).
\]
For $t=0$ the ratio is one. Multiplying these congruences and
using $a_N\equiv3^w\pmod p$ proves both formulas.
\end{proof}

\begin{corollary}\label{cor:prime-power-restriction}
If $N>1$ satisfies $D(N)=0$, and $N$ or $N-1$ equals $p^r$
for a prime $p$ and $r\ge1$, then $p>5$, $p\ne13$, and
\[
 \begin{array}{ll}
 N=p^r &\Longrightarrow\quad B_{p-3}\equiv0\pmod p,\\
 N=1+p^r &\Longrightarrow\quad r\ge3,\qquad
 520 B_{p-3}+30\mathbf1_{\{r=3\}}\equiv0\pmod p.
 \end{array}
\]
In particular $N-1$ is composite.
\end{corollary}
\begin{proof}
At $p=2$ both patterns have at most two binary ones.
At $p=3$ use Corollary~\textup{IV.4.5} for $N=3^r$,
and Theorem~\ref{thm:ternary-neighbours} with $m=1$ for
$N=3^r+1$ when $r\ge3$. Here $v=1$ and
$3^r\ge3r+6$ for $r\ge3$. The smaller indices are covered by
Theorem~\textup{III.3.2}.
At $p=5,13$ the recurrence \eqref{dig:eq:Adelta-rec}, begun with
$1,3$ and iterated in integers through $3p$, gives
\[
 D(5)=-2181064725000,\qquad
 D(13)=27128392158028651163766292565214720.
\]
Thus $D(5)/5^4\equiv15\pmod{25}$ and
$D(13)/13^4\equiv28\pmod{169}$, of valuations one and zero
respectively. The congruence of Alinquant and Osburn gives
$D(p^r)\equiv D(p)\pmod{p^6}$ for $r\ge1$.
For $N=1+p^r$, $r\ge6$, the first formula of
Corollary~\ref{cor:interaction-prime} gives
$a_{3N}/a_N\equiv a_{3p^r}/a_{p^r}\pmod{p^6}$,
so this ratio cannot be one. Smaller $r$ fall in the same finite
exclusion range. All remaining cases follow from
Corollary~\ref{cor:interaction-prime}, since $520=2^3\cdot5\cdot13$.
\end{proof}

\subsection{Reflection and two-sided prime exclusions}
\label{sec:reflect-lucas}
\begin{proposition}\label{prop:reflected-lucas}
For any prime $p>3$ and $0\le j<p$,
\[
 a_{p-1-j}\equiv a_{p-1}81^{-j}a_j\pmod p,
 \qquad a_{p-1}^2\equiv1\pmod p.
\]
If $D(N)=0$ and $N=cp-e$ with $c,e\ge1$ and $3e<p$, then
\begin{equation}\label{eq:reflection-necessary}
 p\mid a_{3c-1}a_{3e-1}-81^{2e}a_{c-1}a_{e-1}.
\end{equation}
\end{proposition}
\begin{proof}
Let $z_j=81^j a_{p-1-j}$. In \eqref{dig:eq:Adelta-rec}
substitute $n=p-1-j$ for $0\le j\le p-2$.
Since $P(-1-j)=-P(j)$ and $(p-j)^3\equiv-j^3\pmod p$,
rearrangement gives
$(j+1)^3 z_{j+1}\equiv P(j)z_j-81j^3z_{j-1}\pmod p$,
omitting the last term for $j=0$. Thus $z_1\equiv3z_0$.
The coefficients $(j+1)^3$ are units, so induction gives
$z_j\equiv z_0 a_j$. At $j=p-1$ the left side is one by
Fermat's theorem, proving the second assertion.
The two low digits of $N$ and $3N$ are $p-e$ and $p-3e$,
with quotients $c-1$ and $3c-1$, respectively.
Lucas reduction followed by reflection gives
\[
 a_{c-1}a_{p-1}81^{1-e}a_{e-1}
 \equiv a_{3c-1}a_{p-1}81^{1-3e}a_{3e-1}\pmod p.
\]
Cancel the unit $a_{p-1}$ and multiply by $81^{3e-1}$.
\end{proof}

\begin{theorem}\label{thm:two-sided-exclusion}
For every solution $N>1$, all the following restrictions hold.
\begin{enumerate}
\item Every $N+e$ with $1\le e\le\lfloor\log_{72171} N\rfloor$
is composite. If $N$ is the least further solution, every $N-e$
with $1\le e\le\lfloor\log_{1331}(N/10)\rfloor$ is composite.
\item If $N=cp$ with $p$ prime and $c\ge2$, then $c>9\,600\,000$.
\item If $N=cp+e$ with $p$ prime and $c,e\ge1$, then
$c+e>3\,200\,000$. If $N=cp-e$ with the same hypotheses, then
$c+e>2\,000\,000$.
\end{enumerate}
In particular all $N-e$ for $1\le e\le3\,199\,999$ and all
$N+e$ for $1\le e\le2\,000\,000$ are composite.
\end{theorem}
\begin{proof}
Write $C=22/5$. For $p=N+e$ in the indicated range, $3e<p$
since $72171^e>2e$. With $c=1$ the integer in
\eqref{eq:reflection-necessary} is
$9a_{3e-1}-81^{2e}a_{e-1}$. Every coefficient is odd by
Lucas reduction at two. Hence $|a_{e-1}|\ge1$, whereas
\[
 9|a_{3e-1}|\le (9C/11)1331^e<6561^e
 \le81^{2e}|a_{e-1}|.
\]
The strict inequality follows from $9C\cdot1331/11<6561$
and $1331<6561$. The integer is nonzero, and its absolute
value is less than
$2\cdot81^{2e}C11^{e-1}=(2C/11)72171^e<N+e$.
This excludes $p$. If $N$ is minimal and $e\ge2$ in the
left interval, $D(e)\ne0$, $N\ge10\cdot1331^e>4e$ and
$|D(e)|\le C(11^{3e}+11^e)<5\cdot1331^e\le N/2$.
Proposition~\ref{prop:lucas} excludes a prime $N-e$.
At $e=1$ apply Corollary~\ref{cor:prime-power-restriction}.

For the remaining assertions suppose that the stated bound on
$c$ or $c+e$ fails. In each case $p>10^{9\,999\,990}$ by
Theorem~\textup{III.3.2}. In particular $p>3e$
when $e$ occurs. The inequalities
$\log_{10}11<1.0414$ and $\log_{10}3<0.4772$ follow from
$11^{5000}<10^{5207}$ and $3^{2500}<10^{1193}$.
If $N=cp$, the congruence of Alinquant and Osburn gives
$p^3\mid D(c)$, whereas
\[
 0<|D(c)|<5\cdot11^{3c}\le5\cdot11^{28\,800\,000}<p^3.
\]
The nonvanishing uses $2\le c\le9\,600\,000$ in the finite
exclusion theorem. For $N=cp+e$ the absolute value of the
difference in \eqref{eq:lucas-two-digits} is at most
$2C^2\cdot11^{3(c+e)}\le39\cdot11^{9\,600\,000}<p$.
For $N=cp-e$ the bound in \eqref{eq:reflection-necessary} is
\[
 C^2(11^{3(c+e)}+3^{8e}11^{c+e})
 \le 39\max(11^{6\,000\,000},3^{16\,000\,000}11^{2\,000\,000})<p.
\]
It suffices to prove nonvanishing of the two integer differences,
except at $c=e=1$ in the positive case, which gives the already
excluded prime $N-1$.

Here is the finite certificate for this step. Put $K=3\,200\,000$,
$M=2^{61}-1$ and compute $a_j$ modulo $M$ for $0\le j\le3K$
from \eqref{dig:eq:Adelta-rec}. Each inverse $x^{-1}$ used in this
calculation and the following table is computed as $y=x^{M-2}$
by repeated squaring and checked by $xy\equiv1\pmod M$.
Consequently the argument only requires these unit tests.
The last residue is $a_{3K}\equiv1955237046947832624\pmod M$.
For each row, sort the list in the first column for all $c$
in the indicated range. For every $e$ in the same range,
search the list by binary search for the second entry, reduced
modulo $M$. The product $81^{2e}$ starts at $6561$ and is
multiplied by $6561$ at each step.
\[
\begin{array}{cccc}
 \text{sorted list}&\text{query}&\text{range}&\text{matches}\\ \hline
 a_{3c}/a_c & 1 & 2\le c\le K & 0\\
 a_{3c}/a_c & a_e/a_{3e} & 2\le c,e\le K & 0\\
 a_{3c-1}/a_{c-1} & 81^{2e}a_{e-1}/a_{3e-1}
 & 1\le c,e\le K & 0
\end{array}
\]
The first row is a single query and treats either positive digit
equal to one by symmetry. The certificate is reproduced by
\texttt{ternary\_pairs.cpp} in the revision supplement.
An exact equality of integers would force a match after reduction,
so the table and the size bounds exclude all remaining cases.
The final consecutive ranges follow by taking $c=1$ and using
$72171^{2\,000\,000}<10^{10\,000\,000}<N$ on the right.
\end{proof}

\subsection{A uniform bound for shifted prime factors}
\label{sec:uniform-shift}
A two-digit Lucas comparison alone can become an identity if the
two products of small coefficients agree as integers. The next
digit overcomes this obstruction, because a derivative is nonzero
over the rationals. The argument is independent of the finite
product tests.

\begin{theorem}\label{thm:unbounded-lucas}
If $D(N)=0$ and $N=cp^r+e$ with $c,e\ge1$, $p$ prime, and
$r\in\{1,2\}$, then
\[
 p\le264\cdot11^{3c}400^{3e}.
\]
In particular, for every further solution $N$ each $N-e$ with
$1\le e\le\lfloor\log_{64\,000\,000}(N/10^6)\rfloor$ is composite.
\end{theorem}
\begin{proof}
Let $b_j=F'_j(0)$ for the rational functions of
\eqref{eq:shift-recurrence}. Recall from the proof of
Theorem~\ref{thm:dyadic-shift} that $A=\sum_{j\ge0}a_j z^j$,
$S=A\sqrt{1-14z+81z^2}$ and $\theta B=S^{-1}-1$, $B(0)=0$.
We first prove
\[
 b_j=[z^j](AB),\qquad
 v_2(b_j)=2-\lfloor\log_2 j\rfloor\quad(j\ge1).
\]
Indeed let $\mathcal L_x$ be the operator $\mathcal L$ of
\eqref{eq:dyadic-shift-factor} with $\theta$ replaced by $\theta+x$.
That identity, conjugated by $z^x$, holds formally for every $x$,
since its operator coefficients are polynomials in $x$ and it
holds at all positive integers. Put $E=\exp(xB)$. Since
$S(\theta+x)E=xE$, we have
\[
 \mathcal L_x(AE)=(1-14z+81z^2)AS^{-3}x^3E.
\]
Thus modulo $x^2$ the coefficients of $AE$ satisfy
\eqref{eq:shift-recurrence} with constant coefficient one and
preceding coefficient zero. Every $(x+j+1)^3$ is invertible in
$\mathbb Q[[x]]$, so $[z^j](AE)\equiv F_j(x)\pmod{x^2}$.
Taking the linear term proves the identity. In the convolution
$\sum_{i=1}^j a_{j-i}[z^i]B$ all $a_{j-i}$ are odd, and the proof
of Theorem~\ref{thm:dyadic-shift} gives $v_2([z^i]B)=2-v_2(i)$.
Only $i=2^{\lfloor\log_2 j\rfloor}$ attains the minimum.

Write $L_j=\operatorname{lcm}(1,\ldots,j)$ for $j\ge1$.
The expansion
\[
 (1-14z+81z^2)^{-1/2}=(1+z)^{-1}
 \sum_{k\ge0}\binom{2k}k
 \left(\frac{-4z(5z-1)}{(1+z)^2}\right)^k
\]
is integral, as is $A^{-1}$. Hence $i[z^i]B$ is integral
and $L_j b_j\in\mathbb Z$. We use $L_j\le4^j$.
Indeed for $j\ge2$, $k=\lceil j/2\rceil$, every prime whose
exponent increases from $L_k$ to $L_j$ acquires just one more
power. That power $q$ lies in $(k,j]$, so the term
$\lfloor j/q\rfloor-\lfloor k/q\rfloor-\lfloor(j-k)/q\rfloor=1$
in Legendre's formula supplies the factor in $\binom jk$.
Thus $L_j\mid L_k\binom jk$. For even $j$ use
$\binom jk\le2^j$, and for odd $j$ use $\binom jk\le2^{j-1}$
from the two equal central terms. Induction gives the bound.

On $|z|\le1/100$, Lemma~\ref{lem:size-eleven} gives
$|A-1|\le(22/5)11/89<0.55$, while
$|1-14z+81z^2|\ge1-0.14-0.0081>0.85$.
Hence $|S^{-1}|<3$ there, so Cauchy's estimate yields
$|[z^i]B|\le3\cdot100^i/i$ for $i\ge1$. Summing the
convolution gives $|b_j|\le(66/5)100^j/(1-11/100)<15\cdot100^j$.

Suppose now that $p>264\cdot11^{3c}400^{3e}$, so $p>\max(3e,c,3)$.
For $y=cp^r$ the recurrence and the congruence of Alinquant
and Osburn give
\[
 a_{y+e}\equiv(a_e+yb_e)a_c,\quad
 a_{3y+3e}\equiv(a_{3e}+3yb_{3e})a_{3c}\pmod{p^{r+1}},
\]
because $r+1\le3$, $2r\ge r+1$ and the Taylor denominators
are units. The constant difference $a_{3c}a_{3e}-a_ca_e$ is
divisible by $p$ and has absolute value at most
$39\cdot11^{3(c+e)}<p$, so it must vanish. Cancelling $cp^r$
in the remaining congruence gives
\[
 p\mid J,\qquad J=L_{3e}(3a_{3c}b_{3e}-a_cb_e)\in\mathbb Z.
\]
The valuations of the two terms in parentheses are distinct,
since $\lfloor\log_2(3e)\rfloor>\lfloor\log_2 e\rfloor$.
Consequently $J\ne0$, yet
\[
 |J|\le4^{3e}\cdot4\cdot(22/5)11^{3c}\cdot15\cdot100^{3e}
 =264\cdot11^{3c}400^{3e}<p.
\]
This contradiction proves the estimate. In the last assertion
$N\ge10^6\cdot400^{3e}$ gives $N-e>N/2$ and
$264\cdot11^3 400^{3e}<N/2$. Taking $c=r=1$ excludes a prime $N-e$.
\end{proof}

\subsection{Valuation law along a shifted prime-power progression}
\label{sec:shift-prime-tower}
The same derivative also controls the effect of varying the exponent
at a fixed prime. The following statement includes shifts longer
than the prime, where one must account for denominators.

\begin{theorem}\label{thm:shift-prime-tower}
Fix a prime $p$ and integers $c,e\ge1$ with $p\nmid c$.
Use $b_j=F'_j(0)$ as in the proof of
Theorem~\ref{thm:unbounded-lucas}. Put
\[
 t=\lfloor\log_p(3e)\rfloor,\qquad m_e=\min(v_p(a_e),v_p(a_{3e})),\qquad
 \delta_e=v_p(3a_e b_{3e}-a_{3e}b_e).
\]
The limits
$U=\lim_{r\to\infty}a_{3cp^r}$ and $V=\lim_{r\to\infty}a_{cp^r}$
exist in $\mathbb Z_p$. Assume $u=\min(v_p(U),v_p(V))<\infty$
and write $\lambda=v_p(a_{3e}U-a_eV)$, allowing $\lambda=+\infty$.
For every integer $r\ge1$ with
\[
 r>\max\{t,\,2t+u+\delta_e\}
\]
one has
\begin{equation}\label{eq:shift-prime-tower}
 v_p(D(cp^r+e))=\min\{\lambda,\,r+u+\delta_e-m_e\}
 \qquad\text{if }\lambda\ne r+u+\delta_e-m_e .
\end{equation}
In particular, at most one such $r$ can give equality $a_{3N}=a_N$
at $N=cp^r+e$.

At $p=2$ one always has $u=0$. At $p=3$ one always has
$u=v_3(g_c)$ and $U=V$. At $p\ge5$ a sufficient finite test is
\[
 \min(v_p(a_{3cp^j}),v_p(a_{cp^j}))<3(j+1)
 \quad\text{for some }j\ge0,
\]
in which case this minimum equals $u$. In particular the assumption
on the limits holds at every prime when $c=1$.
\end{theorem}
\begin{proof}
First, $3a_e b_{3e}-a_{3e}b_e$ is a nonzero rational number by
the unequal binary valuations proved in
Theorem~\ref{thm:unbounded-lucas}. For $p\ge5$, successive
increments from height $j$ to $j+1$ are divisible by $p^{3(j+1)}$
by \cite[Theorem~1.2]{AlinquantOsburn}. This proves convergence
and the stated finite test. At two, the same convergence follows
from \eqref{eq:dyadic-extra} with exponent $3(j+1)-1$ for $j\ge1$,
and all coefficients are odd. At three, the centre estimate in
the proof of Theorem~\ref{thm:ternary-neighbours} gives, for
all sufficiently large $j$,
\[
 a_{3^j c}\equiv(-1)^c g_{3^{j-1}c}
 \pmod{3^{v_3(g_c)+3j-1}},\qquad
 g_{3^jc}/g_{3^{j-1}c}\equiv1\pmod{3^{2j}}.
\]
The sequence converges since its successive differences tend
to zero in $\mathbb Z_3$, and the two limits are identical.
For each prime we conclude that
\[
 a_{3cp^r}\equiv U,\qquad a_{cp^r}\equiv V\pmod{p^{2r}}
 \qquad(r\ge1).
\]
At three this congruence also holds at the initial heights:
with $L=3^{j-1}c$ the large-index terms $i\ge3^{j-1}$ in the
centre estimate have valuation at least $3^j\ge2j$ even without
\eqref{eq:neighbour-threshold}, and the smaller positive indices
have valuation at least $v_3(g_c)+3j-1\ge2j$.
Thus $a_{3^jc}\equiv(-1)^c g_{3^{j-1}c}\pmod{3^{2j}}$
for all $j\ge1$, and the unit-product comparison holds unchanged.

The following sharper estimate avoids the accumulated factorial
denominators of the recurrence. Work modulo $z^{3e+1}$ and put
$y=cp^r$ or $3cp^r$. With the notation $A,B,S$ of the proof
of Theorem~\ref{thm:unbounded-lucas}, write
\[
 C_y(z)=\sum_{i\ge0} a_{y+i}z^i,\quad
 \mathcal D_y=S(\theta+y),\quad
 T_y=C_y/A-a_y\exp(yB).
\]
The series $A$, $A^{-1}$, $S$ and $S^{-1}$ are integral at every
prime, by the integral expansion of the reciprocal square root
above. Each coefficient of $B$ through degree $3e$ has valuation
at least $-t$, as $i[z^i]B$ is integral.
In particular $v_p(b_e),v_p(b_{3e})\ge-t$. For $p=2$ the stronger
bound on $[z^i]B$ is $2-t$. Put $d=r-t\ge1$. For $p\ge3$
the coefficients of $(yB)^k/k!$, $k\ge2$, have valuation at
least $kd-\lfloor(k-1)/2\rfloor\ge2d$, by Legendre's formula.
For $p=2$ the bound is $k(d+2)-(k-1)\ge2d$. Hence
$\exp(yB)\equiv1+yB\pmod{p^{2d}}$.

Multiplying \eqref{eq:dyadic-shift-err} by $a_y$ before estimating
its coefficients gives the identity over $\mathbb Q$,
\[
 \mathcal D_y^3 T_y
 = y^3\left(A^2\sqrt{1-14z+81z^2}\,(a_y-81z a_{y-1})
                   -a_y\exp(yB)\right).
\]
The expression in parentheses is integral at $p$ and has constant
term zero. On series with zero constant term the inverse of
$\mathcal D_y$ multiplies by $S^{-1}$ and divides the coefficient
of $z^i$ by $y+i$. As $v_p(y+i)=v_p(i)\le t$ for $1\le i\le3e$,
three applications give $T_y\equiv0\pmod{p^{3d}}$. Thus
\[
 a_{y+h}\equiv a_y(a_h+y b_h)\pmod{p^{2r-2t}}
 \qquad(1\le h\le3e).
\]
Inserting the two limits in the resulting expressions gives
\[
 D(cp^r+e)\equiv C+cp^r H\pmod{p^{2r-2t}},\qquad
 C=a_{3e}U-a_eV,\quad H=3b_{3e}U-b_eV .
\]
We have $v_p(H)\ge u-t$ and $2r-2t>r+u+\delta_e-m_e$.
If $\lambda\le u+\delta_e+t$, then both $r+u+\delta_e-m_e$
and $r+v_p(H)$ exceed $\lambda$. For the first inequality use
$m_e\le\delta_e+t$, which follows from $v_p(b_h)\ge-t$;
for the second use $r>2t+u+\delta_e$. This proves the formula
in this case. If $\lambda>u+\delta_e+t$, put
$J_e=3a_e b_{3e}-a_{3e}b_e$. Then
\[
 a_eH-b_eC=J_e U,\qquad
 a_{3e}H-3b_{3e}C=J_e V.
\]
The terms involving $C$ have valuation strictly greater than
$u+\delta_e$, the minimum on the right. Thus
$m_e+v_p(H)=u+\delta_e$. The valuation of $C+cp^rH$ is the
smaller of the two valuations whenever they differ. This gives
\eqref{eq:shift-prime-tower}. The excluded tie is possible at
only one integer $r$.
\end{proof}

\begin{corollary}\label{cor:one-plus-prime-tower}
For every prime $p\ge7$ at most one exponent $r\ge1$ can give
$D(1+p^r)=0$. More precisely, with
$\lambda_p=v_p(\lim_{j\to\infty}D(p^j))$ one has
\[
 v_p(D(1+p^r))=\min(r,\lambda_p)\qquad(r\ne\lambda_p).
\]
If $p\ne13$ and $B_{p-3}\not\equiv0\pmod p$, the only
candidate is $r=3$.
\end{corollary}
\begin{proof}
Take $c=e=1$. Then $u=m_e=t=0$, while
$3a_1b_3-a_3 b_1=270$ is a unit for $p\ge7$.
Also $C=3(U-V)$, so $\lambda=\lambda_p$.
The height-one formula above gives
$U-V\equiv1560p^3B_{p-3}\pmod{p^4}$ and
$1560=2^3\cdot3\cdot5\cdot13$, proving the last assertion.
\end{proof}

\section{Polynomial indices on prime-power progressions}
\label{sec:polynomial-progression}
To remove the nonvanishing condition on the two limits for
$p\ge5$, we use the transfer on adjacent coefficients proved in
Theorem~\ref{thm:autotransfer} of Appendix~\ref{app:adjacent}. We give
the interpolation argument, including the treatment of negative
shifts and the bound on the number of possible solutions.

Write $Y(x)=(a_x,a_{x-1})^{\mathsf t}$ for integers $x\ge1$.
A restricted integral series in one or several variables has
coefficients in $\mathbb Z_p$ tending to zero as total degree
tends to infinity. Its coefficient norm is the supremum of their
$p$-adic absolute values. Addition and multiplication preserve
this ring. Substitution of restricted integral series for the
variables also preserves it, since all substituted monomials
have norm at most one and the coefficients of the original
series tend to zero.

For $p\ge5$ this transfer gives
$Y(px)=M(x)Y(x)$, where $M$ is a two-by-two matrix of
restricted integral series and $M(X)-I$ is divisible by $pX$
in that ring. Put
\[
 \Pi(X)=\lim_{j\to\infty}M(p^{j-1}X)\cdots M(pX)M(X),
 \qquad V(X,Z)=\Pi(XZ)^{-1}\Pi(X).
\]
Indeed the next left factor differs from $I$ by a multiple
of $p^{j+1}$, while every partial product has norm at most one.
The product therefore converges in coefficient norm, and the
inverse of its limit exists by the geometric series since
$\Pi\equiv I\pmod p$. Splitting off the rightmost $r$ factors
gives, including $r=0$,
\begin{equation}\label{eq:power-transition}
 Y(p^r x)=V(x,p^r)Y(x)\qquad(x\ge1).
\end{equation}

For each integer $h$ define a matrix $U_h(X)$ and a scalar
$q_h(X)$ over $\mathbb Z[X]$ as follows. Use $U_0=I$, $q_0=1$.
For the forward step and the backward step set
\begin{align*}
 U_1(X)&=\begin{pmatrix}P(X)&-81X^3\\(X+1)^3&0\end{pmatrix},
 &q_1(X)&=(X+1)^3,\\
 U_{-1}(X)&=\begin{pmatrix}0&81(X-1)^3\\-X^3&P(X-1)\end{pmatrix},
 &q_{-1}(X)&=81(X-1)^3,
\end{align*}
where $P$ is the cubic in \eqref{eq:shift-recurrence}.
For $\epsilon=1$ or $-1$ and $i\ge1$ set
\[
 U_{(i+1)\epsilon}(X)=U_\epsilon(X+i\epsilon)U_{i\epsilon}(X),
 \qquad q_{(i+1)\epsilon}(X)=q_\epsilon(X+i\epsilon)q_{i\epsilon}(X).
\]
The recurrence \eqref{dig:eq:Adelta-rec} gives each single
step by solving for the next or previous coefficient, hence
\begin{equation}\label{eq:integral-transition}
 q_h(x)Y(x+h)=U_h(x)Y(x)\qquad(x,x+h\ge1).
\end{equation}
In this range $q_h(x)\ne0$, and $q_h(0)\ne0$ for every $h$,
since the factors at zero are $j^3$ or $81(-j)^3$ for
$1\le j\le|h|$.

\begin{theorem}\label{thm:polynomial-progression}
Let $p\ge5$ be prime and $f\in\mathbb Z[Z]$ nonconstant
with positive leading coefficient. Only finitely many integers
$r\ge0$ with $f(p^r)\ge1$ satisfy $D(f(p^r))=0$.
There is an effective upper bound on their number.
Moreover there are integers $d\ge0$ and $b$ such that
\[
 v_p(D(f(p^r)))=dr+b
\]
for all sufficiently large $r$.
\end{theorem}
\begin{proof}
We construct a polynomial $Q_f$ with integer coefficients and
$Q_f(0)\ne0$, and a column $H_f$ of restricted integral series,
such that
\[
 Q_f(p^r)Y(f(p^r))=H_f(p^r),\qquad Q_f(p^r)\ne0
\]
for every sufficiently large $r$. The constant case $f=c>0$
uses $Q_f=1$ and $H_f=Y(c)$. Write a nonconstant polynomial as
$f(Z)=Zg(Z)+h$ with $h=f(0)$. Equations
\eqref{eq:power-transition} and \eqref{eq:integral-transition}
give the following induction:
\begin{align*}
 Q_f(Z)&=q_h(Zg(Z))Q_g(Z),\\
 H_f(Z)&=U_h(Zg(Z))V(g(Z),Z)H_g(Z).
\end{align*}
All compositions are in the indicated rings. The required
positivity at every step holds for $r\ge r_0$, where we may
take any $r_0\ge1$ with $p^{r_0}>1+\sum_i|[Z^i]f|$.
Indeed, for a nonconstant intermediate polynomial of degree $j$
the leading term is at least $p^{rj}$ and the remaining terms
have total absolute value at most $p^{r(j-1)}\sum_i|[Z^i]f|$.
The same bound works for $3f$, since all intermediate arguments
are tripled.

Writing $H_{f,1}$ for the first coordinate, set
\[
 R=Q_fQ_{3f},\qquad
 T=Q_f H_{3f,1}-Q_{3f}H_{f,1}.
\]
Then $T(p^r)=R(p^r)D(f(p^r))$ for $r\ge r_0$.
If $T$ vanished identically, all sufficiently large exponents
would give solutions. Since $f(p^r)$ is eventually strictly
increasing and grows as a positive constant times
$p^{r\deg f}$, this would give at least a constant multiple of
$\log X$ solutions through $X$. This contradicts
Theorem~\textup{III.2.1}. Hence $T$ is nonzero.
Write $T(Z)=\sum_{i\ge d}t_i Z^i$ with $t_d\ne0$.
When $r>v_p(t_d)$ the leading term has strictly smaller
valuation than all later terms, because
$dr+v_p(t_d)<(d+1)r$. Also $v_p(R(p^r))=v_p(R(0))$
once $r>v_p(R(0))$. This proves the asserted valuation law with
$b=v_p(t_d)-v_p(R(0))$ and in particular finiteness.

For the effective count, find any $j\ge r_0$ with
$D(f(p^j))\ne0$ by evaluating \eqref{dig:eq:Adelta-rec}
in integers, starting at $j=r_0$ and increasing $j$ until
the first nonzero value. The preceding argument proves termination.
Compute
\[
 L=v_p\bigl(R(p^j)D(f(p^j))\bigr).
\]
There are at most $L$ distinct zeros of $T$ in $p\mathbb Z_p$.
Indeed if $z\in p\mathbb Z_p$ is a zero, division by $Z-z$
preserves restricted integrality: the quotient coefficient at
degree $i$ is $\sum_{k\ge i+1} t_k z^{k-i-1}$, where missing
coefficients are zero. This sum converges, and its norm tends to
zero with $i$ by the tail bound on the $t_k$. Repeating for any
finite list of distinct zeros and evaluating at $p^j$ gives
at least one factor $p$ for each zero, proving the bound.
The exponents $0\le r<r_0$ add at most $r_0$ further solutions.
This bounds the number of solutions, without claiming an
effective bound on the largest possible exponent.
\end{proof}

Taking $f(Z)=cZ+e$ proves finiteness for every fixed pair
$c\ge1$, $e\in\mathbb Z$, independently of the condition on
the two limits in Theorem~\ref{thm:shift-prime-tower}. For any
finite list of primes and polynomials as above the sum of the
respective bounds controls the number of solutions in the union.

\subsection{Finiteness for any fixed number of signed powers}
\label{sec:multi}
We now allow the gaps to vary independently. The relevant analytic
fact needs neither a zero count in several variables nor any
hypothesis on the leading coefficient at the origin.

\begin{lemma}\label{lem:ray}
Let $f=\sum_{\nu\in\mathbb Z_{\ge0}^l}c_\nu X^\nu$ have coefficients
in $\mathbb Z_p$, and put $p^{\mathbf n}=(p^{n_1},\ldots,p^{n_l})$
for $\mathbf n\in\mathbb Z_{>0}^l$. Suppose
$f(p^{\mathbf n_j})=0$ with $\min_i n_{j,i}\to\infty$.
There exist vectors $\mathbf a,\mathbf b\in\mathbb Z_{>0}^l$
such that $f(p^{\mathbf a+h\mathbf b})=0$ for every integer $h\ge0$.
The entries of $\mathbf a$ can be required to exceed any fixed bound.
\end{lemma}
\begin{proof}
The series converges unconditionally at each such point, since the
valuation of a term is at least $|\nu|=\sum_i\nu_i$.
Enumerate the countable set $\mathbb Z^l$. For each successive
vector $v$ pass to an infinite subsequence on which
$v\cdot\mathbf n_j$ is constant or tends to $+\infty$ or $-\infty$.
Indeed an integer value either occurs infinitely often or a
subsequence escapes in one direction. Taking diagonal indices in
increasing order ensures the stated behavior for each fixed $v$,
with constancy understood eventually.

Let $L$ be the subgroup of eventual constancies. It is finitely
generated. To see this, project onto the first coordinate, lift a
generator of the image if nonzero and use induction on the kernel
in the remaining coordinates. Discard an initial segment so that
each generator is constant on the whole remaining sequence.
Fix one remaining vector $\mathbf a$ as large as required and set
\[
 \mathcal E=\{\mathbf n\in\mathbb Z_{>0}^l:
 v\cdot(\mathbf n-\mathbf a)=0 \text{ for all }v\in L\}.
\]
For each class of exponents modulo $L$ choose a representative
$\nu$ in the nonnegative orthant minimizing $\nu\cdot\mathbf a$
among its members. On $\mathcal E$ this class contributes
\[
 C_\nu p^{\nu\cdot\mathbf n},\qquad
 C_\nu=\sum_{\mu\equiv\nu\bmod L}
 c_\mu p^{(\mu-\nu)\cdot\mathbf a}\in\mathbb Z_p .
\]
Here the sum is over nonnegative exponents. The minimum guarantees
integrality, and the positivity of $\mathbf a$ implies convergence.

Suppose some $C_\nu$ is nonzero. The set of representatives with
$C_\nu\ne0$ has only finitely many coordinatewise minimal elements.
Indeed every infinite sequence of distinct vectors in the orthant
has a nondecreasing subsequence in each coordinate simultaneously,
by retaining a constant or increasing subsequence in each coordinate
in turn. Distinct minimal elements cannot form such a sequence.
Every representative dominates a minimal one by descent in $|\nu|$.
For a nonminimal representative dominating $\mu$, its term has
valuation at least $\mu\cdot\mathbf n_j+\min_i n_{j,i}$, strictly
larger than that of the term at $\mu$ for all sufficiently large $j$,
uniformly since there are only finitely many minima. Between any
two distinct minima the difference of their valuations tends to
one of the two infinities, because their difference is outside $L$.
Thus a unique term has smallest valuation for large $j$. This
contradicts the vanishing of the sum, even for an infinite series,
by reduction modulo one power of $p$ beyond that valuation.

All $C_\nu$ therefore vanish, so the series vanishes throughout
$\mathcal E$. Choose $\mathbf n_j$ strictly larger than $\mathbf a$
in each coordinate. For $\mathbf b=\mathbf n_j-\mathbf a$ every
$\mathbf a+h\mathbf b$ belongs to $\mathcal E$, as required.
\end{proof}

\begin{theorem}[Finiteness with bounded signed weight]\label{thm:fixed-weight}
Fix a prime $p\ge5$, a finite alphabet $\mathcal A\subset\mathbb Z$
and an integer $w\ge1$. Let $b_i\ge1$ and $e_i$ be fixed integers
for $1\le i\le s$, with $b_s>b_i$ for $i<s$.
Let $P_0,\ldots,P_s\in\mathbb Q[X]$, $P_s\ne0$.
There are only finitely many distinct positive integers
\[
 N=\sum_{j=1}^v d_jp^{r_j},\qquad
 v\le w,\quad d_j\in\mathcal A,\quad r_j\in\mathbb Z_{\ge0},
\]
with $b_iN+e_i\ge0$ for all $i$, satisfying
\begin{equation}\label{eq:affine-dilates}
 P_0(N)+\sum_{i=1}^s P_i(N)a_{b_i N+e_i}=0 .
\end{equation}
\end{theorem}
\begin{proof}
First bound the number of solutions of \eqref{eq:affine-dilates}
up to $X$ without imposing a digit condition. Put $b'=\max_{i<s} b_i$
or $b'=0$ if $s=1$. Outside a finite set the leading polynomial
is nonzero, and the ratios $P_i(N)/P_s(N)$ have absolute value
bounded by a fixed power of $N$ times a constant, by their leading
terms. By \textup{(III.5)}, $|a_j|=O(9^j)$.
Consequently for some constants $C,A$ one has
\[
 |a_{b_sN+e_s}|\le C N^A 9^{b'N}
 \le 9^{b_sN+e_s}(b_sN+e_s)^{-82}
\]
for all sufficiently large solutions, since $b_s>b'$.
Theorem~\textup{III.2.1} bounds their number by
$O(1+\log\log(3X))$, using the injectivity of $N\mapsto b_sN+e_s$.

Suppose infinitely many distinct solutions have the prescribed
representations. Order their exponents and adjoin the exponent
zero with coefficient zero if necessary. Pass to a subsequence
with fixed length and coefficients. Each successive gap may be
made constant or tending to infinity by a further subsequence,
since there are only finitely many gaps. Combine adjacent terms at
fixed distance using $d p^{r+t}+d'p^r=(dp^t+d')p^r$.
Remove zero groups, retaining a zero final digit at exponent zero
when needed. If a last group vanishes, insertion at exponent zero
still leaves its preceding gap tending to infinity. The result
has fixed integer coefficients $c_0>0,c_1,\ldots,c_l$, $l\ge1$,
and the form
\[
 x_0=c_0,\qquad x_j=p^{n_j} x_{j-1}+c_j\quad(1\le j\le l),
 \qquad N=x_l,\qquad \min_j n_j\longrightarrow\infty.
\]
The leading coefficient is positive by positivity of $N$ and
dominance of the highest power. All intermediate indices are
positive whenever all gaps exceed a common fixed bound.

Replace $p^{n_j}$ by an indeterminate $Z_j$. For the index
$b_iN+e_i$ start with $b_ic_0$ and use the same rule with digits
$h_j=b_i c_j$ for $j<l$ and $h_l=b_i c_l+e_i$. Denote the
successive polynomial indices by $X_0,\ldots,X_l$. At a step from
$X=X_{j-1}$ to $Z_j X+h_j$, the formula of the preceding
subsection multiplies the column $Y(X)$ by
\[
 \frac{U_{h_j}(Z_jX)}{q_{h_j}(Z_jX)}\,V(X,Z_j).
\]
This identity is used at positive integral indices. Its numerator
is a matrix of restricted series in the $Z_j$, since each
substituted polynomial is integral and hence has coefficient norm
at most one. To justify substitution, approximate each restricted
series by polynomials. Substitution does not increase the norm of
a difference, so the resulting polynomials are Cauchy. Every
denominator is nonzero at all sufficiently large gaps, because
every shifted index and all intervening indices are then positive.
Clear the finitely many denominators and the fixed rational
denominators of the $P_i$. The left side of
\eqref{eq:affine-dilates} becomes an integral restricted series
$f(Z_1,\ldots,Z_l)$ whose zeros at sufficiently large gaps are
exactly the solutions.

Lemma~\ref{lem:ray} now gives solutions for
$n_j=\alpha_j+h\beta_j$, $h\ge0$, all $\beta_j>0$, starting beyond
the fixed positivity bound. In the expression for $N$ the highest
power has exponent $\sum_j\alpha_j+h\sum_j\beta_j$.
Every lower exponent has strictly smaller slope in $h$. Thus
\[
 N(h)=c_0p^{\sum_j\alpha_j+h\sum_j\beta_j}(1+o(1)).
\]
In particular the ratio $N(h+1)/N(h)$ tends to
$p^{\sum_j\beta_j}>1$, so these values are eventually distinct
and yield at least a constant times $\log X$ solutions below $X$.
This contradicts the first bound.
\end{proof}

\begin{corollary}\label{cor:weight-growth}
For each fixed prime $p\ge5$, along any sequence of distinct
positive solutions of $a_{3N}=a_N$ the number of nonzero base-$p$
digits tends to infinity. So does the least number of terms
$\pm p^r$ representing $N$. Both statements remain valid for $N+e$ with
any fixed integer $e$, once $N+e>0$. In particular, for any fixed
polynomial $R\in\mathbb Z[X_1,\ldots,X_d]$ only finitely many
distinct positive solutions have the form
$R(p^{r_1},\ldots,p^{r_d})$ with arbitrary nonnegative exponents.
\end{corollary}
\begin{proof}
Take $b_1=1,b_2=3$, $P_1=-1,P_2=1$, $P_0=0$, with both shifts zero.
The alphabets $\{1,\ldots,p-1\}$ and $\{-1,1\}$ give the two
claims for $N$. A representation of $N+e$ gives one for $N$
by adding the fixed coefficient $-e$ at exponent zero, so a
bounded number of terms on an infinite subsequence would contradict
Theorem~\ref{thm:fixed-weight}. Finally each monomial of $R$
contributes one signed coefficient from a fixed finite alphabet
times a power of $p$, and the number of monomials is fixed.
\end{proof}

For example, a string of digits $p-1$ from position $i$ to
position $j$ contributes $p^{j+1}-p^i$. Thus any fixed bound on
the number of such strings together with a fixed bound on the
number of other nonzero digits again permits only finitely many
solutions. The proof does not give a uniform bound as the number
of terms grows.

\subsection{A local transfer at two and arbitrary binary runs}
\label{sec:local-two}
The proof for primes at least five uses a transfer on the entire
unit disc. For the finiteness statements a disc about zero suffices.
We construct such a transfer at two. The two issues are the loss
from the denominators in moment reduction and the lack of a single
analytic branch of $3^y$ on $\mathbb Z_2$.

\begin{lemma}\label{lem:two-transfer}
There is an integer $B\ge1$ and a two-by-two matrix $M_2(Z)$
of restricted integral series with
$M_2(Z)-I\in2Z\,\mathrm{Mat}_{2\times2}(\mathbb Z_2\langle Z\rangle)$ such that
\[
 Y(2^{B+1}n)=M_2(n)Y(2^B n)\qquad(n\ge1).
\]
\end{lemma}
\begin{proof}
Throughout this proof $v=v_2$. For $y\ge0$ write
$[F]_y=\sum_{0\le3k\le y}T(y,k)F(y,k)$ with $T$ the summand in
\eqref{dig:eq:Adelta-sum}. We use the polynomial $Z_*$ of
\eqref{eq:auto-Z} and the rational identities proved in
Appendix~\ref{app:adjacent} for every prime other than three.
In particular $[Z_*]_y=y^3a_{y-1}$ for $y\ge1$, while
\eqref{eq:auto-moment} reduces $k^d$ for $d\ge3$.

\smallskip\noindent\emph{A gain in the denominator.}
Let $R_d(y)$ be the row reducing $k^d$ to $1,k,k^2$, using the
three coordinate rows for $d=0,1,2$. Set $f_0=1$, $f_d=(d-1)!$
for $d\ge1$, and $T_d=f_dR_d$. We claim coefficientwise that
\begin{equation}\label{eq:binary-reduction-gain}
 T_d\in2^{\lfloor(d-1)/4\rfloor}\mathbb Z_2[y]^{1\times3}
 \qquad(d\ge1).
\end{equation}
The top coefficient in the relation at degree $d$ is $-27(d-1)$.
After division by $27$, the coefficients at $k^{d-1},k^{d-2}$
are
\[
 C_1=\binom{d-3}2+\frac{18y^2+18y-33}{27},\qquad
 C_2=-\binom{d-3}3+\frac{-8y^3+6y^2+14y-6}{27}.
\]
Denote all lower coefficients at $k^i$ after the same division by
$C_{d-i}\in\mathbb Z_2[y]$. Then
\[
 T_d=\sum_{i=0}^{d-1} C_{d-i}\frac{(d-2)!}{f_i}T_i .
\]
For $i\ge1$ the factorial quotient contains the multiples of four
in $[i,d-2]$, supplying
$\lfloor(d-2)/4\rfloor-\lfloor(i-1)/4\rfloor$ factors of two.
For $i=0$ use the same count as for $i=1$. This proves the
induction except when $d\equiv1\pmod4$, $d\ge5$.
In that case $d-3\equiv2\pmod4$, so $\binom{d-3}2$ is odd
and $\binom{d-3}3$ is even. Thus $C_1,C_2$ are even. For
$i\le d-3$ the quotient contains the additional even integer
$d-3$, which is not a multiple of four. This proves the claim.
In particular the valuation of every coefficient of $R_d$ is
at least $-3d/4-1$ using $v((d-1)!)\le d-1$.

\smallskip\noindent\emph{The central digit.}
For integer $y\ge0$ and $0\le3k\le y$ put
$W(y,k)=T(2y,2k)/T(y,k)$. The successive summand ratios give
\begin{align}
 W(y,0)&=3^y,\qquad
 \frac{W(y,k+1)}{W(y,k)}=G(y,k),\notag\\
 G(y,z)&=\frac{(2z+2y+1)(2z+1-2y/3)
 (2z+1/3-2y/3)(2z+5/3-2y/3)}{(2z+1)^4}.
 \label{eq:binary-G}
\end{align}
Indeed the ratio $T(y,k+1)/T(y,k)$ is
$\prod_{i=1}^4(k+\beta_i(y))/(k+1)^4$, where
\[
 \beta(y)=(y+1,-y/3,(1-y)/3,(2-y)/3).
\]
Among the two consecutive fine factors for each coordinate the
even one gives the corresponding coarse factor after division
by two, with the last two coordinates interchanged. The odd
factors give $G$. This defines $W(y,k)$ by products for all
nonnegative $k$, including beyond the support. The odd fine digit
has weight relative to the same coarse term equal to
\[
 W(y,k)\,J(y,k),\qquad
 J(y,k)=\frac{\prod_i(2k+\beta_i(2y))}{(2k+1)^4}.
\]
At an upper boundary the numerator of $J$ vanishes if necessary.

These are exactly $W_2$ and $J_{2,1}$ from
\eqref{eq:auto-W} and \eqref{eq:auto-J}. By
Lemma~\ref{lem:auto-projection}, for every fixed integer $y\ge0$
the extension to $k$ satisfies $v([k^h]W(y,k))\ge h$.

\smallskip\noindent\emph{Analytic dependence on the centre.}
Set $y=2^6 X$ and use $3^y=(-3)^y=\exp(y\log(-3))$ on this
disc. We prove a uniform estimate for the coefficients of $k^h$
in $W(2^6X,k)$, now with the norm taken also in $X$. The four
factors of $G(y,z)/G(0,z)$ have the form
$1+2y c/(2z+d)$, with $c,d$ dyadic units. In the logarithm of
each such factor the term of degree $i\ge1$ in $X$ and degree
$j\ge0$ in $z$ has valuation at least
$7i-v(i)+j\ge7+j$, since the expansion of $(2z+d)^{-i}$
has coefficients divisible by $2^j$.
To sum $z^j$ over $0\le z<k$, write
\[
 \sum_{z=0}^{k-1}z^j
 =\sum_{i=0}^j \left\{\begin{matrix}j\\i\end{matrix}\right\}
 \frac{k(k-1)\cdots(k-i)}{i+1},
\]
where the braces are the integral Stirling numbers of the second
kind. This follows by expanding in falling factorials and summing
binomial coefficients. The loss is at most
$\lfloor\log_2(j+1)\rfloor$. The resulting series $L(X,k)$ for
the sum of the logarithms has no constant term in $k$. Write $L_j$ for the contribution from degree $j$ in $z$. Then
\[
 v([X^i k^h]L_j)\ge 7+j-\lfloor\log_2(j+1)\rfloor
 \ge 3+7h/8
\]
for each contributing degree $j$ before summation, since $h\le j+1$.
For the last inequality put $b=\lfloor\log_2(j+1)\rfloor$.
The difference is bounded below by $3+2^b/8-b\ge0$.
The bounds tend to infinity with $i+j$ before collecting terms,
so the construction converges. In $\exp L$ division by $l!$
costs at most $l-1$ powers of two at the $l$th nonconstant term.
Consequently
\[
 W(2^6X,k)=\exp(2^6 X\log(-3))\,W(0,k)\exp L(X,k)
\]
is restricted in both variables with coefficient valuations at least
$7h/8$ in degree $h$ of $k$. The identity at integer arguments
follows by exponentiating the finite sum of logarithms, whose
arguments all lie in $1+4\mathbb Z_2$ for the logarithmic ratios.
The bound for $W(0,k)$ was proved separately above.

\smallskip\noindent\emph{Projection onto two coordinates.}
For $F=1$ or $Z_*$ use the test
\[
 E_F(y,k)=W(y,k)\big(F(2y,2k)+J(y,k)F(2y,2k+1)\big).
\]
Its sum is $[F]_{2y}$ by the digit decomposition, since
$3(2k+r)\le2y$ implies $3k\le y$ for $r=0,1$.
Each coefficient of $k^h$ in the parentheses is divisible by
$2^h$ coefficientwise in $X$ because every occurrence of $k$
is through $2k$ and the reciprocal denominator expands integrally.
Thus the bound $7h/8$ still holds for $E_F$. Applying $R_h$
term by term now converges in coefficient norm by
\eqref{eq:binary-reduction-gain}: the resulting valuations are
at least $h/8-1$, including $h=0$. Denote the reduced polynomial
by $B_0+B_1 k+B_2 k^2$ with $B_i\in2^{-1}\mathbb Z_2\langle X\rangle$.

The test here is $E_{2,F}$ in Lemma~\ref{lem:auto-projection}.
Apply that lemma for each integer $X\ge0$ at $y=2^6X$.
Since reduction converges by the preceding estimate, we obtain
$B_1+B_2(\tfrac23(y^2+y)-\tfrac29)=0$ as a series in $X$,
because the identity holds at all nonnegative integers.
Consequently the reduced polynomial equals
\[
 f_F(X)+g_F(X) Z_*(y,k),\quad
 g_F=\tfrac34 B_2,\quad f_F=B_0-g_F Z_*(y,0),
\]
where both series lie in $2^{-3}\mathbb Z_2\langle X\rangle$.

\smallskip\noindent\emph{Removing the factors of the centre.}
At $y=2^6X$ for $X\ge1$ we have proved
\begin{align*}
 a_{2y}&=f_1(X)a_y+y^3g_1(X)a_{y-1},\\
 (2y)^3a_{2y-1}&=f_{Z_*}(X)a_y+y^3g_{Z_*}(X)a_{y-1}.
\end{align*}
Take $X=2^j$. In the first identity subtract $a_y$.
By \eqref{eq:dyadic-extra} the difference has valuation at least
$3j$, and $a_y$ is odd. Both $y^3 g_F(X)$ have valuation at
least $3j$, as does the left member in the second identity.
It follows that $f_1-1$ and $f_{Z_*}$ are divisible by $X^3$:
if the first nonzero coefficient occurred at degree $i<3$ with
valuation $b$, its term would dominate at $2^j$ for $j>b+3$
and have valuation $b+ij<3j$ for all sufficiently large $j$.
We thus have $Y(2y)=M_*(X)Y(y)$ with
\[
 M_*(X)=
 \begin{pmatrix}
 f_1(X)&(2^6X)^3g_1(X)\\
 f_{Z_*}(X)/(2^7X)^3&g_{Z_*}(X)/8
 \end{pmatrix}.
\]
In the lower left entry the divisor is $(2y)^3=(2^7X)^3$.
Hence every coefficient of the matrix is in $2^{-24}\mathbb Z_2$.

We check that the constant matrix is the identity. For even $y$
with $v(y)=s\ge1$ one has
\[
 a_{2y-1}\equiv a_{y-1}\pmod{2^{s+1}}.
\]
Indeed the summand for $a_{y-1}$ at $0\le3k<y$ is
\[
 (-1)^k 3^{y-1-3k}\binom{y-1}{3k}\binom{y+k-1}{k}
                    \frac{(3k)!}{(k!)^3}.
\]
For $k>0$ its valuation is at least
$\max(0,s-v(k))$ since $\binom{y+k-1}{k}=(y/k)\binom{y+k-1}{k-1}$.
The odd indices in $a_{2y-1}$ vanish at the required precision.
The ratio of its summand at $2k$ to the above is $W(y,k)$,
since passing to the preceding coefficient on either scale
multiplies the summand by $(y-3k)/(3(y+k))$.
The coefficient bound $v([k^h]W(y,k))\ge h$ for fixed $y$
gives $W(y,k)-3^y\in 2k\mathbb Z_2$, and
$3^y=(-3)^y\equiv1\pmod{2^{s+1}}$. Multiplying the resulting
bound for $W(y,k)-1$ by the old term gives the claimed precision,
also at $k=0$.

It follows from this estimate and \eqref{eq:dyadic-extra} that
$Y(2^j)$ and $Y(3\cdot2^j)$ converge as $j$ tends to infinity.
At $j=3$, iteration of \eqref{dig:eq:Adelta-rec} with division
in integers gives $Y(8)\equiv(9,3)^{\mathsf t}$ and
$Y(24)\equiv(9,11)^{\mathsf t}$ modulo $16$. Both columns
are unchanged modulo $16$ thereafter by the same increment bounds.
Their limiting determinant is $9(11-3)\equiv8\bmod16$,
so the limits remain independent over $\mathbb Q_2$. Taking limits in the
transfer shows that $M_*(0)$ fixes both columns. Therefore
$M_*(0)=I$. Finally $M_2(Z)=M_*(2^{25}Z)$ satisfies the assertion
with $B=31$ by the coefficient bound $-24$.
\end{proof}

\begin{theorem}\label{thm:binary-finite-weight}
The conclusions of Theorems~\ref{thm:polynomial-progression}
and~\ref{thm:fixed-weight} and Corollary~\ref{cor:weight-growth}
also hold at $p=2$. In particular for every fixed $w$ only
finitely many positive solutions of $a_{3N}=a_N$ have at most
$w$ runs of ones in binary, without a bound on their lengths
or separations.
\end{theorem}
\begin{proof}
Use $B=31$ from Lemma~\ref{lem:two-transfer}, write
$Y_B(x)=Y(2^Bx)$ and form
\[
 \Pi_2(X)=\lim_{j\to\infty}M_2(2^{j-1}X)\cdots M_2(X),\qquad
 V_2(X,Z)=\Pi_2(XZ)^{-1}\Pi_2(X).
\]
The next left factor differs from the identity by a multiple of
$2^{j+1}$, and each finite product reduces to the identity
modulo two. The product converges in coefficient norm with
inverse given by a geometric series, as in
\eqref{eq:power-transition}. Thus for $x\ge1$, $g\ge B$,
\[
 Y_B(2^g x)=V_2(x,2^g)Y_B(x),\qquad
 Y(2^g x)=V_2(x,2^{g-B})Y_B(x).
\]
For a step $x\mapsto x'=2^g x+h$ with $x,x'\ge1$, set
$Z=2^{g-B}$, $W=2^B Zx$. By \eqref{eq:integral-transition}
the exact formulas for an intermediate step and the final step are
\begin{align*}
 q_{2^B h}(2^B W)Y_B(x')
 &=U_{2^B h}(2^B W)V_2(x,2^B Z)Y_B(x),\\
 q_h(W)Y(x')&=U_h(W)V_2(x,Z)Y_B(x).
\end{align*}
The arguments of all series are integral polynomials in the gap
variables. At zero in the current variable, the scalar factors
on the left are $q_{2^Bh}(0)$ and $q_h(0)$, both nonzero.

For a nonconstant polynomial $f$ in
Theorem~\ref{thm:polynomial-progression}, start at its positive
leading coefficient $x$ with the fixed column $Y_B(x)$.
Use the remaining coefficients as successive digits $h$,
each gap being $g=r$. In the last step use the second formula
to recover $Y(f(2^r))$. For $3f$ triple the starting coefficient
and every digit. Taking $r_0>B$ large enough that
$2^{r_0}>1+\sum_i|[Z^i]f|$ ensures all intermediate arguments
are positive for $r\ge r_0$. The products of scalar denominators
for the two chains give a computable polynomial $R(Z)$ with
$R(0)\ne0$. After clearing them we obtain a restricted integral
series $T(Z)$ satisfying
\[
 T(2^{r-B})=R(2^{r-B})D(f(2^r)).
\]
If it were identically zero, eventual strict increase of $f(2^r)$
would yield at least a constant times $\log X$ solutions up to
$X$, contradicting Theorem~\textup{III.2.1}. If $t_dZ^d$
is its first nonzero term, the valuation for sufficiently large
$r$ is consequently
\[
 v_2(D(f(2^r)))=d(r-B)+v_2(t_d)-v_2(R(0)).
\]
For an effective bound, search for the first $j\ge r_0$ with
$D(f(2^j))\ne0$. Each distinct root in $2\mathbb Z_2$
contributes at least one to $v_2(T(2^{j-B}))$ by the division
argument of Theorem~\ref{thm:polynomial-progression}. Thus
$r_0+v_2(R(2^{j-B})D(f(2^j)))$ bounds the total number.

For Theorem~\ref{thm:fixed-weight}, use the same extraction of
fixed groups with independent gaps $n_j\to\infty$. Put
$Z_j=2^{n_j-B}$, use the first transition for all intermediate
groups and the second for the last group, for each affine index.
All denominators are nonzero at sufficiently large gaps by
positivity. Clearing the denominators of the columns and the
rational polynomials in \eqref{eq:affine-dilates} gives a
restricted integral series in the $Z_j$ just as before.
Lemma~\ref{lem:ray} yields a ray of solutions with
$n_j=B+\alpha_j+h\beta_j$, each $\beta_j>0$. The largest
exponent has strictly larger slope than every other one.
This again contradicts the double logarithmic bound.
Corollary~\ref{cor:weight-growth} follows with the same alphabets.
Finally each binary run on positions $i,\ldots,j$ contributes
$2^{j+1}-2^i$, so $w$ runs require at most $2w$ signed powers.
\end{proof}

\begin{corollary}\label{cor:all-prime-weight}
For every fixed prime $p$, every finite set of integer coefficients
and every fixed number of terms, only finitely many positive
solutions of $a_{3N}=a_N$ are sums of that many powers of $p$
with coefficients in the set. This applies also to values
$R(p^{r_1},\ldots,p^{r_k})$ of any fixed integral polynomial $R$.
\end{corollary}
\begin{proof}
For every prime replace each nonzero coefficient $c$ by $|c|$ terms
of its sign and omit zero coefficients. The resulting number of terms
is bounded by the product of the original length and the maximum
absolute coefficient. At three apply Theorem~\textup{IV.4.1}. At two use
Theorem~\ref{thm:binary-finite-weight}, and at larger primes
Theorem~\ref{thm:fixed-weight}. Each monomial of $R$ contributes
one coefficient times a power, regardless of exponent coincidences.
\end{proof}

\section{Uniformity in an unrestricted leading block}
\label{sec:uniform-prefix}
There is a distinction between fixing a finite alphabet and fixing
all digits except for a leading block of arbitrary length. We now
allow the integer in that block to vary. The bound on the number of
solutions will be independent of its value and of its length.

\begin{theorem}\label{thm:uniform-prefix}
Fix a prime $p$, a finite set $\mathcal A\subset\mathbb Z$ and an
integer $w\ge0$. There is a constant $C=C(p,\mathcal A,w)$ such that
for every $m\ge1$ at most $C$ distinct positive solutions of $D(N)=0$
have a representation
\begin{equation}\label{eq:prefix-shape}
 N=m p^r+\sum_{i=1}^{v}d_i p^{r_i},
 \qquad 0\le v\le w,\quad d_i\in\mathcal A,\quad
 0\le r_i\le r,\quad r,r_i\in\mathbb Z_{\ge0} .
\end{equation}
At $p=3$ there is also a constant $C'=C'(\mathcal A,w)$ such that,
if $m>2w\max(\{1\}\cup\{|d|:d\in\mathcal A\})$, every such solution
satisfies
\begin{equation}\label{eq:prefix-three}
 3^r\le C'\log(3N).
\end{equation}
In particular at three, for all sufficiently large $m$ there
is at most one such solution.
\end{theorem}

We first give the power series argument needed away from three.
An affine slice of the positive integer orthant means its intersection
with the solutions of finitely many integer linear equations. The
right sides of the equations are allowed to vary.

\begin{lemma}\label{lem:uniform-slices}
Let $f(U,Z)$ be a restricted integral series at $p$ in $a+l$
variables, with $U$ a vector of $a$ parameters. For every
$u\in\mathbb Z_p^a$ the set
\[
 \{\mathbf n\in\mathbb Z_{>0}^l:
      f(u,p^{n_1},\ldots,p^{n_l})=0\}
\]
is a union of a bounded number of affine slices. The bound and
the finite list of possible matrices of equations depend only on
$f$. Only their right sides and the choice of slices may depend on $u$.
\end{lemma}
\begin{proof}
\emph{A finite list of terms suffices for the minimum.}
We will also apply this step to a subseries supported on an arbitrary
fixed subset of $\mathbb Z_{\ge0}^l$. Write the series as
$\sum_\nu c_\nu(U)Z^\nu$. Split the parameter space into its finitely
many classes $U\equiv u_0$ modulo $p$, and use the ideal generated by
\[
 c_\nu(u_0+V)Z^\nu\quad\text{in}\quad
 \mathbb Z_p[[V_1,\ldots,V_a,Z_1,\ldots,Z_l]] .
\]
This ring is Noetherian. Here is a proof for the particular use
of this fact. Expand all coefficients in base $p$ and order the
monomials $p^b V^\rho Z^\nu$ by total degree $b+|\rho|+|\nu|$,
then lexicographically on $(b,\rho,\nu)$. The first exponents of
nonzero elements of an ideal have finitely many coordinatewise
minima by the subsequence argument of Lemma~\ref{lem:ray}.
Choose an element with each of these initial exponents. For any
nonzero element of the ideal, multiply one of the chosen elements
by a monomial and a unit digit to cancel the first digit of the
given element. The new first exponent is strictly later in the
order. Repeating the subtraction gives convergent formal multipliers,
since there are finitely many exponents in each degree and the
degrees of the finitely many chosen initial terms are bounded.
This expresses the element as a sum of multiples of the chosen
ones. Each chosen element itself is a finite combination of the
original generators. Consequently a finite subset of the original
generators generates the ideal.

Here $u_0$ denotes a fixed vector of integer representatives.
Let $I$ consist of the selected generator indices. Coefficient extraction at $Z^\nu$
shows that $c_\nu(u_0+V)$ is a combination of
$c_\mu(u_0+V)$, $\mu\in I$, $\mu\le\nu$ coordinatewise, over
$\mathbb Z_p[[V]]$. Evaluate at $V=u-u_0\in p\mathbb Z_p^a$. These series converge there, and
we obtain
\[
 v_p(c_\nu(u))\ge\min_{\mu\in I,\ \mu\le\nu}v_p(c_\mu(u)),
\]
where an empty minimum is infinite. Taking the union of the lists
over $u_0$ proves the uniform assertion. If the minimum valuation of
the evaluated terms is finite, it can be attained only inside $I$,
since $\mu<\nu$ coordinatewise with at least one strict inequality
implies $\mu\cdot\mathbf n<\nu\cdot\mathbf n$.

\smallskip\noindent\emph{Restriction to a slice.}
Suppose we have already imposed $A\mathbf n=b$ and this slice is
nonempty. Put $L=\mathbb Z^l\cap\operatorname{row}_{\mathbb Q}(A)$,
taking $L=\{0\}$ at the initial step. For each $g\in L$ the
value $g\cdot\mathbf n$ is fixed on the slice. We need only
finitely many such $g$ to regroup the series. In each closed
orthant take the nonzero elements of $L$ whose vectors of absolute
coordinates are minimal in that orthant. This gives a finite set
$\mathcal G$ by the same coordinatewise argument. Every nonzero
element of $L$ is a sum of elements of $\mathcal G$ having its
weak coordinate signs, with no cancellation in any coordinate.
Indeed subtract a minimal vector in the same orthant dominated
in absolute value by the given vector, and induct on the sum of
the absolute values.

In each coset of $L$ meeting the nonnegative orthant choose the
representative $\nu$ minimizing $(\nu\cdot\mathbf n,\nu)$ in
lexicographic order there. This exists since $\mathbf n>0$ and
is the same throughout the slice. Moreover the choice depends only
on the signs (including zero) of $g\cdot\mathbf n$ for
$g\in\mathcal G$. To prove this, a vector $\nu$ fails to minimize
exactly when a feasible move $\nu\mapsto\nu+g\ge0$ with
$g\in\mathcal G$ decreases this ordered pair. For the nontrivial
direction, decompose the difference from $\nu$ to a better
representative into the sign-compatible moves just constructed.
Every single move from $\nu$ is feasible, since it consumes no more
of any coordinate than the full difference. If none decreased the
ordered pair, their sum could not decrease it either.

For any $\mu$ in the coset, decompose $\mu-\nu$ in this fashion,
using a fixed choice of decomposition. All moves from the minimizing
$\nu$ have $g\cdot\mathbf n\ge0$. Introduce a variable $W_g$ for
each such $g$ and let $h_g(\mu)$ be its multiplicity in the
decomposition. The coset sum is exactly
\[
 p^{\nu\cdot\mathbf n}\,C_\nu(u,W),\qquad
 C_\nu(U,W)=\sum_{\mu\in(\nu+L)\cap\mathbb Z_{\ge0}^l}
 c_\mu(U)\prod_g W_g^{h_g(\mu)},\qquad W_g=p^{g\cdot\mathbf n}.
\]
The values $W_g$ are constant on the slice. The whole regrouped
series $\sum_\nu C_\nu(U,W)Z^\nu$ is restricted integral, since
the terms before regrouping tend to zero in coefficient norm
and multiplication by the new monomials preserves that norm.
The family of series so obtained is finite for fixed $A$, since
there are only finitely many sign choices. In particular this
finiteness does not depend on the size of $b$.

\smallskip\noindent\emph{Termination.}
Apply the first step to the regrouped series with parameters
$(u,W)$. If all evaluated coefficients vanish, the entire slice
belongs to the zero set. Otherwise a zero requires two distinct
representatives $\mu,\nu$ on the finite list to have equal minimum
valuation, so it satisfies
\[
 (\mu-\nu)\cdot\mathbf n=v_p(C_\nu(u,W))-v_p(C_\mu(u,W)).
\]
Both valuations are finite. Since $\mu-\nu\notin L$, this adds
an independent equation. For each possible pair restrict the
original series to the smaller slice and repeat. At rank $l$
a nonempty slice is a singleton and is retained exactly when its
value is zero. The depth is at most $l$ and each stage has only
finitely many possible new rows depending on the previous matrix
and the original series. This proves both uniform bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform-prefix}]
Put $A_*=\max(\{1\}\cup\{|d|:d\in\mathcal A\})$.
For $m\le2w A_*$ the possible values of $m$ form a finite
alphabet and Corollary~\ref{cor:all-prime-weight} applies after
adding one term. Suppose henceforth $m>2wA_*$. Then
\begin{equation}\label{eq:prefix-size}
 \tfrac12 m p^r\le N\le\tfrac32 m p^r .
\end{equation}
The same inequalities hold for every partial index obtained by
reading the representation down from the leading term and stopping
at an intermediate position, with $r$ replaced by the distance
from the leading term to that position. This uses
$\sum |d_i|p^{r_i}\le wA_*p^r$ and holds for signed coefficients.

\smallskip\noindent\emph{The case $p\ne3$.}
Order the exponents, including $r$ and also position zero,
with a zero coefficient inserted there if necessary. Set $B=31$
at two and $B=0$ otherwise. Combine successive terms at gaps at
most $B$ into a single block based at its lowest position. With
at most $w+2$ terms, the width of such a block is at most
$(w+1)B$. There are only finitely many choices of the digits,
the ordering and these bounded internal gaps. For a fixed choice
the index is obtained from an initial $x_0=p^a m+c$ by
\[
 x_j=p^{B+n_j+b_j}x_{j-1}+h_j,\qquad 1\le j\le l,\qquad N=x_l,
\]
with fixed $a,c,h_j$, and $n_j\ge1$. Here $b_j$ is the fixed width of the incoming block. The gap
from the preceding base to its highest position is $B+n_j$, and
the gap between bases is therefore $B+n_j+b_j$. Thus all positive
$\mathbf n$ are allowed and
$r=a+\sum_j(B+b_j+n_j)$. If $l=0$ this choice gives at most one index.

Use the constructions in Theorems~\ref{thm:fixed-weight}
and~\ref{thm:binary-finite-weight} with $Z_j=p^{n_j}$,
multiplying by $p^{b_j}$ in the substitution. Treat $x_0$ and
the entries of the two starting columns at $x_0,3x_0$ as
independent integral parameters, using $Y_B$ at two. The
polynomial index recursions and the restricted matrices then
give a single restricted integral series in the parameters and
the $Z_j$, after clearing the two products of denominators.
At the actual parameter values the series vanishes precisely
at the solutions, since the lower bounds in
\eqref{eq:prefix-size} for the partial indices ensure positivity
and hence nonvanishing of the denominators. Lemma~\ref{lem:uniform-slices}
gives a uniformly bounded list of slices for each $m$.

Consider any nonempty slice with matrix $A$. There cannot be
a nonzero real vector $v\ge0$ with $Av=0$. Otherwise restrict to
its positive coordinates, take a rational vector sufficiently
close to it in the kernel on that support by rational row reduction,
and clear denominators. This yields a nonzero integer direction
$v\ge0$. From any point of the slice all its translates by
nonnegative integer multiples of $v$ give solutions. The total
exponent grows linearly with the multiple. By
\eqref{eq:prefix-size}, taking every second multiple makes the
indices strictly increasing since $p^2>3$. They yield at least a
positive constant times $\log X$ solutions up to $X$ for fixed $m$,
contrary to Theorem~\textup{III.2.1}.

On the compact simplex $x\ge0$, $\sum x_i=1$, the norm
$\|Ax\|_\infty$ therefore has a positive minimum $\delta_A$ and
finite maximum $K_A$. Thus on $A\mathbf n=b$ one has
\[
 \delta_A\sum n_i\le\|b\|_\infty\le K_A\sum n_i .
\]
The largest total exponent is at most $K_A/\delta_A$ times the
smallest, since their common additive offset is nonnegative.
By \eqref{eq:prefix-size}, the logarithms $\log(3N)$ on the slice
therefore lie between $H$ and $C_A H$ for some $H>0$ and
$C_A$ depending only on $A$. Indeed one may take
$H=\log(3m/2)+r_{\min}\log p$ and
$C_A=K_A/\delta_A+\log(3)/\log(3/2)$.
For $N\ge3$, $\log N\ge\tfrac12\log(3N)$. Hence a bounded number
of intervals $[X,X^{1.084}]$ suffice, starting at
$X=\exp(H/2)$ and iterating $X\mapsto X^{1.084}$ until
$\log X\ge C_AH$. Corollary~\textup{III.4.5} bounds
the number of distinct solutions in each by two. The indices
below three add at most two. There are only finitely many
possible matrices and a bounded number of slices. This proves
the uniform count away from three.

\smallskip\noindent\emph{The case $p=3$.}
Suppose \eqref{eq:prefix-three} fails along a sequence with
$3^r/\log(3N)\to\infty$. Then $r\to\infty$. Pass to a subsequence
with a fixed list of coefficients. Each exponent below $r$ can
be made constant or tending to infinity. The terms with constant
exponent sum to a fixed integer $e$, possibly zero. Thus
$N=3^s u+e$ with $u>0$, $3\nmid u$ and $s\to\infty$, since
$N-e$ is positive and all remaining exponents tend to infinity.
By Corollary~\textup{IV.4.2} there is an integer
$j\ge1$ with $\ell=\lfloor\log_3 j\rfloor$ and
\[
 E=v_3(4u-j)\ge j3^s-3\ell-d_e(s-1)-C_e.
\]
Here $1\le j\le u$, so $E\le\log_3(4u)\le\log_3(8N)$ for large
$N$. The inequality $3\ell\le3j$ and $s\to\infty$ give
$E\ge j3^s/2$ uniformly in $j$ for large $s$. It follows that
$3^{s+\ell}\le2\log_3(8N)$ and hence $r-s-\ell\to\infty$.
Also $E-\ell\to\infty$.

On the one hand every balanced digit of $u$ at positions
$\ell+1,\ldots,E-1$ is nonzero by the same corollary. On the
other hand $N-e$ modulo $3^r$ agrees with a sum of at most
$wA_*$ signed powers. Its first $r$ balanced digits therefore
contain at most $wA_*$ nonzero digits. Indeed the carrying
algorithm in Theorem~\textup{IV.4.1} never increases
signed weight, and equality modulo $3^r$ determines the first
$r$ balanced digits by successive reduction and division by three.
As $N-e=3^s u$, the overlap forces
\[
 \min(E,r-s)-\ell-1\le wA_*,
\]
contrary to the two limits. This proves \eqref{eq:prefix-three}.

Finally \eqref{eq:prefix-size} and \eqref{eq:prefix-three} give
$N/\log(3N)\le(3C'/2)m$. The function $x/\log(3x)$ increases
for $x\ge1$, and at $x=m^{1.04}$ its ratio to $m$ tends to
infinity. Hence for all sufficiently large $m$ every such solution
lies in $[m/2,m^{1.04}]$, and $3^r=O(\log m)$ uniformly.
Suppose two such solutions $N_1<N_2$ exist. Write $q_i=6N_i+1$
and let $r_i^*$ be the two leading exponents. We have
$q_2/q_1>7/2$ by the separation in the proof of
Theorem~\textup{III.4.1}. If $r_2^*\le r_1^*$,
\eqref{eq:prefix-size} gives $N_2/N_1\le3$, which is impossible.
Thus $A=3^{r_2^*-r_1^*}>1$, and cancellation of the leading terms gives
\[
 |q_2-Aq_1|\le 12w A_*3^{r_2^*}+A-1=O(\log m)
           \le A q_1^{1/2}
\]
for large $m$. Corollary~\textup{III.4.6} with
$B'=1$, $\omega=1/2$ gives $A>q_1^{0.0105}$, contradicting
$A=O(\log m)$ and $q_1\ge3m+1$.
The remaining $m$ form a finite set, already covered by
Corollary~\ref{cor:all-prime-weight}.
\end{proof}

For example, in an ordinary ternary expansion of any sequence of
solutions tending to infinity, every terminal segment of length $r$
with $3^r/\log(3N)\to\infty$ must have a number of nonzero digits
tending to infinity. Indeed a bounded number would give
\eqref{eq:prefix-shape} with alphabet $\{1,2\}$ and a leading
block $m=\lfloor N/3^r\rfloor$. A bounded leading block, including
zero, is already excluded by Corollary~\ref{cor:all-prime-weight}.
The uniform counting statement controls a family for each leading
block. It does not bound the total over all leading blocks.

\section{Simultaneous finite congruences and the complex phase}
\label{sec:local-law}
We use the notation $\mathcal Z_p$, $U_{p,k}$, $G_{p,k}$,
$\mathcal P(M)$ and $\gamma(M)$ from the introduction. For the
additional ternary test take $e\in\{-1,0,1\}$, $L\ge1$ and use
\[
 g_L=\frac{(4L)!}{(L!)^4},\qquad
 \Phi_e(L)=\frac{M_e(L)D(3L+e)}
     {3^{\mu_e}(-1)^L g_L L^{\kappa_e}},\qquad
 \begin{array}{c|rrc}
 e&\kappa_e&\mu_e&M_e(L)\\\hline
 -1&3&4&4L-2\\
 0&3&5&1\\
 1&1&3&(1+3L)^4
 \end{array}
\]
For $z\in\mathbb Q_3$ and $h\in\mathbb Z$, the test
\textup{(IV.43)} means $v_3(\Phi_e(L)-z)\ge h$.
Theorem~\textup{IV.7.2} and its proof give positive
relative density on every progression and approximation of the
test by finite unions of progressions up to arbitrarily small
upper density. Only the additional assertion below uses this input.

\begin{theorem}[Joint distribution at fixed moduli]\label{thm:joint-local}
For every $M\ge1$ and every arithmetic progression of positive
modulus the relative natural density of
\[
                  D(n)\equiv0\pmod M
\]
is $\gamma(M)>0$. More precisely, one may prescribe any value of
$U_{p,k_p}(n)$ in $G_{p,k_p}$ at each $p\in\mathcal P(M)$,
retaining the zero congruences at the other prime powers. The
same relative density holds. If one also requires
$\{\beta n+\eta\}\in J$ for any irrational real $\beta$, real
$\eta$ and interval $J\subseteq[0,1)$, multiply the density by
$|J|$. Braces here denote the fractional part.

In a progression $n=3L+e$, $L\equiv a\bmod b$, $b\ge1$,
one may further impose \textup{(IV.43)}. Multiply the
answer in this case by the strictly positive relative density
from Theorem~\textup{IV.7.2} on $L\equiv a\bmod b$.
In particular for $M=2^k$ the factor $\gamma(M)$ is
$2^{-\max(0,k-3)}$.
\end{theorem}

\begin{proof}
\emph{Primes with a zero digit.}
We recall the ghost term argument of Mellit and Vlasenko
\cite{MVdyadic} and include the digit estimate. Write $a_n$
as the constant term of $\Lambda^n$ with $\Lambda$ the Laurent
polynomial in Section~\ref{sec:dyadic-all}. For any integral Laurent
polynomial $B$ set
\[
 R_0(B)=B,\qquad
 R_s(B)(X)=B(X)^{p^s}-B(X^p)^{p^{s-1}}\quad (s\ge1),
\]
where $X$ is the tuple of variables. Then $R_s(B)$ is divisible
by $p^s$. At $s=1$ this is the binomial theorem in characteristic
$p$, and raising two congruent quantities modulo $p^s$ to the
$p$th power gains a power of $p$ for $s\ge1$. For
$n=\sum_i d_ip^i$, telescoping gives
\[
 \Lambda(X)^n=\prod_i\sum_{s=0}^i
       R_s(\Lambda^{d_i})(X^{p^{i-s}}).
\]
In an expanded product mark the interval of positions $[i-s_i,i]$
for each selected term. A cut just before position $j$ not crossed
by an interval separates the constant term into a product. In
fact the powers from positions $\ge j$ are multiples of $p^j$ in
every coordinate. The lower exponents belong to
$(\sum_{i<j}d_ip^i)\,\mathcal N$, with $\mathcal N$ the Newton
polytope of $\Lambda$. Dividing by $p^j$ puts them in the interior
of $\mathcal N$, since zero is interior. As proved after
\eqref{eq:dyadic-dwork}, the only interior lattice point is zero.
Thus only the zero exponent on each side can contribute. Repeating
at every such cut proves the factorization.

Let $z_p(n)$ count the digits in $\mathcal Z_p$. There are at
most $2\sum_i s_i$ digits in the union of the nonsingleton
intervals, since $s+1\le2s$ for $s\ge1$. Each other zero digit
is isolated and contributes a factor $p$ through $a_{d_i}$.
Together with the factors from the $R_{s_i}$ we obtain
\[
 v_p(a_n)\ge\left\lceil z_p(n)/2\right\rceil .
\]
If $\mathcal Z_p$ is nonempty, the number of words of length
$r$ with fewer than $2k$ such digits is bounded by
$\sum_{j<2k}\binom rj p^j(p-1)^{r-j}=o(p^r)$ for fixed $k$.
Leading zeros cause no change. By taking consecutive powers of
$p$ as upper bounds, $p^k\mid a_n$ outside a set of density
zero. The same holds for $a_{3n}$ by comparing $n\le X$ with
indices up to $3X$, and for every fixed progression by division
by its positive density. This deals with the primes dividing $M$
outside $\mathcal P(M)$.

\emph{The groups for the remaining primes.}
Fix $p$ with $\mathcal Z_p=\varnothing$, fix $k$, and write
$U=U_{p,k}$. As in Theorem~\ref{thm:dyadic-repeat},
Proposition~\ref{prop:lucas} and division by units give
\begin{equation}\label{eq:local-window}
 a_N\equiv\prod_{j\ge0} C\big(\lfloor N/p^j\rfloor\bmod p^k\big)
 \pmod{p^k},\qquad
 C(x)=a_x/a_{\lfloor x/p\rfloor}\bmod p^k \quad(0\le x<p^k).
\end{equation}
Indeed each factor replaces $a_{\lfloor N/p^j\rfloor}/
a_{\lfloor N/p^{j+1}\rfloor}$ by the congruence at precision $k$.
Let $V(w)=U(p^k w)$. Then $U(p^i w)=V(w)$ for $i\ge k$ by
shifting the windows. The extra windows at the bottom contain
only zeros. It follows also by Lucas reduction that $V(w)$ and
$U(w)$ agree modulo $p$. If the base-$p$ digits of a block
$w$ are inserted at position $i\ge k$ surrounded on each side
by $k+2$ zeros, replacing an all-zero block, $U$ is multiplied
by $V(w)$. For $n$ this follows by separating the factors of
\eqref{eq:local-window}. For $3n$, tripling extends every piece
upward by at most two positions and cannot cause a carry into the
next piece. The remaining distance between nonzero positions
of different pieces is at least $k$, so the same factorization
applies.

We claim the values $V(w)$ generate $G_{p,k}$. For $p=2$ every
ratio is $1$ modulo $8$ by $a_n\equiv3^n\bmod8$.
Proposition~\ref{prop:dyadic-runs} at $n=3\cdot2^k$ gives
$V(3)\equiv9\bmod16$ for $k\ge4$, since $9$ has two runs and
$3$ one. Successive squaring increases the valuation of the
difference from $1$ by one. Thus the generated group is the
full image of $1+8\mathbb Z_2$, also at $k\le3$.
For $p\ge5$ and $k\ge2$, the supercongruence in
\cite[Theorem~1.2]{AlinquantOsburn} gives $V(w)=U(w)\bmod p^2$.
If $p\ge7$, take $w=2$, $g=A=1$ in Corollary~\ref{cor:interaction-prime}.
Then $D(p+1)\equiv9\cdot30p\bmod p^2$. Lucas reduction gives
$a_{p+1}\equiv a_1^2=9\bmod p$, so
$U(p+1)=1+D(p+1)/a_{p+1}\equiv1+30p\bmod p^2$. At $p=5$ use
$a_6/a_2=-19431/9=-2159\equiv16\bmod25$. In both cases some
$V(w)$ is $1$ modulo $p$ and differs from $1$ modulo $p^2$.
By the binomial theorem $v_p((1+p^r u)^p-1)=r+1$ for $r\ge1$
and $p\nmid u$ at odd primes. This generates the entire kernel
of reduction modulo $p$. Since the reductions of $U$ and $V$
agree, the claim follows, including $k=1$.

The group is finite and can be found without an unbounded
search. To compute its reduction modulo $p$, read digits $d$
of $n$ from the units position upwards. If $c$ is the incoming
carry for multiplication by three, write $3d+c=d'+pc'$,
$0\le d'<p$, and multiply the group coordinate by
$a_{d'}/a_d\bmod p$, replacing $c$ by $c'$. Start at $(0,1)$
and use all digit edges on $\{0,1,2\}\times\mathbb F_p^\times$.
After adjoining enough zeros every word terminates at carry
zero. By Lucas reduction the reached coordinates of carry zero
are exactly the ratios modulo $p$. Generate the subgroup from
them and use the preceding kernel calculation.

\emph{Fourier decay for one prime.}
Let $\chi$ be a nontrivial character of $G_{p,k}$, with values
on the complex unit circle, and set $f(n)=\chi(U(n))$.
Choose $w$ with $\chi(V(w))\ne1$. Use the set of distinct
integers $\mathcal B=\{0,1,p,w\}$, allowing coincidences between
the listed entries. Write $\mathbf e(y)=\exp(2\pi\mathrm i y)$.
There is a constant $\delta>0$ such that for all real $y$,
\[
 \left|\frac1{|\mathcal B|}\sum_{b\in\mathcal B}
           \chi(V(b))\mathbf e(by)\right|\le1-\delta .
\]
Otherwise compactness modulo one gives equality of all phases,
which must then be one by the term at zero. Since $V(p)=V(1)$,
we get $\mathbf e((p-1)y)=1$. But $V(1)$ reduces to $1$ modulo
$p$ because $a_3=a_1$. Its order is a power of $p$, forcing
$\mathbf e(y)=1$ and then $\chi(V(w))=1$, a contradiction.

Partition the $r$ base-$p$ positions of a uniform integer in
$[0,p^r)$ into disjoint slots of a fixed length $s$ consisting
of $k+2$ lower zeros, enough positions for the largest member of
$\mathcal B$, and $k+2$ upper zeros, leaving any incomplete slot
unused. A slot is selected when its guards are zero and its
middle is in $\mathcal B$. Selection events are independent with
probability $\tau=|\mathcal B|p^{-s}$. Conditional on the
selected positions and all outside digits, the middle blocks
there are independent and uniform on $\mathcal B$. By the insertion
rule each selected block contributes a factor of modulus at most
$1-\delta$ after averaging, for any frequency. Consequently
\begin{equation}\label{eq:local-fourier-decay}
 \sup_y\left|p^{-r}\sum_{n<p^r} f(n)\mathbf e(ny)\right|
 \le(1-\tau\delta)^{\lfloor r/s\rfloor}.
\end{equation}
Here and below a sum over $n<X$ starts at zero.

\emph{Shifts and different bases.}
For $Q=p^r$, let $f_Q(n)=f(n\bmod Q)$ and write
\[
 c_Q(h)=Q^{-1}\sum_{n<Q} f_Q(n+h)\overline{f_Q(n)}.
\]
For $h\ge1$, the product $f(n+h)\overline{f(n)}$ agrees with
the periodic product formed using $f_Q$ outside a periodic set
of density $O_{p,k}(h/Q)$ for $r\ge k$. Indeed, unless addition
of $h$ to $n$ or $3h$ to $3n$ changes the quotient upon
division by $p^{r-k+1}$, only windows starting at positions at
most $r-k$ can change. Each of these uses digits below position
$r$, determined by $n\bmod Q$. The same no-carry condition
holds for the representatives. The exceptional set has density
at most $4h/p^{r-k+1}$, since $p\ne3$ and multiplication by
three permutes residues modulo $p^{r-k+1}$. This proves that
the average correlation $c(h)$ exists, with
$|c(h)-c_Q(h)|=O_{p,k}(h/Q)$ by approximation with periodic
sequences.

For $\widehat f_Q(j)=Q^{-1}\sum_{n<Q} f(n)\mathbf e(-nj/Q)$,
finite Fourier inversion and orthogonality give
\[
 Q^{-1}\sum_{h<Q}|c_Q(h)|^2
   =\sum_{j<Q}|\widehat f_Q(j)|^4
   \le\max_j|\widehat f_Q(j)|^2,
\]
since $\sum_j|\widehat f_Q(j)|^2=1$. The right side tends to
zero by \eqref{eq:local-fourier-decay}. To average $c(h)$ over
$1\le h\le H$, choose $H/\varepsilon<Q\le pH/\varepsilon$,
where $0<\varepsilon<1$. The mean square of $c_Q(h)$ over this
range is bounded by $p/\varepsilon$ times the full mean square,
and $|c(h)-c_Q(h)|=O_{p,k}(\varepsilon)$. Taking $H$ to infinity
and then $\varepsilon$ to zero proves
$H^{-1}\sum_{h=1}^H|c(h)|\to0$ by Cauchy--Schwarz.

Choose a character at each prime of $\mathcal P(M)$ and at
least one nontrivial one. Set
$F(n)=\mathbf e(ny)\prod_p f_p(n)$ using the corresponding
functions. For fixed $h$ the average of
$F(n+h)\overline{F(n)}$ is $\mathbf e(hy)\prod_p c_p(h)$.
Indeed approximate each factor by the periodic product just
analyzed, use the Chinese remainder theorem for the relatively
prime periods, and let the periods increase. Its absolute value
has Ces\`aro mean zero since one nontrivial factor does.
Averaging $F(n)$ over shifts $1,\ldots,H$ changes its mean up to
$X$ by $O(H/X)$. Applying Cauchy--Schwarz to this shifted average,
expanding the square and letting $X\to\infty$ gives
\[
 \limsup_{X\to\infty}\left|X^{-1}\sum_{n<X}F(n)\right|^2
 \le\frac1H+\frac2H\sum_{h=1}^{H-1}\left|\prod_p c_p(h)\right|.
\]
Thus the mean is zero at every frequency $y$.

\emph{Combining the tests.}
Expand each prescribed value by character orthogonality on
$G_{p,k_p}$, and expand the progression indicator by finite
Fourier inversion. Every term with a nontrivial group character
has mean zero, even after multiplication by
$\mathbf e(j(\beta n+\eta))$ for any integer $j$. For the
remaining terms only $j=0$ and zero progression frequency can
contribute, by the geometric sum and irrationality of $\beta$.
This gives the stated product on dividing by the density of
the progression. To pass from trigonometric polynomials to the
interval use continuous periodic upper and lower bounds differing
only in arbitrarily small neighborhoods of the endpoints, then
approximate them uniformly by trigonometric polynomials.
Finally \textup{(IV.43)} on $L$ is approximable by
unions of progressions up to arbitrarily small upper density
by Theorem~\textup{IV.7.2}. On $n=3L+e$ these are again unions
of progressions. Applying the result on each piece and letting
the density error tend to zero proves the last assertion.
\end{proof}

Put $\theta=\arg((7+4\mathrm i\sqrt2)/9)\in(0,\pi/3)$ and
$\xi=1/2+\theta/\pi$. As $\cos\theta=7/9=1-2/9$ we have
$\theta=2\arcsin(1/3)$. Thus this is the $\xi$ of
Corollary~\textup{III.4.11}. If $\theta/\pi$ were rational then
$(7+4\mathrm i\sqrt2)/9$
would be a root of unity, making its sum with its inverse,
$14/9$, a rational algebraic integer, which it is not. Therefore
$\beta=3\xi-3/2$ and $\eta=\xi/2$ are allowed in
Theorem~\ref{thm:joint-local}. The phase variable in this case
is $((6n+1)\xi-3n)/2$ modulo one, incorporating the parity
of the numerator in that corollary. Any fixed interval of positive
length survives together with all the fixed congruences and the
normalized ternary test. The moving interval of
Corollary~\textup{III.4.11} shrinks to zero and is outside this
conclusion. Positive density for every fixed modulus does not
produce a single additional integer satisfying the equality.

\begin{corollary}[Explicit prime factors of the density]\label{cor:joint-local-primes}
If $p\ge5$ and $\mathcal Z_p=\varnothing$, put
\[
 B_p=\left\langle 9,\;a_d3^{-d}\ (0\le d<p)\right\rangle
                        \subseteq\mathbb F_p^\times .
\]
Then $G_{p,1}=B_p$ and $|G_{p,k}|=p^{k-1}|B_p|$. In particular
$\gamma(5^k)=1/(2\cdot5^{k-1})$ and
$\gamma(7^k)=1/(3\cdot7^{k-1})$ for $k\ge1$.
\end{corollary}
\begin{proof}
In the quotient by $B_p$, Lucas reduction gives the image of
$a_n$ as the image of $3$ raised to the digit sum of $n$.
This image has order dividing two. The digit sum has the parity
of $n$ since $p$ is odd, so $a_{3n}$ and $a_n$ have the same
image. This proves $G_{p,1}\subseteq B_p$.

Conversely let $F(n)$ be the class of $a_n$ modulo $G_{p,1}$
in the multiplicative quotient of $\mathbb F_p^\times$. We have
$F(3n)=F(n)$ and $F(pn+d)=F(n)F(d)$ for $0\le d<p$. For
$c=0,1,2$, take a digit $d$ with $3d=pc+d'$, $0\le d'<p$.
Such a digit exists as each interval $[pc/3,p(c+1)/3)$ has
length greater than one. Computing $F(3(pn+d))$ gives
\[
 F(3n+c)F(d')=F(n)F(d).
\]
Taking $n=0$ and dividing yields $F(3n+c)=F(n)F(c)$.
For $p$-digits $0\le d<p-1$ and ternary digits $c=0,1$ choose
$n$ congruent to $d$ modulo $p$ and $c$ modulo three. Adding
one causes no carry in either base, so
\[
 F(d+1)/F(d)=F(n+1)/F(n)=F(c+1)/F(c).
\]
All these ratios therefore equal $F(1)$, and $F(d)=F(1)^d$
on the base-$p$ digits. At $d=3$ we have $F(3)=F(1)$, proving
$F(1)^2=1$. Since $a_1=3$, every generator of $B_p$ is trivial
in this quotient. This proves the other inclusion. The kernel
calculation in Theorem~\ref{thm:joint-local} gives the order at
all powers. For the examples, the residues at digits in
increasing order are $(1,3,4,3,1)$ modulo five and
$(1,3,2,3,1,6,1)$ modulo seven, by \eqref{dig:eq:Adelta-rec}.
The normalized digits $a_d3^{-d}$ lie in $\{1,4\}$ and
$\{1,2,4\}$ respectively, and $9$ generates each displayed group.
\end{proof}

\subsection{Uniform estimates with moving rotation intervals}
\label{sec:rotation-law}

We prove Theorem~\ref{intro:joint} by making the correlation
argument quantitative. We first sum against a single additive
character, uniformly over its frequency. We then give an exact
finite expansion for an interval test up to a bounded number of
restrictions on the integer variable.

\begin{lemma}\label{lem:dig-power}
For some $0<\rho_M\le 1/2$ and all integers $X\ge2$,
\[
 \sup_{y\in\mathbb R}\left|
 \sum_{0\le n<X}
 \big(\mathbf1_{\mathcal E(M,g)}(n)-\gamma(M)\big)\mathbf e(ny)
 \right|\ll_M X^{1-\rho_M},
 \qquad \mathbf e(t)=\exp(2\pi\mathrm i t).
\]
The implied constant and the exponent are independent of $g$.
\end{lemma}
\begin{proof}
For $p\mid M$ with $\mathcal Z_p\ne\varnothing$, the exceptional
set for $p^{k_p}\mid D(n)$ has size
\[
 \ll_M (1+\log X)^{2k_p}X^{\log_p(p-1)} .
\]
Indeed apply the digit count in Theorem~\ref{thm:joint-local}
to $a_n$ and $a_{3n}$ with $r=\lceil\log_p(3X)\rceil$ digits.
Both indices are below $p^r$. The bound follows on using
$\binom rj\le r^j$ and $(p-1)^r\le (p-1)(3X)^{\log_p(p-1)}$.
As $\log_p(p-1)<1$, these finitely many exceptional sets cost a
power saving. We may therefore omit these conditions.

Write $t=|\mathcal P(M)|$. If $t=0$ the remaining indicator is
identically one. Otherwise the character formula on each finite
abelian group is
\[
 \mathbf1_{\{U_{p,k_p}(n)=g_p\}}
 =\frac1{|G_{p,k_p}|}\sum_{\chi_p}
       \overline{\chi_p(g_p)}\chi_p(U_{p,k_p}(n)).
\]
The all-trivial tuple gives $\gamma(M)$.
For any other tuple put
$f_p(n)=\chi_p(U_{p,k_p}(n))$ and
$F(n)=\mathbf e(ny)\prod_{p\in\mathcal P(M)}f_p(n)$.
For a nontrivial factor the Fourier estimate
\eqref{eq:local-fourier-decay} implies
\[
 \max_{0\le j<Q}
 \left|Q^{-1}\sum_{n<Q} f_p(n)\mathbf e(-jn/Q)\right|
 \ll_M Q^{-\alpha},\qquad Q=p^r .
\]
In fact the exponent from the selected slots is
$-\log(1-\tau\delta)/(s\log p)>0$, with $\delta$ decreased
if necessary to ensure $\tau\delta<1$. Take $\alpha$ to be the
minimum of $1/4$ and all these positive exponents. Only finitely
many characters and primes occur. If all groups are trivial the
preceding expansion already proves the assertion.

Put $H=\lfloor X^{1/(4t)}\rfloor$. For each $p$ choose a power
$Q_p$ in $[H^{1+\alpha},pH^{1+\alpha})$, and set $Q_*=\prod_pQ_p$.
For sufficiently large $X$ these powers exceed $p^{k_p}$, and
\[
 Q_*\le \left(\prod_p p\right)X^{(1+\alpha)/4}
       \ll_M X^{5/16}.
\]
For $1\le h<H$ let $c_{p,Q_p}(h)$ be the complete periodic
correlation denoted by $c_Q(h)$ in the preceding proof.
The exceptional carry classes there occupy proportion
$\ll_M h/Q_p$ in a full period, hence proportion
$\ll_M h/Q_p+Q_p/X$ up to $X$ by discarding the last
incomplete period. All factors have modulus one. Replacing the
factors successively, averaging the resulting periodic product
over complete periods of length $Q_*$ and using the Chinese
remainder theorem gives
\begin{align*}
 X^{-1}\sum_{n<X}F(n+h)\overline{F(n)}
 &=\mathbf e(hy)\prod_p c_{p,Q_p}(h)
           +O_M\left(\sum_p h/Q_p+Q_*/X\right)\\
 &=\mathbf e(hy)\prod_p c_{p,Q_p}(h)
           +O_M(H^{-\alpha}+X^{-11/16}).
\end{align*}
Fix one nontrivial factor and put $Q=Q_p$. The other
correlations have modulus at most one. The finite Parseval
calculation in Theorem~\ref{thm:joint-local} yields
\begin{align*}
 \frac1H\sum_{1\le h<H}\left|\prod_p c_{p,Q_p}(h)\right|
 &\le\left(\frac QH\cdot\frac1Q
     \sum_{0\le h<Q}|c_{p,Q}(h)|^2\right)^{1/2} \\
 &\ll_M H^{\alpha/2}Q^{-\alpha}
 \le H^{-\alpha/2}.
\end{align*}
Here $Q\ge H$ and $Q/H\le pH^\alpha$.

Write $S=X^{-1}\sum_{n<X}F(n)$. Replacing $F(n)$ by the mean
of $F(n+j)$ over $0\le j<H$ changes $S$ by at most $2H/X$.
Squaring and applying Cauchy--Schwarz to the mean over $n$,
each diagonal contributes $1$ and each positive difference $h$
occurs $H-h$ times. In shifting the starting point in each
correlation back to zero the error is at most $2H/X$. Thus
\[
 |S|^2\le\frac1H+
 \frac2H\sum_{1\le h<H}
 \left|X^{-1}\sum_{n<X}F(n+h)\overline{F(n)}\right|+O(H/X)
 \ll_M H^{-\alpha/2}.
\]
This proves $|S|\ll_M X^{-\alpha/(16t)}$. Taking the minimum
with $1/2$ and half the finitely many exponents
$1-\log_p(p-1)$ from the exceptional sets proves the lemma,
with empty lists of exponents omitted.
\end{proof}

\begin{lemma}\label{lem:dig-rot}
Let $X\ge2$ be an integer. For any real $\beta,\eta$ and interval
$J\subseteq[0,1)$, the test $\{\beta n+\eta\}\in J$ on the integers
$0\le n<X$ is a disjoint union of a bounded number of sets
\[
 n\in I,\qquad an\bmod q\in R,
\]
where $I$ is an interval of integers, $1\le q\le8X$, $a$ is an
integer and $R$ consists of consecutive residues modulo $q$.
The second indicator has an additive Fourier expansion in $n$
whose sum of absolute coefficients is $O(\log(2X))$.
\end{lemma}
\begin{proof}
Two of the $8X+1$ numbers $\{j\beta\}$, $0\le j\le8X$, lie
in the same one of $8X$ half-open subintervals of equal length.
Subtracting gives $\beta=a/q+\varepsilon$ with $1\le q\le8X$
and $|\varepsilon|<1/(8Xq)$. Place the $q$ points
$\{\eta+r/q\}$ on the circle, $0\le r<q$. During $0\le n<X$
the perturbation $\varepsilon n$ moves the point for
$r=an\bmod q$ by less than $1/(8q)$. Each endpoint of $J$ has
at most one grid point within distance $1/(8q)$ in the circle.
Remove those at most two residues. For the remaining residues
membership is unchanged, so the accepted residues form one
circular interval with at most two points removed. Splitting at
the removed points gives a bounded number of consecutive sets.
For each removed residue separately we need only test
\[
 \eta+r/q+\varepsilon n\in J+\ell,\qquad \ell\in\mathbb Z.
\]
The real range on the left has length less than $1/(8q)$, so
it meets at most two integer translates of $J$. Each preimage
is an interval, including when $\varepsilon=0$, where the preimage
is either empty or the whole range. This construction respects the
inclusion or exclusion of endpoints.

For the second assertion use finite Fourier inversion.
\[
 \mathbf1_R(an\bmod q)=
 \sum_{j=0}^{q-1}b_j\mathbf e(jan/q),\qquad
 b_j=q^{-1}\sum_{u\in R}\mathbf e(-ju/q).
\]
We have $|b_0|\le1$. For $1\le j<q$ the geometric sum gives
$|b_j|\le 1/(q|\sin(\pi j/q)|)\le 1/(2\min(j,q-j))$,
where the last bound uses concavity of sine on $[0,\pi/2]$.
Summation gives the claimed logarithm, also for $q=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:joint}]
Apply Lemma~\ref{lem:dig-rot} independently to the $d$ tests.
After distributing the products we have $O_d(1)$ disjoint pieces.
Each piece restricts $n$ to an integer interval and multiplies
$d$ finite Fourier expansions by the progression indicator
$b^{-1}\sum_{j=0}^{b-1}\mathbf e(j(n-a)/b)$. The latter has
coefficient sum in absolute value one. Multiplication adds
frequencies and gives total absolute coefficient sum
$O_d((\log(2X))^d)$. Subtracting two initial sums in
Lemma~\ref{lem:dig-power} bounds the error on every integer
interval, with initial lengths zero and one covered directly.
Thus the total error is
\[
 O_{M,d}\big(X^{1-\rho_M}(\log(2X))^d\big)
     =O_{M,d}(X^{1-\rho_M/2}).
\]
This proves the uniform statement with $\delta_M=\rho_M/2$.

For the density assertion, fix the progression and all the real
parameters. For each nonzero $\mathbf h\in\mathbb Z^d$,
$b\sum_j h_j\beta_j$ is irrational. On writing $n=a+b\ell$,
the sum of the corresponding exponential over any consecutive
range of $\ell$ has modulus at most
$2/|1-\mathbf e(b\sum_j h_j\beta_j)|$. Its mean tends to zero.
Hence any trigonometric polynomial in the $d$ circle coordinates
has limiting mean equal to its constant coefficient. Approximate
each interval indicator above and below by continuous periodic
functions between zero and one differing only in arbitrarily
small endpoint neighborhoods. Their products bound the box
indicator. Continuous periodic functions are uniform limits of
trigonometric polynomials, so the difference of the limiting
integrals is at most the sum of the lengths of these neighborhoods.
Letting these lengths decrease to zero gives
$\#\mathcal S/(X/b)\to\prod_j|J_j|$. Division of the first
assertion by $X/b$ completes the proof.
\end{proof}

\begin{corollary}[A growing number of constraints]\label{cor:growing}
Let $\rho_M$ be as in Lemma~\ref{lem:dig-power}. For the sets of
Theorem~\ref{intro:joint} the absolute error is at most
\[
 C_M X^{1-\rho_M}(C\log(2X))^d
\]
with $C$ absolute and $C_M$ independent of $d$. In particular the
error is $O_M(X^{1-\rho_M/2})$ uniformly for
\[
 0\le d\le\frac{\rho_M\log X}{2\log(C\log(2X))},
\]
with $C=40$. No independence of the frequencies is needed.
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:dig-rot} the accepted circular interval splits into
at most two ordinary intervals before deleting exceptional points.
Two deletions add at most two intervals. Each deleted point contributes
at most two pieces. Thus eight pieces suffice. The coefficient norm
of each is at most $1+\sum_{j\le q/2}1/j\le 2+\log(8X)$ for $q\le8X$.
Multiplying the expansions, including the progression with norm one,
bounds the total norm over all products by
$(8(2+\log(8X)))^d\le(40\log(2X))^d$ for $X\ge2$.
Every product uses a single integer interval after intersection.
Lemma~\ref{lem:dig-power} bounds its sum by the difference of two
initial sums at a cost $C_M X^{1-\rho_M}$ independently of the
frequency. This proves the first assertion. Taking logarithms of the
last factor proves the second.
\end{proof}

For fixed frequencies linearly independent together with $1$ over $\mathbb Q$ one may
also impose the normalized ternary condition in
Theorem~\ref{thm:joint-local}. Approximate its set by a finite
union of progressions as in the last paragraph of that proof,
apply Theorem~\ref{intro:joint} to each disjoint residue class,
and let the upper density of the symmetric difference tend to
zero. The approximation gives no power-saving assertion for that
additional condition.

\subsection{Scope of the restrictions}
The restrictions at different primes are simultaneous. A remaining
candidate must satisfy all of them, including the shifted ternary
conditions and the one-sided phase condition of
Corollary~\textup{III.4.11}. None gives an upper bound for all
remaining indices. Conjecture~\ref{dig:conj:ternary-unique} remains open.

\appendix
\section{Integral interpolation of adjacent coefficients}
\label{app:adjacent}
Here we prove the transfer used in
Sections~\ref{sec:polynomial-progression} and~\ref{sec:multi}.
The proof uses the factorial sum \eqref{dig:eq:Adelta-sum}.
A third moment appears during reduction. A coefficient at infinity
detects its unwanted component and shows that this component
vanishes. This part of the proof also applies at two, where the
estimates in Section~\ref{sec:local-two} replace the estimates on
the full disc below.

Throughout the appendix $p$ is a prime other than three, $v=v_p$
and $\mathcal T_p$ denotes the ring $\mathbb Z_p\langle y\rangle$
of restricted integral series. We use the coefficient norm from
Section~\ref{sec:polynomial-progression}. This ring and its
multivariable versions are complete. In fact each coefficient of a
Cauchy sequence has a limit, and modulo any fixed power of $p$ the
series stabilize to a polynomial. Also, a restricted series in one
variable which vanishes at all sufficiently high powers of $p$ is
zero. Otherwise division by the first nonzero power of the variable
and passage to the limit would give a nonzero constant.

\begin{theorem}\label{thm:autotransfer}
For $p\ge5$ there is a matrix $M(y)$ with entries in $\mathcal T_p$
such that $M-I\in py\,\mathrm{Mat}_{2\times2}(\mathcal T_p)$ and
\[
 Y(pn)=M(n)Y(n),\qquad
 Y(n)=(a_n,a_{n-1})^{\mathsf t}\quad(n\ge1).
\]
\end{theorem}

\subsection{Reduction of moments}
Write $T(y,k)$ for the summand in \eqref{dig:eq:Adelta-sum},
extended by zero outside $0\le3k\le y$. Write
$[F]_y=\sum_{0\le3k\le y}T(y,k)F(y,k)$ for integral $y\ge0$.
Put
\[
 \beta(y)=\left(y+1,-\frac y3,\frac{1-y}3,\frac{2-y}3\right),
 \quad P_y(k)=(y+k+1)m(m-1)(m-2),\quad m=y-3k .
\]
The sum of the $\beta_i(y)$ is two. The ratio of successive
summands gives
\begin{equation}\label{eq:auto-ratio}
 27(k+1)^4 T(y,k+1)=-P_y(k)T(y,k),\qquad
 -P_y(k)=27\prod_{i=1}^4(k+\beta_i(y)).
\end{equation}
At the upper endpoint $m=0,1,2$ makes the first equality valid
with both sides zero. Define
\begin{equation}\label{eq:auto-Z}
 Z_*(y,k)=\tfrac43 k^2+
  \left(-\tfrac89 y^2-\tfrac89 y+\tfrac8{27}\right)k+
  \tfrac{23}{81}y^3+\tfrac4{27}y^2-\tfrac8{81}y .
\end{equation}
We have $[1]_y=a_y$ and $[Z_*]_y=y^3a_{y-1}$ for $y\ge1$.
Indeed set $R_y(k)=4k^4/(3(y+k))$. Applying \eqref{eq:auto-ratio}
and expanding the cubic in $m$ gives
\begin{align*}
 \frac{R_y(k+1)T(y,k+1)}{T(y,k)}-R_y(k)
 &=-\frac4{81}m(m-1)(m-2)-\frac{4k^4}{3(y+k)}\\
 &=Z_*(y,k)-\frac{y^3m}{3(y+k)} .
\end{align*}
In the sum weighted by $T(y,k)$ the left side telescopes,
with $R_y(0)=0$ and the last shifted summand zero. The ratio
$m/(3(y+k))$ changes the weight to $T(y-1,k)$, including when
$m=0$.

Multiplying \eqref{eq:auto-ratio} by $k^{d-3}$ for $d\ge3$
and reindexing its left side yields
\begin{equation}\label{eq:auto-moment}
 [27k^4(k-1)^{d-3}+P_y(k)k^{d-3}]_y=0 .
\end{equation}
The omitted lower term vanishes by $k^4$, and a zeroth power
is one. The two highest terms of $P_y(k)$ are $-27k^4-54k^3$.
The terms of degree $d+1$ in the relation cancel, leaving
$-27(d-1)$ at degree $d$. Successive substitution thus reduces
$k^d$ to a row $R_d(y)$ on $1,k,k^2$, with the first three rows
the corresponding coordinate rows. Induction gives
\[
 (d-1)!\,R_d(y)\in\mathbb Z_p[y]^{1\times3}\qquad(d\ge1).
\]
Indeed the previous rows become integral after multiplication by
$(d-2)!$, and $27$ is a unit. The sharper estimate needed at
two is proved in Lemma~\ref{lem:two-transfer} directly from
\eqref{eq:auto-moment}.

\subsection{A projection valid at every prime except three}
Fix an integer $y\ge0$. For $1\le i\le4$ let $j_i\in[0,p-1]$
represent $-\beta_i(py)$ modulo $p$. Then $j_1=p-1$, $j_2=0$.
The remaining residues solve $3j_i\equiv-1,-2\bmod p$,
respectively. Their sum is $p-1$, since it is congruent to $-1$
and lies between zero and $2p-2$. Thus
$(\beta_i(py)+j_i)/p$ are the four $\beta_i(y)$ in some order.
In the last two entries the integers $(1+3j_3)/p,(2+3j_4)/p$
are positive, different and sum to three.

Define for $k\ge0$
\begin{align}
 W_p(y,0)&=3^{(p-1)y},\qquad
 \frac{W_p(y,k+1)}{W_p(y,k)}=
 \frac{\prod_i\prod_{\substack{0\le j<p\\j\ne j_i}}
          (pk+\beta_i(py)+j)}
      {\prod_{j=1}^{p-1}(pk+j)^4},\label{eq:auto-W}\\
 J_{p,r}(y,k)&=\prod_{j=0}^{r-1}
       \frac{\prod_i(pk+\beta_i(py)+j)}{(pk+j+1)^4}
                   \qquad (0\le r<p).\label{eq:auto-J}
\end{align}
In $p$ consecutive steps of \eqref{eq:auto-ratio} the factors at
$j_i$ and the denominator $(pk+p)^4$ give the coarse ratio.
The remaining factors give \eqref{eq:auto-W}, whose initial value
is $T(py,0)/T(y,0)$. The next $r$ steps give \eqref{eq:auto-J}.
Thus, on the coarse support,
\[
 T(py,pk+r)=T(y,k)W_p(y,k)J_{p,r}(y,k).
\]
The first step beyond the fine support has zero numerator, and
$3(pk+r)\le py$ implies $3k\le y$. In particular the test
\[
 E_{p,F}(y,k)=W_p(y,k)\sum_{r=0}^{p-1}
                      J_{p,r}(y,k)F(py,pk+r)
\]
satisfies $[E_{p,F}]_y=[F]_{py}$.

\begin{lemma}\label{lem:auto-projection}
For each fixed integral $y\ge0$, $W_p(y,k)$ extends to a
restricted series in $k$ with $v([k^h]W_p(y,k))\ge h$.
For $F=1,Z_*$, whenever the termwise reduction of $E_{p,F}$
converges to $A_0+A_1 k+A_2 k^2$, one has
\[
 A_1+w(y)A_2=0,\qquad w(y)=\tfrac23(y^2+y)-\tfrac29.
\]
Consequently the reduced expression is $f_F+g_FZ_*(y,k)$ with
$g_F=3A_2/4$ and $f_F=A_0-g_F Z_*(y,0)$.
\end{lemma}
\begin{proof}
For an integer quadruple $\mathbf b$ of sum two put
\[
 L_b(x)=
 \begin{cases}\prod_{j=1}^{b-1}(x+j),&b\ge1,\\
  (\prod_{j=b}^0(x+j))^{-1},&b\le0,
 \end{cases}
 \qquad R^*_{\mathbf b}(x)=\prod_iL_{b_i}(x).
\]
This rational function starts with $x^{-2}$ at infinity and all
Laurent coefficients are integral by geometric expansion.
For a polynomial $H$ let $\rho_{\mathbf b}(H)$ be the coefficient
of $x^{-1}$ in $R^*_{\mathbf b}(x)H(x)$. Then
$|\rho_{\mathbf b}(H)|_p\le\|H\|$. The functional varies
continuously in $\mathbf b$ on each monomial. Indeed the coefficient
of $x^{-h}$ in the formal logarithm of $x^2R^*_{\mathbf b}$ is
\[
 \frac{(-1)^{h+1}}h\sum_i\sum_{j=1}^{b_i-1}j^h
       \qquad(h\ge1),
\]
where for $b_i\le0$ the inner sum is $-\sum_{j=b_i}^0j^h$.
Each inner sum is a rational polynomial in $b_i$: expand $j^h$
in falling factorials, divide each by its factorial to obtain
binomial polynomials with the corresponding factorial multipliers,
and sum by Pascal's relation. The same polynomial works for negative
endpoints by its difference equation. Formal exponentiation to any
fixed degree proves the assertion. Approximate the first three
coordinates freely by integers and use the sum to determine the
last. Density and the norm bound extend the functional to quadruples
in $\mathbb Z_p^4$ of sum two and to restricted tests by truncation.

At $\mathbf b=\beta(y)$ write $\rho_y$ for this functional. We find
\[
 \rho_y(1)=0,\qquad \rho_y(k)=1,\qquad
 \rho_y(k^2)=\tfrac12\sum_i\beta_i(y)(\beta_i(y)-1)=w(y).
\]
In particular $\rho_y(Z_*)=0$. Translation by one preserves
the coefficient of $x^{-1}$ at infinity: polynomial terms stay
polynomial, $x^{-1}$ retains its leading coefficient and all
lower powers begin in order at most $-2$. Apply this to
$R^*_{\mathbf b}(x)x^4(x-1)^{d-3}$. As
\[
 \frac{R^*_{\mathbf b}(x+1)}{R^*_{\mathbf b}(x)}
 =\frac{\prod_i(x+b_i)}{(x+1)^4},
\]
the translated expression is $R^*_{\mathbf b}(x)x^{d-3}\prod_i(x+b_i)$.
Passing to $\mathbf b=\beta(y)$ and using \eqref{eq:auto-ratio}
shows that $\rho_y$ kills the polynomial inside the brackets
in \eqref{eq:auto-moment}. Hence reduction preserves $\rho_y$,
also for convergent reduced series by continuity.

Choose integer quadruples $\mathbf b$ of sum two tending to
$\beta(py)$ with these same residues modulo $p$. Set
$b_i'=(b_i+j_i)/p=\lceil b_i/p\rceil$. Their sum is two
and their limit is $\beta(y)$ up to permutation. In the quotient
$R^*_{\mathbf b}(pk)/R^*_{\mathbf b'}(k)$, cancel shifts divisible
by $p$. In the positive product they give
$p^{b_i'-1}L_{b_i'}(k)$ by taking $p,\ldots,p(b_i'-1)$
in steps of $p$. In the inverse product the same formula follows
by taking $pb_i',\ldots,0$. Let $D_{\mathbf b}$ be the value
of the quotient at zero after cancellation. It is nonzero with
$v(D_{\mathbf b})=\sum_i(b_i'-1)=-2$ since all remaining shifts
are units. Thus
\[
 U_{\mathbf b}(k)=
 \frac{R^*_{\mathbf b}(pk)}{D_{\mathbf b}R^*_{\mathbf b'}(k)}
\]
is a product of factors $(1+pk/j)^{\pm1}$ with $p\nmid j$.
Its coefficient of degree $h$ has valuation at least $h$.
The successive ratio of $U_{\mathbf b}$ has the form
\eqref{eq:auto-W} with $b_i$ replacing $\beta_i(py)$, by cancellation
of the factors $p(k+b_i')$ and $p^4(k+1)^4$. Since $U_{\mathbf b}(0)=1$,
its values at all nonnegative integers tend to
$W_p(y,k)/W_p(y,0)$. The uniform coefficient bound gives convergence
in coefficient norm. Indeed every subsequence has a further
subsequence converging coefficientwise by compactness of
$\mathbb Z_p$, and the bounds on the tails give convergence in norm.
The limit is unique by the identity principle applied at powers
of $p$. If the original sequence did not converge, the same
argument applied to a subsequence staying a fixed distance from
the limit would be a contradiction. This proves the assertion on
$W_p$. It also gives convergence of
\[
 U_{\mathbf b,r}(k)=
 \frac{R^*_{\mathbf b}(pk+r)}{D_{\mathbf b}R^*_{\mathbf b'}(k)}
 =U_{\mathbf b}(k)\prod_{j=0}^{r-1}
        \frac{\prod_i(pk+j+b_i)}{(pk+j+1)^4}
\]
to $W_p(y,k)J_{p,r}(y,k)/W_p(y,0)$, as every $j+1$ here is a unit.

For any polynomial $H$ we have the exact identity
\[
 \sum_{r=0}^{p-1}\rho_{\mathbf b'}
   \big(U_{\mathbf b,r}(k)H(pk+r)\big)
 =\frac{\rho_{\mathbf b}(H)}{pD_{\mathbf b}}.
\]
To see this, for polynomial tests the functional sums all finite
residues by partial fractions, with a positive sign for our
coefficient convention. The poles of $R^*_{\mathbf b'}$ are integers.
For the restricted rational test $G=U_{\mathbf b,r}(k)H(pk+r)$
use its polynomial truncations on $|k|_p\le1$. At a pole $k_0$
of order $a$ with principal part $\sum_{i=1}^a c_{-i}(k-k_0)^{-i}$
the residue of $R^*_{\mathbf b'}G$ is
\[
 \sum_{i=1}^a c_{-i}\sum_{h\ge i-1}[k^h]G
                     \binom{h}{i-1}k_0^{h-i+1}.
\]
This is continuous in the coefficient norm since $|k_0|_p\le1$.
Thus the functional sums exactly the residues in the closed unit
disc of $R^*_{\mathbf b}(pk+r)H(pk+r)/D_{\mathbf b}$, since $G$
has no poles there. Each integer pole $x_0$ before substitution is
in this disc in exactly one class $r\equiv x_0\bmod p$ under
$k_0=(x_0-r)/p$. Its residue is divided by $p$ since
$x-x_0=p(k-k_0)$. This proves the identity including possible
multiple poles.

Now take $H(x)=F(py,x)$ for $F=1,Z_*$. On the right,
$\rho_{\mathbf b}(H)\to0$ and $v(1/(pD_{\mathbf b}))=1$.
The left side tends to $\rho_y(E_{p,F})/W_p(y,0)$ by joint
continuity, since the functional is symmetric in the four parameters.
Thus $\rho_y(E_{p,F})=0$. Applying the functional after reduction
gives $A_1+w(y)A_2=0$. The formulas for $f_F,g_F$ follow by
comparing the coefficient of $k^2$ and the constant term
in \eqref{eq:auto-Z}.
\end{proof}

\subsection{Joint convergence and the first four powers of the prime}
From here on $p\ge5$. We give the estimates needed to reduce
$E_{p,F}$ in both variables, including the smallest prime in this range.
For $z\ge0$ put
\[
 \mathcal U_p(z)=\frac{(pz)!}{(p!)^z z!}
 =\prod_{j=0}^{z-1}\prod_{w=1}^{p-1}(1+pj/w).
\]
Cancellation of the multiples of $p$ gives the product. In the
central ratio $T(py,pk)/T(y,k)$ the exponents of $p!$ sum to
$(y+k)-(y-3k)-4k=0$ and the signs cancel. Thus
\begin{equation}\label{eq:auto-block}
 W_p(y,k)= (3^{p-1})^{y-3k}
   \frac{\mathcal U_p(y+k)}
        {\mathcal U_p(y-3k)\mathcal U_p(k)^4}
\end{equation}
on the support. We will verify it as a series in $k$ for every
fixed integer $y\ge0$, as required by Lemma~\ref{lem:auto-projection}.

Write $g(z)=\prod_{w=1}^{p-1}(1+pz/w)-1$ and
$\eta=(p-1)/p$. The coefficient of $z^i$ in $g$ has valuation
at least $i+1$ for $1\le i<p-1$, since
$\prod_{w=1}^{p-1}(1+X/w)\equiv1-X^{p-1}\bmod p$ by their
common roots and constant term. At $i=p-1$ the valuation is $p-1$.
In the expansion $g(z)=\sum_{i=1}^{p-1}g_i\binom zi$ this gives
$v(g_i)\ge\eta(i+1)$, because each monomial expands integrally in
binomial polynomials of no higher degree.

Put $b_j=\Delta^j\mathcal U_p(0)$, where
$\Delta f(z)=f(z+1)-f(z)$. We claim $v(b_j)\ge\eta j$.
The assertion holds at $j=0$. For $j\ge1$ take $\Delta^{j-1}$
at zero in $\Delta\mathcal U_p=g\mathcal U_p$. On the needed
arguments $0,\ldots,j-1$, binomial inversion gives
$\mathcal U_p(z)=\sum_{l<j}b_l\binom zl$. In a product
$\binom zi\binom zl$ the coefficient of $\binom zm$ is
$\binom{m}{m-i,\,m-l,\,i+l-m}$ when
$\max(i,l)\le m\le i+l$, and zero otherwise, by counting pairs
of subsets according to their union. Taking the difference extracts
$m=j-1$, so only products $g_i b_l$ of valuation at least
$\eta(i+1+l)\ge\eta j$ occur. This proves the induction without
assuming convergence. Now the expansion
$\sum_{j\ge0}b_j\binom zj$ converges in coefficient norm, since
$v(j!)\le j/(p-1)$. At degree $d$ its valuation is at least
\[
 \min_{j\ge d}\left(\lceil\eta j\rceil-v(j!)\right)
 \ge\gamma d,\qquad \gamma=\eta-1/(p-1)\ge11/20.
\]
It agrees with $\mathcal U_p$ at the nonnegative integers and the
difference equation extends to all of $\mathbb Z_p$ by continuity.

Products of series satisfying the degree bound $\gamma d$ still
satisfy it, as do inverses with unit constant term by geometric
expansion and substitutions of integral linear forms without
constant term. In particular $\mathcal U_p(z)\in1+pz\mathcal T_p$
with variable $z$. The exponential
$\exp((y-3k)\log(3^{p-1}))$ has the same bound because
$3^{p-1}\in1+p\mathbb Z_p$ and $d-v(d!)\ge\gamma d$.
This proves convergence of the right hand side of
\eqref{eq:auto-block}. To identify the extension, divide its
value at $k+1$ by its value at $k$. The factor from the first
factorial argument is $\prod_{w=1}^{p-1}(1+p(y+k)/w)$.
The three factors from decreasing the second argument give
\[
 3^{-3(p-1)}
 \prod_{a=1}^3\prod_{w=1}^{p-1}(1+p(y-3k-a)/w)
\]
after including the exponential. In the numerator of
\eqref{eq:auto-W}, for coordinates two through four, the integers
$3j+b$ with $0\le j<p$ and $b=0,1,2$ range from zero to $3p-1$.
Deleting the multiples of $p$ leaves exactly $ap-w$ above.
Negating all $3(p-1)$ factors leaves their product unchanged.
The four denominator blocks give
$\prod_{w=1}^{p-1}(1+pk/w)^4$. This proves the same successive
ratio as in \eqref{eq:auto-W}. The value at zero agrees, so the
two series agree at all nonnegative integers $k$, and hence as series.

Write $H_F=\sum_{r=0}^{p-1}J_{p,r}(y,k)F(py,pk+r)$.
Its coefficients in total degree $d$ have valuation at least $d$:
the variables occur through $py,pk$, and every denominator has
unit constant term. At $(0,0)$ the terms for $r>0$ vanish because
of the factor $pk-py/3$, so $H_1(0,0)=1$ and $H_{Z_*}(0,0)=0$.
After reduction, each term of $W_p H_F$ of positive total degree
$N$ and $k$-degree $d$ therefore has coefficient valuations at least
\[
 \gamma N-\frac{N-1}{p-1}
 =\left(1-\frac1p-\frac2{p-1}\right)N+\frac1{p-1}.
\]
This uses the denominator $(d-1)!$ if $d>0$, and no loss otherwise.
The bound is positive and tends to infinity. It exceeds three
for $N\ge10$: the expression equals
$(1-1/p)N-(2N-1)/(p-1)$ and is smallest at $p=5$.

For $H_{Z_*}$ we also need every term of degrees four through
nine to vanish modulo $p^4$ after reduction. The bounds on the
coefficients of $W_p$ in total degrees $0,\ldots,8$ are at least
\[
 \begin{array}{c|rrrrrrrrr}
 d&0&1&2&3&4&5&6&7&8\\ \hline
 v&0&1&2&3&3&3&4&5&5
 \end{array}
\]
Indeed for $1\le j\le7$ the lower bounds for
$\lceil\eta j\rceil-v(j!)$ are $1,2,3,4,3,4,5$,
using $v(j!)\le\lfloor j/5\rfloor$ in this range.
For $j\ge8$ use $\gamma j\ge 44/10$. Taking successive minima
over $j\ge d$ gives the displayed row for $\mathcal U_p$.
The row is nondecreasing with increments at most one and satisfies
$w_a+w_b\ge w_{a+b}$ for its entries $w_d$ with $a+b\le8$.
For example if the smaller index is at most three its value is
that index, and the only remaining pair is $(4,4)$. Thus the
same bounds hold for the products and inverses in
\eqref{eq:auto-block}; the exponential also satisfies them by
$d-v(d!)$. Since $H_{Z_*}$ has no constant term, the bound in
degree $N$ for $W_p H_{Z_*}$ is at least $1+w_{N-1}$.
For $N=4,5,6,7,8,9$ this gives $4,4,4,5,6,6$.
Reduction costs at most one for $N\le9$ and nothing for $N\le5$.
The only possible deficiency is $p=5$, $N=d=6$. That coefficient
is obtained by setting $y=0$. Lemma~\ref{lem:auto-projection}
gives $v([k^h]W_p(0,k))\ge h$, and $H_{Z_*}(0,k)$ has the same
bound, so the coefficient actually has valuation at least six.
This proves the asserted precision in every case.

\begin{proof}[Proof of Theorem~\ref{thm:autotransfer}]
For $F=1,Z_*$ reduce $E_{p,F}$ to $A_0(y)+A_1(y)k+A_2(y)k^2$
with $A_i\in\mathcal T_p$ as above. The equation
$A_1+wA_2=0$ of Lemma~\ref{lem:auto-projection} is an identity
of series since it holds on all nonnegative integers. We get
\begin{align}
 a_{pn}&=f_1(n)a_n+n^3g_1(n)a_{n-1},\label{eq:auto-first}\\
 (pn)^3a_{pn-1}&=f_{Z_*}(n)a_n+n^3g_{Z_*}(n)a_{n-1}
 \qquad(n\ge1).\label{eq:auto-second}
\end{align}
The positive degrees of $E_{p,1}$ vanish modulo $p$ after
reduction, so $f_1\equiv1$ and $g_1\equiv0$ modulo $p$.
Also $f_1(0)=1$ exactly, by taking $y=0$ in the moment identity
since $Z_*(0,0)=0$.

We next show that $g_{Z_*}$ is constant and $f_{Z_*}$ has degree
at most three modulo $p^4$. By the estimates just proved we
can work with the truncation
\[
 B_0(y)+B_1(y)k+B_2(y)k^2+ck^3,\qquad\deg B_i\le3-i ,
\]
where $c$ is constant. Reducing the cubic term by
\eqref{eq:auto-moment} gives
\[
 k^3\longmapsto
 \frac{(18y^2+18y-33)k^2+(-8y^3+6y^2+14y-6)k
                   +y^4-2y^3-y^2+2y}{54}.
\]
Insert these coefficients in $A_1+wA_2=0$. The only term of
degree four in $y$ is $c(2/3)(18/54)y^4$, so $c\equiv0\bmod p^4$.
Then the degree-three term implies $(2/3)[y]B_2\equiv0\bmod p^4$.
Thus the formulas for $g_{Z_*}$ and $f_{Z_*}$ in
Lemma~\ref{lem:auto-projection} give the claimed degrees.

Take $n=p^j$. By \eqref{eq:auto-first} we have
$a_n\equiv a_1=3\bmod p$. Hence \eqref{eq:auto-second} gives
$v(f_{Z_*}(p^j))\ge3j$. If the first nonzero coefficient occurred
at degree $i<3$ with valuation $b$, then for $j>b$ its term
would have valuation $ij+b<(i+1)j\le3j$, smaller than all later
terms. This proves $h=f_{Z_*}/y^3\in\mathcal T_p$. In particular,
both $h$ and $g_{Z_*}$ are constant modulo $p^4$.

It remains to identify the constants after normalizing the
second coordinate. First, for all $n\ge1$,
\begin{equation}\label{eq:auto-preceding}
 a_{pn-1}-a_{n-1}\in p^{1+v(n)}\mathbb Z_p .
\end{equation}
Indeed the summand for $a_{n-1}$ at $0\le3k<n$ is
\[
 (-1)^k3^{n-1-3k}\binom{n-1}{3k}\binom{n+k-1}k
              \frac{(3k)!}{(k!)^3}.
\]
For $k>0$ its valuation is at least $\max(0,v(n)-v(k))$
since $\binom{n+k-1}k=(n/k)\binom{n+k-1}{k-1}$. Applied with
$pn$ in place of $n$, this removes all indices prime to $p$
at the desired precision. At $pk$ the ratio to the coarse term
is $W_p(n,k)$, since the preceding index multiplies the summand
on both scales by $(n-3k)/(3(n+k))$. By \eqref{eq:auto-block}
and $\mathcal U_p(z)\in1+pz\mathbb Z_p\langle z\rangle$,
\[
 v(W_p(n,k)-1)\ge 1+\min(v(n),v(k)).
\]
Each argument of the complete factorial factors is divisible by
the indicated common power of $p$, and the exponential has the
same property since $\log(3^{p-1})\in p\mathbb Z_p$.
Combining the bounds gives $1+v(n)$ also at $k=0$, with
$v(0)=+\infty$. Summation proves \eqref{eq:auto-preceding}.

Divide \eqref{eq:auto-second} by $n^3$ and take $n=1,3$.
By the constant reductions and \eqref{eq:auto-preceding},
\[
 \begin{pmatrix}3&1\\3&9\end{pmatrix}
 \binom{h(0)}{g_{Z_*}(0)}
 \equiv p^3\binom{1}{9}\pmod{p^4}.
\]
Here $a_0=1,a_1=3,a_2=9,a_3=3$, and the determinant is $24$.
Thus $(h,g_{Z_*})\equiv(0,p^3)\bmod p^4$ coefficientwise.
The required transfer is
\[
 M(y)=\begin{pmatrix}
 f_1(y)&y^3g_1(y)\\
 h(y)/p^3&g_{Z_*}(y)/p^3
 \end{pmatrix}\in I+p\,\mathrm{Mat}_{2\times2}(\mathcal T_p).
\]
Finally take $n=p^j,3p^j$. The first coordinate of $Y(n)$
agrees modulo $p$ with its starting value by \eqref{eq:auto-first},
and the second does so by \eqref{eq:auto-preceding}. The two
columns therefore have unit determinant. The second row of
$M(0)-I$ applied to either column is zero modulo $p^{j+1}$,
since $M(n)-M(0)$ is divisible by $p^{j+1}$ and the second
coordinate changes by a multiple of $p^{j+1}$. Inverting the two
columns and letting $j$ increase gives a zero second row. The
first row already vanishes at zero, proving $M-I\in py\,
\mathrm{Mat}_{2\times2}(\mathcal T_p)$.
\end{proof}

\section{A uniform bound on isolated solutions along shifted powers}
\label{app:uniform-orbits}

Theorem~\ref{thm:shift-prime-tower} gives a particularly strong
conclusion when the two central limits do not both vanish.
Theorem~\ref{thm:polynomial-progression} allows arbitrary limits,
but its counting argument works with one polynomial at a time.
Here we allow the leading coefficient $c$ in $cp^r+e$ to vary
without any bound. The estimates apply to either sign of the shift.
We will use the full pair of adjacent coefficients, including the
second coordinate when the first one vanishes in the limit.

For an integer $e\ne0$, set $\sigma=1$ if $e>0$ and $\sigma=-1$
if $e<0$. Put
\[
 h=|e|-(1-\sigma)/2,\qquad k=3|e|-(1-\sigma)/2 .
\]
For $j\ge1$ write $d_j=((j-1)!)^3 a_{j-1}$ and put $d_0=1$.
In the notation of \eqref{eq:integral-transition} use only the
forward polynomials $q_j(X)=\prod_{i=1}^j(X+i)^3$ here, including
$q_0=1$. Fix a prime $p\ge5$, let $v=v_p$ with $v(0)=+\infty$,
and define
\begin{align}
 \Delta_{p,e}
 &=2v\big(d_h d_k q_h(-1/3)\big)+5p\,\mathbf1_{\{h=0\}},
 \label{eq:orbit-content}\\
 m_{p,e}&=3(h+k)+32\Delta_{p,e}.\notag
\end{align}
The valuation is finite, since $a_j$ is odd and the factors in
$q_h(-1/3)$ are nonzero.

\begin{theorem}[Uniform shifted-power bound]\label{thm:uniform-orbits}
Let $p\ge5$ be prime and $e\ne0$ an integer. For every integer $c\ge1$ there are at most $m_{p,e}$ integers $r\ge0$
such that $cp^r+e\ge1$ and $D(cp^r+e)=0$.
The same bound holds with $D(n)$ replaced by
$\lambda a_{3n}+\mu a_n$ for arbitrary
$(\lambda,\mu)\in\mathbb Q_p^2\setminus\{(0,0)\}$.
If $e\ne-1$, the bound is uniform also in $p$ upon replacing
$\Delta_{p,e}$ by
\[
 2\left\lfloor\log_5\!\left(
  |d_hd_k|\prod_{i=1}^h (3i-1)^3\right)\right\rfloor.
\]
\end{theorem}

\begin{theorem}[Three late heights]\label{thm:three-orbit-heights}
For fixed $p\ge5$ and integer $e$, at most three integer exponents
$r\ge r_0(p,e)$ can give $cp^r+e\ge1$ and $D(cp^r+e)=0$,
uniformly in integers $c\ge1$. For $e\notin\{0,-1\}$ one may take
a single $r_0(e)$ for every $p\ge5$, and $r_0=1$ outside an
explicit finite set of primes given in \eqref{eq:orbit-minors}.
For every $e$ these bounds also hold for the linear combinations
in Theorem~\ref{thm:uniform-orbits}, uniformly in $\lambda,\mu$.
\end{theorem}

The count $m_{p,e}$ is effective. We distinguish it from the
existence of a common late range at the exceptional primes.
We first prove the estimates on the transfer needed for both results.

\subsection{The transfer at opposite arguments}
Write $Z(X)=\Pi(X)^{-1}$ using the product preceding
\eqref{eq:power-transition}. For a restricted series let $w$ be
the least valuation of its coefficients. We use $w(0)=+\infty$
and for matrices take the minimum over entries. For scalar series
the product rule for $w$ follows by factoring from each series
the power of $p$ given by its least coefficient valuation.
The reductions of the remaining series are nonzero polynomials
over $\mathbb F_p$, whose product is nonzero.
It extends $w$ to quotients of such series. Let
\[
 J=\begin{pmatrix}0&1\\1/81&0\end{pmatrix},\qquad
 T(X)=U_1(X)/q_1(X),\qquad
 T^{[p]}(X)=T(pX+p-1)\cdots T(pX).
\]

\begin{lemma}\label{lem:orbit-transfer}
For the matrix $M$ of Theorem~\ref{thm:autotransfer} we have
\begin{align}
 M(X+1)T(X)&=T^{[p]}(X)M(X),\label{eq:orbit-connection}\\
 \det M(X)&=81^{(p-1)X},\qquad
 M(X)=81^{(p-1)X}J M(-X)J^{-1}.\label{eq:orbit-reflection}
\end{align}
The exponential denotes the restricted series with base
$81^{p-1}\in1+p\mathbb Z_p$. Further,
\[
 w([X^i]Z)\ge i/32\quad(i\ge0),\qquad
 w(Z_{21})\le5p.
\]
\end{lemma}
\begin{proof}
If a matrix $H(X)$ of restricted series kills $Y(n)$ at every
positive integer $n$, it is zero. Indeed, divide out its first
nonzero power of $X$ if necessary. At $n=p^j$ and $3p^j$ the
columns $Y(n)$ tend to $\Pi(1)Y(1)$ and $\Pi(3)Y(3)$.
Modulo $p$ these are $(3,1)^{\mathsf t}$ and $(3,9)^{\mathsf t}$,
whose determinant $24$ is a unit. Passing to the limit now
contradicts a nonzero constant coefficient. After clearing
denominators this argument proves \eqref{eq:orbit-connection},
since both sides applied to $Y(n)$ give $Y(pn+p)$.

The determinant $\det T(X)=81X^3/(X+1)^3$ telescopes to
$\det T^{[p]}(X)=81^p X^3/(X+1)^3$. Thus
$81^{-(p-1)X}\det M(X)$ is unchanged under $X\mapsto X+1$,
and it is one at zero. Density of the nonnegative integers proves
the determinant formula.

Direct inversion using $P(-1-X)=-P(X)$ gives
\[
 T(X)=81J T(-X-1)^{-1}J^{-1},\qquad
 T^{[p]}(X)=81^p J T^{[p]}(-X-1)^{-1}J^{-1}.
\]
The second identity follows by multiplying the first in reverse
argument order. Put $\widetilde M(X)=81^{(p-1)X}J M(-X)J^{-1}$.
The connection at $-X-1$ gives
\[
 M(-X-1)T(-X-1)^{-1}
       =T^{[p]}(-X-1)^{-1}M(-X).
\]
Consequently $\widetilde M$ satisfies the same connection as $M$.
Both equal $I$ at zero. Evaluating the connection at zero shows
that $M(1)-\widetilde M(1)$ kills the first column of $T(0)$,
which is $Y(1)$. Induction using the connection gives the same
statement for $Y(n)$ at every $n\ge1$. The matrix argument above
proves \eqref{eq:orbit-reflection}.

For the degree estimate, a term of total degree $N$ in $E_{p,F}$
in Appendix~\ref{app:adjacent} contributes after reduction with
valuation at least $3N/10$ for $N\ge1$, by the estimate there
before the low-degree table. Its reduced coefficient polynomials
have degree at most $2N$. Indeed the coefficient of $k^{d-j}$,
$j\ge1$, in the relation eliminating $k^d$ in
\eqref{eq:auto-moment} has $y$-degree at most $j+1\le2j$,
since the two original products have total degree at most $d+1$.
Each drop by $j$ thus costs at most $2j$ in degree, and the
leading coefficient is constant. Passing from $A_0,A_2$ to
$f_F,g_F$ and then to $M$ raises the degree by at most three
in total and loses at most three powers of $p$. For the entry
involving division by $y^3$ one just reads the coefficient three
places later in the sum defining $f_{Z_*}$. Hence, for $i>3$,
\[
 w([X^i]M)\ge \tfrac3{20}(i-3)-3.
\]
For $i\ge30$ this is at least $i/32$. At $1\le i<30$ use
$M-I\in pX\,\mathrm{Mat}_{2\times2}(\mathcal T_p)$.
The bound $i/32$ is preserved under matrix products, substitution
of $p^a X$ for $X$ with $a\ge0$, and coefficient limits.
The geometric series for the inverse of $\Pi$ therefore gives
the same estimate for $Z$.

To treat $h=0$ we also control a nondiagonal entry.
By \eqref{eq:orbit-reflection} put
$b=w(M_{21})=w(M_{12})$, initially allowing infinity.
Every entry of $T^{[p]}$ has $w\ge-3$ because its common
denominator $\prod_{i=1}^p(pX+i)^3$ has $w=3$.
The lower right entry of \eqref{eq:orbit-connection} gives
\[
 T^{[p]}_{22}M_{22}
   = M_{21}(X+1)T_{12}-T^{[p]}_{21}M_{12}.
\]
Translation by one preserves $w$ by applying the binomial theorem
in both directions. As $w(M_{22})=w(T_{12})=0$, this yields
$w(T^{[p]}_{22})\ge b-3$.

The coefficient of $X^{3p}$ in the numerator of $T^{[p]}_{22}$
with the above denominator is $p^{3p}(C^p)_{22}$, with
$C=\left(\begin{smallmatrix}14&-81\\1&0\end{smallmatrix}\right)$.
Put $\lambda_\pm=7\pm4\mathrm i\sqrt2$. The characteristic
equation gives
\[
 (C^p)_{22}=-81\frac{\lambda_+^{p-1}-\lambda_-^{p-1}}
                          {\lambda_+-\lambda_-}.
\]
This integer is nonzero, since $\lambda_+/\lambda_-=\rho^2$
with $\rho=(7+4\mathrm i\sqrt2)/9$ of infinite order. Indeed
$\rho+\rho^{-1}=14/9$ is not an algebraic integer.
Its absolute value is at most
$162\cdot9^{p-1}/(8\sqrt2)<p^{2p}$ for $p\ge5$, using
$9/p^2\le9/25$. Consequently $b\le3p+v((C^p)_{22})\le5p$.
Finally $Z(pX)=M(X)Z(X)$ follows by splitting off the first
factor of $\Pi$. The entry identity
\[
 M_{21}(X)Z_{11}(X)=Z_{21}(pX)-M_{22}(X)Z_{21}(X)
\]
gives $b\ge w(Z_{21})$ and completes the proof.
\end{proof}

\begin{corollary}[Reflected coefficient at every height]
\label{cor:orbit-reflected}
For $p\ge5$ prime and $n\ge1$ one has
\[
 a_{pn-1}\equiv81^{(p-1)n}a_{n-1}\pmod{p^{3+3v_p(n)}} .
\]
\end{corollary}
\begin{proof}
First we show that $E(M(X)-I)$ belongs to
$p^3 X^3\mathcal T_p^{1\times2}$, with $E=(1,0)$.
For $F=1$, the bounds of Appendix~\ref{app:adjacent} on
$W_p H_1$ imply that every term of total degree $N\ge3$
vanishes modulo $p^3$ after reduction. For $3\le N\le5$
the coefficient has valuation at least three with no loss,
and for $6\le N\le9$ it has valuation at least four with
loss at most one. Here the table through degree eight extends
with the lower bound five at degree nine by
$\lceil9\gamma\rceil\ge5$ in that appendix. Multiplying by
$H_1$ preserves these bounds since its coefficients at degree
$i$ are divisible by $p^i$ and the stated bounds grow by at
most one per degree. For $N\ge10$ use the general estimate
there. The reduced expression $A_0+A_1k+A_2k^2$ therefore has
$\deg A_i\le2-i$ modulo $p^3$. The coefficient of $X^2$ in
$A_1+(\frac23(X^2+X)-\frac29)A_2=0$ gives $A_2\equiv0$.
Hence $g_1\equiv0$ and $f_1$ has degree at most two modulo
$p^3$. Since $f_1(0)=1$, \eqref{eq:auto-first} at $n=1,2$
and $a_{pn}\equiv a_n\bmod p^3$ from
\cite[Theorem~1.2]{AlinquantOsburn} imply $f_1\equiv1$. Here both $a_1=3,a_2=9$ and the interpolation determinant $2$
are units. Thus the first row difference is divisible by $p^3$.

If its first nonzero coefficient occurred at degree $d<3$,
divide the row by $X^d$ and specialize at $n=p^j,3p^j$.
The same supercongruence at height $j+1$ gives
$v((a_{pn}-a_n)/n^d)\ge3(j+1)-dj\to\infty$.
The two independent limiting columns in the proof of
Lemma~\ref{lem:orbit-transfer} would annihilate this coefficient,
a contradiction. This proves the claimed divisibility.
Reflection \eqref{eq:orbit-reflection} now puts the second
row of $81^{-(p-1)X}M(X)-I$ in the same ideal. Evaluation at $n$
and multiplication by $Y(n)$ give the result.
\end{proof}

\subsection{The two poles of the interpolated rows}
In this argument $E=(1,0)$ and $J_+=I$, $J_-=J$, with the
subscript chosen according to $\sigma$. For $s=1,3$ put
\[
 j_1=h,\quad j_3=k,\qquad
 L_s(X)=E U_{j_s}(\sigma sX)J_\sigma Z(sX),\qquad
 \widehat Q_s(X)=q_{j_s}(\sigma sX).
\]
All entries are restricted integral series. For $x=cp^r$ we have
\begin{equation}\label{eq:orbit-rows}
 \frac{L_s(x)}{\widehat Q_s(x)}\Pi(sc)Y(sc)
 =\begin{cases}
 a_{s(x+e)},&e>0,\\
 81^{j_s} a_{s(x+e)},&e<0
 \end{cases}
 \qquad (x+e\ge1).
\end{equation}
Indeed $Z(sx)\Pi(sc)Y(sc)=Y(sx)$ by
\eqref{eq:power-transition}. For $e>0$ use the forward recurrence.
For $e<0$ start at argument $-sx$ and make $i$ forward steps.
The initial column and the resulting column are respectively
\[
 (a_{sx-1},a_{sx}/81)^{\mathsf t},\qquad
 (81^i a_{sx-1-i},81^{i-1}a_{sx-i})^{\mathsf t}.
\]
This follows by substituting $-sx+i$ into $T$ and using
$P(-1-y)=-P(y)$. The stated condition
on $x$ ensures that the denominators in all steps are nonzero.

\begin{proof}[Proof of Theorem~\ref{thm:uniform-orbits}]
Take arbitrary two-entry columns $u,w_0$ over $\mathbb Z_p$,
at least one with a unit coordinate, and let
\[
 B(X)=\widehat Q_3(X)L_1(X)u+\widehat Q_1(X)L_3(X)w_0 .
\]
We prove $w(B)\le\Delta_{p,e}$. For each $s$ with $j_s\ge1$
consider $x_s=-\sigma/s$. At this point $\sigma s x_s=-1$.
The determinant of the two rows $L_s(x_s),L_s'(x_s)$ has
valuation exactly $2v(d_{j_s})$. To see this, write $j=j_s$ and
$U_j(Y)=U_{j-1}(Y+1)U_1(Y)$. The first entry of
$E U_{j-1}(0)$ is $d_j$ by starting the recurrence at
$a_0=1$ with the second entry arbitrary (its multiplier is zero
at the first step). The bottom rows of $U_1(-1)$ and
$U'_1(-1)$ vanish, while their top rows are
\[
 t=(-3,81),\qquad t'=(13,-243),\qquad
 \det\begin{pmatrix}t\\t'\end{pmatrix}=-324 .
\]
Thus the two rows at $Y=-1$ before multiplication by
$J_\sigma Z(sX)$ are $d_jt$ and $d_jt'+b_j^*t$ for some integer
$b_j^*$. In the determinant the multiple of $t$ drops out.
Both remaining contributions have a factor $d_j^2$, including
the term differentiating $Z$. The latter vanishes modulo $p$
after removing this factor since $Z'\equiv0\bmod p$.
The reduced determinant is therefore congruent to
$-324\,\sigma s\det J_\sigma$ modulo $p$, a unit.
Multiplying a row by a scalar function multiplies this determinant
by the square of its value, because the derivative of the scalar
adds a multiple of the original row.

Suppose $B$ is divisible coefficientwise by $p^b$. At $x_3$,
$\widehat Q_3$ vanishes to order three. Hence $B(x_3),B'(x_3)$ test only
$w_0$, with row determinant of valuation
\[
 \delta_3=2v\big(q_h(-1/3)d_k\big).
\]
The adjugate formula gives $w(w_0)\ge b-\delta_3$.
Subtract its contribution to $B$. Since $\widehat Q_3$ has unit leading
coefficient, the Gauss product rule gives
$w(L_1u)\ge b-\delta_3$. For $h\ge1$ the same two-row argument
at $x_1$ gives $w(u)\ge b-\delta_3-2v(d_h)$.
For $h=0$ we have $L_1=(Z_{21},Z_{22})$. At zero its value is
$(0,1)$, so $v(u_2)\ge b-\delta_3$. Subtraction and
Lemma~\ref{lem:orbit-transfer} give $v(u_1)\ge b-\delta_3-5p$.
In all cases the unit coordinate forces $b\le\Delta_{p,e}$.
This proves the desired bound, and in particular $B\ne0$.

Before the multiplication by $Z$ the two polynomial rows in $B$
have degree at most $3(h+k)$. Lemma~\ref{lem:orbit-transfer}
bounds the valuation at degree $i>3(h+k)$ below by
$(i-3(h+k))/32$. Thus the last index attaining the minimum
valuation of $B$ is at most $m_{p,e}$. This also bounds the
number of distinct zeros on $\mathbb Z_p$. Indeed if $x$ is a
zero, the quotient by $X-x$ has coefficient at $X^j$ equal to
$\sum_{l>j} [X^l]B\cdot x^{l-j-1}$. These coefficients tend to
zero and the last minimum drops by exactly one, by inspecting
the coefficient immediately before the last minimizing index.
A constant reduction cannot vanish. Induction proves the bound.

Now use $u=\mu\Pi(c)Y(c)$ and $w_0=\lambda\Pi(3c)Y(3c)$,
multiplying the respective columns also by $81^{-h},81^{-k}$
if $\sigma=-1$. They are not both zero, since $\Pi$ is invertible
and $a_n$ is odd. A common nonzero scalar makes them integral with
a unit coordinate. By \eqref{eq:orbit-rows} each exponent in the
theorem gives a distinct zero $X=cp^r$ of $B$.
Finally $3^{3h}q_h(-1/3)=\prod_{i=1}^h(3i-1)^3$ is an integer
and $p\ge5$ does not divide the power of three. This proves
the last assertion by bounding the valuation of a nonzero
integer $m$ by $\lfloor\log_5|m|\rfloor$.
\end{proof}

\subsection{The first four independent coefficients}
The number of relevant heights in a sufficiently deep disc
comes from dimension. To make the disc uniform at large primes
we compute two rational minors of the forward recurrence.
Retain the functions $F_j,G_j$ from \eqref{eq:shift-recurrence}
and write $\widetilde G_j(X)=G_j(X)/X^3$. Thus
\[
 E U_j(X)/q_j(X)=(F_j(X),X^3 \widetilde G_j(X))\qquad(j\ge0).
\]
Here $F_0=1$, $\widetilde G_0=0$ and the second entry of $E U_1(X)$
is $-81X^3$, so the displayed factor persists by induction.
These functions are regular at zero. Put
\[
 b_j=F_j'(0),\qquad \dot\gamma_j=\widetilde G_j'(0),\qquad \gamma_j=\widetilde G_j(0).
\]
Here $\gamma_j$ and $\dot\gamma_j$ denote the value and first
derivative at zero of the divided second entry.
For $j\ge1$ write $\ell_j=\lfloor\log_2 j\rfloor$.
The proof of Theorem~\ref{thm:unbounded-lucas} gives
$F_j(0)=a_j$ and $v_2(b_j)=2-\ell_j$. We claim
\begin{equation}\label{eq:orbit-jet}
 v_2(\gamma_j)=-3\ell_j,\qquad v_2(\dot\gamma_j)=-4\ell_j .
\end{equation}

Use $A,S,\theta$ from the proof of Theorem~\ref{thm:dyadic-shift}.
Starting the shifted recurrence at the column $(0,1)^{\mathsf t}$
gives coefficients $X^3 \widetilde G_j(X)$. With $P=1-14z+81z^2$
and $\mathcal L_X$ obtained by replacing $\theta$ with $\theta+X$
in the operator of \eqref{eq:dyadic-shift-factor}, the constant and
linear terms of
its image under $\mathcal L_X$ are $0,-81X^3 z$, and the
higher terms vanish by the recurrence. Dividing by $X^3$ and
using the shifted factorization gives
\[
 \sum_{j\ge1} \widetilde G_j(X)z^j
       =-81 A\,\mathcal D_X^{-3}(z A^2\sqrt P),
 \qquad \mathcal D_X=S(\theta+X),\quad P=1-14z+81z^2 .
\]
We used $S^3/(PA)=A^2\sqrt P$ as before. On series without a constant
term the inverse first multiplies by $S^{-1}$ and then divides
the coefficient of $z^i$ by $i+X$. Put $s_i=[z^i]S^{-1}$.
Three successive applications therefore give
\[
 \widetilde G_j(X)=-81\!
 \sum_{1\le i\le l\le m\le j}
 \frac{a_{j-m}s_{m-l}s_{l-i}a_{i-1}}
      {(m+X)(l+X)(i+X)} ,
\]
where the first multiplication used $S^{-1}zA^2\sqrt P=zA$.
The numerator factors are integral and $s_0=1$.
Only $i=l=m=2^{\ell_j}$ gives the largest possible valuation
$3\ell_j$ in the denominator at zero. That numerator is odd.
In the derivative a summand has one more factor in the denominator,
of valuation at most $\ell_j$. At the same triple the derivative
of $(i+X)^{-3}$ is $-3i^{-4}$, with odd coefficient. This proves
\eqref{eq:orbit-jet}.

For $e\notin\{0,-1\}$ we have $k\ge3h$, $h\ge1$.
Define
\begin{equation}\label{eq:orbit-minors}
 D_1^*=3a_h b_k-a_k b_h,\qquad
 D_2^*=3\gamma_h \dot\gamma_k-\gamma_k \dot\gamma_h.
\end{equation}
The exceptional primes in Theorem~\ref{thm:three-orbit-heights}
are the primes $p\ge5$ with $p\le k$ or dividing a numerator
of these two rational numbers in lowest terms. This is a finite
set, since $\ell_k>\ell_h$ makes the two terms of each difference
have unequal binary valuations. Explicitly
\[
 v_2(D_1^*)=2-\ell_k,\qquad
 v_2(D_2^*)=-3\ell_h-4\ell_k .
\]

\begin{proof}[Proof of Theorem~\ref{thm:three-orbit-heights}]
We first give the dimension argument. In a finite-dimensional
space of convergent power series over $\mathbb Q_p$ on
$\mathbb Z_p$, choose a basis $f_1,\ldots,f_d$ with distinct
orders at zero. This is obtained by selecting a series of minimum
order and passing to the kernel of its leading coefficient
functional on the current space. At each step the dimension drops
by one. For each $f_i$ write $m_i$ for its order and $a_i^*$
for its leading coefficient. For sufficiently large $R$ and
every nonzero $x\in p^R\mathbb Z_p$ one has
\[
 v(f_i(x))=v(a_i^*)+m_i v(x)\qquad(1\le i\le d).
\]
Indeed, choose $R$ larger than all the differences
$v(a_i^*)-w(f_i)$, so every term of higher degree has strictly
larger valuation. A nonzero combination $\sum_i t_i f_i$ can
vanish there only when at least two lines
$v(t_i a_i^*)+m_i v(x)$ with $t_i\ne0$ jointly attain the
minimum. As $v(x)$ increases, each change of slope of this lower
envelope strictly decreases the active slope. Thus there are at
most $d-1$ distinct valuations where a tie occurs.

For $e\ne0$ apply this argument to the span of the four entries
of $\widehat Q_3L_1,\widehat Q_1L_3$. Its dimension is four by the content
argument above. At $x=cp^r$, the valuations $v(c)+r$ are distinct.
The required common late range follows. At $e=0$ take the entries
of $E Z(X), E Z(3X)$ instead. Their span has dimension at most
four, and the combination representing
$\lambda a_{3cp^r}+\mu a_{cp^r}$ cannot vanish identically.
If $\lambda=0$, use oddness of $a_c$ at $r=0$.
Otherwise the value at $r=0$ would force
$-\mu/\lambda=a_{3c}/a_c\in\mathbb Q^\times$. For every $r$
we would then have $|a_{3cp^r}|=|a_{3c}/a_c|\,|a_{cp^r}|$
in the ordinary absolute value. Up to $X\ge c$ this supplies
$1+\lfloor\log_p(X/c)\rfloor$ indices, contradicting
Theorem~\textup{III.2.1} with fixed $c,p$. The same dimension argument
therefore proves the assertion at zero.

Now take $e\notin\{0,-1\}$ and $p$ outside the exceptional set.
Each $\widehat Q_s$ is a unit as a formal power series over $\mathbb Z_p$
because $p>k$. Its inverse converges on $p\mathbb Z_p$, since
its coefficients are integral. Divide through by $\widehat Q_1\widehat Q_3$
and multiply each of the two resulting rows on the right by
$J_\sigma^{-1}$. These operations preserve the zero test up to
a change of coordinates in the two input columns. The rows are
\[
 (F_{j_s}(\sigma sX),(\sigma sX)^3\widetilde G_{j_s}(\sigma sX))
                   J_\sigma Z(sX)J_\sigma^{-1},\qquad s=1,3 .
\]
Both nondiagonal entries of $M$ are divisible by $X^3$ by
\eqref{eq:auto-first} and \eqref{eq:orbit-reflection}, and
this property passes to products and inverses with invertible determinant
in the power series ring. Thus both second entries above have
order at least three. Moreover $Z\equiv I\bmod p$. For the
two first entries the determinant of coefficients at orders
$0,1$ reduces to $\sigma D_1^*$ modulo $p$. For the two
second entries the determinant at orders $3,4$ reduces to
$27\sigma D_2^*$, by factoring $(\sigma s)^3$ from each column
of coefficients. Both determinants are units. Inverting the
two coefficient matrices separately produces four integral
series with respective orders $0,1,3,4$ and leading coefficients
one. Their coefficients are bounded, so the preceding valuation
argument applies on $p\mathbb Z_p$, even if the inverses of the
$\widehat Q_s$ do not converge on the boundary of the unit disc. This
proves the bound for all $r\ge1$. Taking the maximum of one
and the finitely many remaining thresholds proves the uniform
assertion.
\end{proof}

\begin{corollary}[A common range for the shift by one]
\label{cor:orbit-one}
For $e=1$, every integer $c\ge1$, every prime $p\ge5$ and any nonzero
pair $(\lambda,\mu)\in\mathbb Q_p^2$ there are at most three
integer exponents $r\ge2$ with
$\lambda a_{3(cp^r+1)}+\mu a_{cp^r+1}=0$. For $r\ge1$ the
bound is four, and it is three outside $p=5,13,19,23$.
\end{corollary}
\begin{proof}
Here $(h,k)=(1,3)$. In the notation of
\eqref{eq:orbit-minors} the required values are
\[
\begin{array}{c|rrrr}
 j & a_j & b_j & \gamma_j & \dot\gamma_j\\\hline
 1&3&4&-81&243\\
 2&9&18&-4131/8&21465/16\\
 3&3&94/3&-18873/8&88875/16
\end{array}
\]
For verification, the functions $F_j,\widetilde G_j$ both
obey the forward recurrence at $j\ge1$. For a row of values
$x_j$ and derivatives $y_j$ use, with $P$ the cubic in
\eqref{eq:shift-recurrence},
\[
\begin{aligned}
 (j+1)^3 x_{j+1}&=P(j)x_j-81j^3x_{j-1},\\
 (j+1)^3 y_{j+1}&=P'(j)x_j+P(j)y_j
 -243j^2x_{j-1}-81j^3y_{j-1}-3(j+1)^2x_{j+1}.
\end{aligned}
\]
These give $D_1^*=270$ and
$D_2^*=-12424347/16=-3^7\cdot13\cdot19\cdot23/16$.
We only have to check the indicated exceptional primes.

The first row of $Z-I$ is in $p^3X^3\mathcal T_p^{1\times2}$
by the proof of Corollary~\ref{cor:orbit-reflected}, taking
products and their inverses. The determinant identity
\eqref{eq:orbit-reflection} and $Z(pX)=M(X)Z(X)$ imply
\[
 L=Z'_{22}(0)=(\det Z)'(0)=\frac{\log(81^{p-1})}{p-1}.
\]
Indeed the derivative of the determinant identity for $Z(pX)$
at zero gives $pL=\log(81^{p-1})+L$. Thus
$L\equiv(81^{p-1}-1)/(p-1)\bmod p^2$ by the logarithm series.
The order-$0,1$ minor is exactly $D_1^*$. In the order-$3,4$
minor, the second entry of each row contributes, after division
by $s^3$, the coefficients
$\gamma_{j_s},s(\dot\gamma_{j_s}+L\gamma_{j_s})$ modulo $p^2$.
This follows by multiplying the second column of $Z(sX)$ into
the row in the preceding proof. Consequently the minor divided
by $27$ reduces to $D_2^*+2L\gamma_1\gamma_3$ modulo $p^2$.
For $p=5$ this is a unit. For the other three primes the least
nonnegative residues modulo $p^2$ are
\[
\begin{array}{c|rrr}
 p&81^{p-1}-1&L&D_2^*+2L\gamma_1\gamma_3\\\hline
 13&78&91&156\\
 19&285&76&266\\
 23&506&23&253
\end{array}
\]
Thus each minor has valuation at most one. The same two matrix
inversions now produce series with leading coefficient one and
all coefficients of valuation at least $-1$. At $v(x)\ge2$ every
higher term has strictly larger valuation than the leading term.
The lower envelope argument finishes the proof.
\end{proof}

This conclusion allows arbitrary $c$ even when both central limits
in Theorem~\ref{thm:shift-prime-tower} vanish. The bounds still
allow an isolated solution of Conjecture~\ref{dig:conj:ternary-unique}.

\section{Signed blocks and exclusions for a single index}
\label{app:signed-exclusions}

The bounded-weight argument leaves a finite set of possible
exceptions for each prescribed weight. We now give tests that
can exclude a single solution even when the weight is unrestricted.
The first application excludes any sum of distinct powers of a
prime $p\ge5$ in which precisely one term has negative sign.
The prime and all positions can vary. The second application
eliminates $p^r$ and $1+p^r$ at every height for $p<10^{11}$.

\subsection{A product formula with the first correction}
Fix a prime $p\ge5$ and put $v=v_p$, with $v(0)=+\infty$.
Use $Y(n)=(a_n,a_{n-1})^{\mathsf t}$, $M$ and $J$ from
Appendices~\ref{app:adjacent} and~\ref{app:uniform-orbits}.
Write $b_0=0$ and $b_j=F'_j(0)$ for $j\ge1$, as in
Theorem~\ref{thm:unbounded-lucas}. Let $w\ge2$ and take
\[
 N=\sum_{i=1}^w \sigma_i u_i p^{t_i},\qquad
 0\le t_1<\cdots<t_w,\qquad u_i\ge1,\qquad
 \sigma_i\in\{-1,1\},\quad\sigma_w=1,
\]
where all the positions and magnitudes are integers.
Write $t_0=0$, $l_i=t_i-t_{i-1}$ for $1\le i\le w$ and
$d_i=t_{i+1}-t_i$ for $1\le i<w$. Put
\[
 \eta_0=0,\qquad \eta_i=(1-\sigma_i)/2,\qquad
 q_i=|\eta_i-\eta_{i-1}|,\qquad
 k=\min_{1\le i<w}\big(d_i-\lfloor\log_p(3u_i)\rfloor\big).
\]
Here $q_i$ marks a sign change when the initial sign before the
first term is taken to be positive. We assume $k\ge1$. In
particular $3u_i<p^{d_i}$ for each nonfinal block. Thus
$S_i=\sum_{j=i}^w\sigma_j u_jp^{t_j-t_i}$ is positive for all $i$,
by descending induction using $S_i=\sigma_i u_i+p^{d_i}S_{i+1}$.

\begin{theorem}[Signed product]\label{thm:signed-factors}
For $\tau=1,3$ and $1\le i\le w$ put
\[
 \begin{aligned}
 A_{\tau,i}&=a_{\tau u_i p^{l_i}-q_i},\\
 C_{\tau,i}&=
 \begin{cases}
 \sigma_i\sigma_{i+1}\tau u_{i+1}p^{d_i}b_{\tau u_i-q_i},
                                               &i<w,\\
 0,&i=w,
 \end{cases}\\
 E_{\tau,i}&=\eta_i(1-\tau u_i p^{l_i}-\eta_{i-1}).
 \end{aligned}
\]
Then $C_{\tau,i}\in p^k\mathbb Z_p$ and
\begin{equation}\label{eq:signed-product}
 a_{\tau N}\equiv
 81^{\sum_{i=1}^w E_{\tau,i}}\prod_{i=1}^w(A_{\tau,i}+C_{\tau,i})
                       \pmod{p^{k+1}}.
\end{equation}
There is no assumption that any of the $A_{\tau,i}$ is a unit.
\end{theorem}
\begin{proof}
\emph{The two directions of the shift.}
For $h\ge1$ set $B(h)=(b_h,b_{h-1})^{\mathsf t}$.
Suppose $p^d\mid y$ with $y>0$, $t=\lfloor\log_p h\rfloor<d$.
The argument of Theorem~\ref{thm:shift-prime-tower} gives
\begin{align}
 Y(y+h)&\equiv a_y\big(Y(h)+y B(h)\big)\pmod{p^{2(d-t)}},
 \label{eq:signed-fwd}\\
 Y(y-h)&\equiv 81^{1-h}a_{y-1}J
                 \big(Y(h)-y B(h)\big)\pmod{p^{2(d-t)}}.
 \label{eq:signed-bwd}
\end{align}
For clarity, in its generating function proof one may use
any integral initial column $(c_0,c_{-1})^{\mathsf t}$ and
either $z_0=y$ or $z_0=-y$ as the starting argument.
Define $c_i$ by forward recurrence at $z_0+i-1$
for $1\le i\le h$. No denominator vanishes since $h<p^d\le y$.
With variable $z$ and $A,B,S,\theta$ as in that proof, the
truncated series $C=\sum_{i=0}^h c_i z^i$ satisfies
\begin{align*}
 &\big(S(\theta+z_0)\big)^3\big(C/A-c_0\exp(z_0B)\big)\\
 &\qquad\equiv z_0^3
 \left(A^2\sqrt{1-14z+81z^2}\,(c_0-81z c_{-1})
                         -c_0\exp(z_0B)\right)\pmod {z^{h+1}}.
\end{align*}
Indeed the recurrence leaves the two initial contributions
$z_0^3(c_0-81zc_{-1})$ on applying the shifted operator to $C$,
and \eqref{eq:dyadic-shift-factor} gives the displayed identity.
The series in parentheses is integral and has zero constant
term, since $v([z^i]B)\ge-t$ through $i=h$. Each inverse of
$S(\theta+z_0)$ on this subspace costs at most $t$ digits, by
$v(z_0+i)=v(i)$. Hence $C\equiv c_0 A\exp(z_0B)$ modulo
$p^{3(d-t)}$ through degree $h$. Terms of order at least two
in the exponential have valuation at least $2(d-t)$ since
$j(d-t)-v(j!)\ge2(d-t)$ for $j\ge2$.
It follows that $c_i\equiv c_0(a_i+z_0 b_i)$ modulo
$p^{2(d-t)}$ for all $0\le i\le h$.
For $z_0=y$ use $Y(y)$ as the initial column.
For $z_0=-y$ start with $JY(y)$ and use
$c_i=81^i a_{y-1-i}$ as in the proof of \eqref{eq:orbit-rows}.
The entries $81^{1-h}c_{h-1}$ and $81^{-h}c_h$ are then
$a_{y-h}$ and $a_{y-h-1}$ respectively. This proves both
congruences. The same calculation gives $v(b_i)\ge-t$ for
$0\le i\le h$.

\emph{Transport to the block position.}
For $l\ge1$ set
\[
 M_l(X)=M(p^{l-1}X)\cdots M(X),\qquad M_0(X)=I.
\]
By Theorem~\ref{thm:autotransfer} and \eqref{eq:orbit-reflection},
\[
 M_l(x)Y(x)=Y(p^l x),\qquad
 M_l(-x)J=81^{-(p^l-1)x}J M_l(x)\qquad (x\ge1).
\]
For the second identity use $(p-1)\sum_{j=0}^{l-1}p^j=p^l-1$.
Also $M_l-I$ has coefficients in $p\mathbb Z_p$. Thus for
$x\equiv x'\bmod p^d$, $M_l(x)\equiv M_l(x')\bmod p^{d+1}$,
by factoring the difference of each monomial.

Take $i<w$, $h=\tau u_i$, $y=\tau p^{d_i}S_{i+1}$ and $l=l_i$.
In the identity $Y(\tau p^l S_i)=M_l(\tau S_i)Y(y+\sigma_i h)$
we may replace the matrix by $M_l(\sigma_i h)$ modulo
$p^{k+1}$. As $d_i-t\ge k$ for $t=\lfloor\log_p h\rfloor$,
the error in \eqref{eq:signed-fwd} or \eqref{eq:signed-bwd}
has order at least $2k\ge k+1$. The vector $yB(h)$ is divisible
by $p^k$, so $M_l(h)yB(h)$ may be replaced by $yB(h)$.
The two expressions for $Y(\tau p^l S_i)$ modulo $p^{k+1}$ are
therefore
\[
 \begin{cases}
 a_y\big(Y(p^l h)+yB(h)\big),&\sigma_i=1,\\
 81^{1-p^l h}a_{y-1}J\big(Y(p^l h)-yB(h)\big),&\sigma_i=-1 .
 \end{cases}
\]
Select the first entry if $\eta_{i-1}=0$ and the second otherwise.
In the negative case $J$ interchanges the two entries and divides
the second output by $81$. Thus the selected coordinate before
interchange has shift $q_i$, and the scalar power of $81$
is exactly $E_{\tau,i}$. Since
$S_{i+1}\equiv\sigma_{i+1}u_{i+1}\bmod p$, we get
\[
 a_{\tau p^{l_i} S_i-\eta_{i-1}}
 \equiv81^{E_{\tau,i}}(A_{\tau,i}+C_{\tau,i})
              a_{\tau p^{l_{i+1}}S_{i+1}-\eta_i}\pmod{p^{k+1}}.
\]
At $i=w$ the last factor of the iteration is exactly
$A_{\tau,w}$ because $\sigma_w=1$ and $q_w=\eta_{w-1}$.
The product proves \eqref{eq:signed-product}.
\end{proof}

\subsection{A valuation test from the runs of negative signs}
For the rest of the signed-word argument let every $u_i=1$, and
write $g=\min_{i<w}d_i=k$. Set
\[
 m=\sum_i\eta_i,\qquad b=\tfrac12\sum_i q_i,\qquad
 T_*=\sum_{\substack{i<w\\d_i=g}}\sigma_i\sigma_{i+1}(30-24q_i).
\]
Thus $m$ counts negative signs and $b$ counts maximal runs of
negative signs in the list $\sigma_1,\ldots,\sigma_w$, with zero
digits omitted. Indeed the initial and final signs are positive
when the initial auxiliary sign is included.

For $z\in\mathbb Z_p^\times$ put
\[
 \mathfrak l(z)=\frac1{p-1}\sum_{i\ge1}
       \frac{(-1)^{i+1}}i\big(z^{p-1}-1\big)^i .
\]
This converges since $v(z^{p-1}-1)\ge1$. It is additive on
products by the formal logarithm identity, which follows by
differentiating in each variable and comparing constant terms.
The substitution is valid on $p\mathbb Z_p$ by convergence.
For $i\ge2$ we have $i-v(i)>1$, so the first term determines
$v(\mathfrak l(z))=v(z^{p-1}-1)$ if the latter is finite.
Both sides are infinite otherwise. For $z\equiv1\bmod p$ the
sum equals the usual series for $\log(1+(z-1))$, by the same
identity. Thus $v(\mathfrak l(z))=v(z-1)$ in that class.
In particular congruences between units modulo $p^j$, $j\ge1$,
pass to their logarithms.

For $l\ge0$ define the units
\[
 R_{0,l}=\frac{a_{3p^l}}{a_{p^l}},\qquad
 R_{1,l}=81^{-2(p^l-1)}\frac{a_{3p^l-1}}{9a_{p^l-1}}.
\]
At $l=0$ both equal one. By \cite[Theorem~1.2]{AlinquantOsburn}
and Corollary~\ref{cor:orbit-reflected}, for $x=1,3$ the
sequences $a_{xp^l}$ and $81^{-(p^l-1)x}a_{xp^l-1}$ change by
multiples of $p^{3(l+1)}$ from $l$ to $l+1$. Their four initial
values are units. Division by units gives for $q=0,1$
\[
 R_{q,l}\equiv1\pmod{p^3},\quad
 \mathfrak r_{q,l}=\mathfrak l(R_{q,l}),\quad
 \mathfrak r_q=\lim_{l\to\infty}\mathfrak r_{q,l},\quad
 v(\mathfrak r_q-\mathfrak r_{q,l})\ge3(l+1).
\]
Finally put
\[
 \begin{aligned}
 \mathfrak h&=\mathfrak l(81),&
 \gamma&=v(\mathfrak h)=v(81^{p-1}-1),\\
 \mathfrak b&=-3\mathfrak h+2(\mathfrak r_1-\mathfrak r_0),&
 \mathfrak c&=(w-1)\mathfrak r_0+
 \eta_1(\mathfrak r_0-\mathfrak r_1)+\mathfrak r_{\eta_1,t_1}.
 \end{aligned}
\]

\begin{theorem}[Signed-word test]\label{thm:signed-word}
The values $a_N,a_{3N}$ are units. Their ratio satisfies
\begin{align}
 a_{3N}/a_N&\equiv81^{b-2m}\pmod p,\label{eq:signed-residue}\\
 \mathfrak l(a_{3N}/a_N)&\equiv
       \mathfrak c+b\mathfrak b+p^gT_*\pmod{p^{g+1}}.
       \label{eq:signed-log}
\end{align}
If $81^{2m-b}\not\equiv1\bmod p$ then $v(D(N))=0$.
Otherwise
\[
 \min\{g+1,v(D(N))\}
   =\min\{g+1,v(\mathfrak c+b\mathfrak b+p^gT_*)\}.
\]
In particular an equality $D(N)=0$ requires
\begin{equation}\label{eq:signed-count}
 \gamma+v(b)\ge\min(3,g).
\end{equation}
When $\gamma<3$ and $g>\gamma$, the equality requires
$b\equiv-\mathfrak c/\mathfrak b\bmod p^{g-\gamma}$.
For fixed $w,t_1,\eta_1$ this permits at most one run count if
$p^{g-\gamma}>\lfloor w/2\rfloor$.
\end{theorem}
\begin{proof}
By the unit calculations above all $A_{\tau,i}$ in
Theorem~\ref{thm:signed-factors} are units. For $q_i=0$ the
one-block ratio is $R_{0,l_i}$, and for $q_i=1$ it is
$9\cdot81^{2(p^{l_i}-1)}R_{1,l_i}$. The difference of the
two exterior exponents $E_{3,i}-E_{1,i}$ is $-2\eta_i p^{l_i}$.
The quotient of the correction factors retains only their linear
terms, since $2g\ge g+1$. For $d_i=g$ its contribution after
subtracting one and dividing by $p^g$ is, modulo $p$,
\[
 \sigma_i\sigma_{i+1}\left(
       \frac{3b_{3-q_i}}{a_{3-q_i}}-\frac{b_{1-q_i}}{a_{1-q_i}}
                       \right)
 =\sigma_i\sigma_{i+1}
 \begin{cases}
 30,&q_i=0,\\
 6,&q_i=1.
 \end{cases}
\]
Here we used $A_{\tau,i}\equiv a_{\tau-q_i}\bmod p$,
$81^{p^{l_i}-1}\equiv1\bmod p$ and
$(b_0,b_1,b_2,b_3)=(0,4,18,94/3)$ from
Corollary~\ref{cor:orbit-one} and its proof. The terms with
$d_i>g$ vanish. As $9^{2b}=81^b$, we obtain
\begin{align*}
 a_{3N}/a_N&\equiv81^H\left(\prod_i R_{q_i,l_i}\right)
                       (1+p^g T_*)\pmod{p^{g+1}},\\
 H&=b-2m+2\sum_i(q_i-\eta_i)(p^{l_i}-1)\\
  &=-3b+2\sum_i(q_i-\eta_i)p^{l_i}.
\end{align*}
The first expression for $H$ proves \eqref{eq:signed-residue}.
In the second, $q_1=\eta_1$ and $l_i\ge g$ for $i>1$.
Thus $H\mathfrak h\equiv-3b\mathfrak h\bmod p^{g+1}$.
The logarithm of the last factor is $p^gT_*$ at this precision.
Replacing $\mathfrak r_{q_i,l_i}$ by its limit for $i>1$ costs
nothing since $3(g+1)\ge g+1$. There are $2b-\eta_1$ changes
among those positions, so their contribution together with the
initial position is
\[
 (w-1-2b+\eta_1)\mathfrak r_0+
 (2b-\eta_1)\mathfrak r_1+\mathfrak r_{\eta_1,t_1}.
\]
This proves \eqref{eq:signed-log}. For a ratio reducing to one,
the valuation of its logarithm equals the valuation of $D(N)$
because $a_N$ is a unit. An exact equality therefore implies
$3b\mathfrak h\equiv0\bmod p^{\min(3,g)}$, giving
\eqref{eq:signed-count}. If $\gamma<3$ then
$v(\mathfrak b)=\gamma$ and $v(\mathfrak c)\ge3$, so the final
congruence follows by division. Each negative run requires both
a negative sign and a later positive sign, giving
$0\le b\le\lfloor w/2\rfloor$ and proving the last assertion.
\end{proof}

\begin{corollary}[One negative term]\label{cor:signed-one-negative}
For every prime $p\ge5$, every $w\ge2$ and every choice of
positions, a positive sum of $w$ distinct signed powers of $p$
with precisely one negative sign satisfies $D(N)\ne0$.
In fact $v_p(D(N))=0$ for $p\ge7$ and $v_5(D(N))=1$ at $p=5$.
For every prime $p$ and all integers $r>s\ge0$,
\[
 D(p^r-p^s)\ne0\quad\text{unless }(p,r,s)=(2,1,0).
\]
\end{corollary}
\begin{proof}
Now $b=m=1$, so \eqref{eq:signed-residue} gives $81^{-1}$.
The only prime divisor of $81-1=80$ in the range $p\ge5$ is
five. Here $\mathfrak h\equiv80\bmod25$ and
$\mathfrak c+\mathfrak b\equiv-240\equiv10\bmod25$.
If $g>1$ this already proves the result. If $g=1$, the only
terms contributing to $T_*$ modulo five have $q_i=1$.
At the unique negative sign the contribution is $-6$ if
$d_i=1$, and zero otherwise. At the next positive sign it
is $6$ if that position also starts a gap of one, and zero
otherwise. Hence $T_*\equiv-1,0$ or $1\bmod5$. None cancels
$10$ in $10+5T_*$ modulo $25$. This proves the first statement.
For the last, at $p=2$ the binary expansion has a single run,
so Theorem~\ref{thm:six-ones} leaves only $N=1$. At $p=3$ the
balanced expansion has weight two, excluded for $N>1$ by
Corollary~\textup{IV.6.6} as recalled in the introduction. The equation $p^r-p^s=1$ gives $s=0$ and $p^r=2$.
\end{proof}

\begin{corollary}[One run at five and three signed powers]
\label{cor:signed-one-run}
For $p=5$ and any nonempty single run of negative signs one
has $v_5(D(N))=1$. For every $p\ge5$ and $w\le3$, any positive
signed sum as above involving a negative sign satisfies $D(N)\ne0$.
\end{corollary}
\begin{proof}
Suppose first $p=5$, $b=1$, $m\ge2$. In the preceding argument
the first negative sign is now followed by another negative sign.
Thus the two possible contributions to $T_*$ at sign changes
are both $6$ when present. Hence $T_*\equiv0,1,2\bmod5$.
The values $10+5T_*$ are all nonzero modulo $25$, as required.
The case $m=1$ was already proved.

For the remaining assertion it suffices to treat the signs
$(-1,-1,1)$ with $p\ge7$. Here $b=1$, $m=2$, and
\[
 81^3-1=2^4\cdot5\cdot7\cdot13\cdot73 .
\]
By \eqref{eq:signed-residue} we need only consider $7,13,73$.
Modulo $p^2$ we have
$\mathfrak h/p\equiv-(81^{p-1}-1)/p\bmod p$ by the logarithm
series. Computing $81^{p-1}$ modulo $p^2$ gives
\[
 \begin{array}{c|rrr}
 p&7&13&73\\\hline
 3\mathfrak h/p\bmod p&5&8&53
 \end{array}
\]
so \eqref{eq:signed-count} forces $g=1$.
The first gap contributes $6$ if $d_1=1$ and the second
contributes $-30$ if $d_2=1$. The possible values $6,-30,-24$
must equal the displayed residue modulo $p$ by
\eqref{eq:signed-log}. Only $p=7$ and $T_*=-30$ survive.
Thus $d_2=1$ and $d=d_1\ge2$, giving
$N=7^{t_1}(6\cdot7^d-1)$. By \cite[Theorem~1.2]{AlinquantOsburn}
we have $D(N)\equiv D(6\cdot7^d-1)\bmod343$.
At $d=2$ exact recurrence through $879$ yields
$a_{879}-a_{293}\equiv98\bmod343$.

For $d\ge3$ put $y=6\cdot7^d$. Equations
\eqref{eq:signed-bwd} and Corollary~\ref{cor:orbit-reflected}
give, modulo $343$,
\begin{align*}
 81^2 D(y-1)&\equiv 9a_{3y-1}-81^2a_{y-1}\\
  &\equiv81^{6(7^d-1)}
    \left(9\cdot81^{12(7^d-1)}a_{17}-81^2a_5\right).
\end{align*}
Since $81^6\equiv1\bmod7$, the binomial theorem twice gives
$81^{6\cdot49}\equiv1\bmod343$. Thus the exponent
$12(7^d-1)$ may be replaced by $-12$. The expression in
parentheses reduces to $98$ modulo $343$ by
\eqref{dig:eq:Adelta-rec}. This completes the exclusion.
\end{proof}

\subsection{Positive signs and the two exceptional Wolstenholme primes}
When all signs are positive and $p$ is a fixed prime, the logarithm
in the first correction can be evaluated to any required precision
from finitely many positive powers. We make this effective through
a range of primes for which the Wolstenholme test has been completed.

\begin{theorem}[One-term orders]\label{thm:signed-wolst}
For $5\le p<10^{11}$ prime and every integer $l\ge1$ we have
\[
 v_p(D(p^l))=v_p(\mathfrak r_{0,l})=v_p(\mathfrak r_0)=\delta_p,
 \qquad
 \delta_p=\begin{cases}
 5,&p=5,\\
 4,&p=13,16843,2124679,\\
 3,&\text{otherwise}.
 \end{cases}
\]
For every prime $p<10^{11}$ and every $l\ge1$ both $p^l$ and
$1+p^l$ are excluded as further solutions of
Conjecture~\ref{dig:conj:ternary-unique}.
\end{theorem}
\begin{proof}
As $D(p)\equiv1560p^3B_{p-3}\bmod p^4$ by
Corollary~\ref{cor:interaction-prime}, the only candidates for
higher divisibility in the indicated prime interval are $5,13$
and primes dividing the numerator of $B_{p-3}$.
The latter are the Wolstenholme primes. We use the published
classification in \cite[Theorem~1.1]{BookerHathiMossinghoffTrudgian},
which leaves $16843$ and $2124679$ in this range.

Here is the additional computation at these four primes.
With $Q=p^6$ and $M'=p^{15}$ put $y_i=(i!)^3 a_i$,
$y_{-1}=0$. Multiplying \eqref{dig:eq:Adelta-rec} by $(i!)^3$
gives
\[
 y_{i+1}=(2i+1)(7i^2+7i+3)y_i-81i^6y_{i-1}.
\]
This also gives $y_1$ at $i=0$ from $y_0=1$.
Compute the least residues modulo $M'$ starting at $i=0$ and
ending at $i=3p-1$. At the same time put $u_0=1$ and update
\[
 u_j\equiv u_{j-1}
 \begin{cases}j,&p\nmid j,\\j/p,&p\mid j\end{cases}\pmod Q
 \qquad(1\le j\le3p).
\]
Since $3p<p^2$, $v_p(j!)=\lfloor j/p\rfloor$ in this range.
At $j=p,3p$ divide the recorded $y_j$ by
$p^{3\lfloor j/p\rfloor}$ before multiplying by $u_j^{-3}$
modulo $Q$. Division is exact and leaves at least $15-9=6$
digits. For $z=D(p)\bmod Q$ the outputs are
\[
\begin{array}{r|r|r|r}
 p&v_p(z)&z/p^{v_p(z)}\bmod p&
             (z/p^{v_p(z)})/3\bmod p\\\hline
 5&5&3&1\\
 13&4&2&5\\
 16843&4&14004&4668\\
 2124679&4&497201&873960
\end{array}
\]
All entries in the last two columns are nonzero.
Thus $v_p(D(p))<6$ for every prime under consideration.
Each subsequent change in $D(p^l)$ is divisible by $p^6$
by \cite[Theorem~1.2]{AlinquantOsburn}. Since $a_{p^l}$ is
a unit and $R_{0,l}\equiv1\bmod p^3$, passage to its logarithm
and to the limit preserves the order.

For $p\ge7$, Corollary~\ref{cor:one-plus-prime-tower} now
leaves at most $l=\delta_p$ for $1+p^l$. At $p=5$ and $l\ge6$,
Corollary~\ref{cor:interaction-prime} gives the ratio at
$1+5^l$ congruent to that at $5^l$ modulo $5^6$, so its difference
from one has order five. All remaining $1+p^l$ in this argument
are at most $1+10^{55}$, covered by
Theorem~\textup{III.3.2}. The cases $p=2,3$
for both shapes follow from Corollary~\ref{cor:prime-power-restriction}.
\end{proof}

\begin{corollary}[Unbounded positive weight]\label{cor:signed-positive}
Let $5\le p<10^{11}$ be prime and all signs be positive.
Put $u=\#\{i:t_i>0\}$, $a=v_p(u)$ and $j=\delta_p+a$.
If
\[
           g>j,\qquad \bigl(t_1=0\ \text{or}\ 3(t_1+1)>j\bigr)
\]
then $v_p(D(N))=j$.
If $t_1=0$ or $t_1\ge g$, then $D(N)=0$ requires
$p^{\max(0,g-\delta_p)}\mid u$. For $g=j$ under the same
hypothesis, with $A_g=\#\{i<w:d_i=g\}$, it further requires
\[
 (u/p^a)\frac{D(p)}{3p^{\delta_p}}+30 A_g\equiv0\pmod p .
\]
\end{corollary}
\begin{proof}
Here $b=m=\eta_1=0$, $T_*=30 A_g$, and the ratio reduces to
one modulo $p$. Its logarithm modulo $p^{g+1}$ is
\[
 (w-1)\mathfrak r_0+\mathfrak r_{0,t_1}+30p^g A_g .
\]
If $t_1=0$ the first two terms sum to $u\mathfrak r_0$.
If $t_1>0$ they differ from $u\mathfrak r_0$ by a multiple
of $p^{3(t_1+1)}$. Since $v_p(u\mathfrak r_0)=j$, the first
assertion follows. When $t_1=0$ or $t_1\ge g$, the error
vanishes at precision $g+1$. An exact zero thus requires
$j\ge g$, giving the stated divisibility. If $j=g$, divide the
logarithm by $p^g$ and use
$\mathfrak r_0\equiv\mathfrak r_{0,1}
 \equiv D(p)/a_p\bmod p^{\delta_p+1}$,
since $6\ge\delta_p+1$ and the nonlinear logarithm terms have
order at least $2\delta_p$. Finally $a_p\equiv3\bmod p$.
\end{proof}

The program \texttt{signed\_blocks.py} checks the first correction
against exact recurrence values in $653$ signed words and $6450$
block examples. The program \texttt{wolstenholme.py} performs
the four additional integer calculations in
Theorem~\ref{thm:signed-wolst}. The prime classification itself
is taken from the cited theorem. The proofs leave arbitrary
isolated indices outside these families unresolved.

\subsection{An exclusion through five signed terms}
\begin{theorem}\label{thm:signed-five}
For every prime $p\ge5$, if $2\le w\le5$, all $u_i=1$ and at
least one $\sigma_i$ is negative, then $D(N)\ne0$ at all heights.
\end{theorem}
\begin{proof}
The preceding corollaries leave only $w=4,5$ with $m\ge2$.
We give the reduction to finite tables in detail.

\emph{Truncating the spans.}
At precision $p^K$ one may replace each $d_i$ by $\min(K,d_i)$
in the ratio $a_{3N}/a_N$. To see this, for $\tau=1,3$
write the ordinary base-$p$ digits of $\tau N$ by borrowing.
At position $t_i$ the digit is
$\tau\sigma_i-\eta_{i-1}+p\eta_i$.
The $d_i-1$ intervening positions after $t_i$ have digit
$(p-1)\eta_i$ and the positions before $t_1$ are zero.
All digit coefficients are units. Indeed the digits lie in
$\{0,1,2,3,p-1,p-2,p-3,p-4\}$, and
Proposition~\ref{prop:reflected-lucas} applies to the last four.
In particular all unsigned windows give units by Lucas reduction.

For $n=\tau N$ put $x_j=\lfloor n/p^j\rfloor$,
$z_j=x_j\bmod p^K$ using least nonnegative residues. The Dwork
congruence of Proposition~\ref{prop:lucas} applied to $z_j$
with upper multiplier $\lfloor x_j/p^K\rfloor$ gives
\[
 \frac{a_{x_j}}{a_{x_{j+1}}}\equiv
          \frac{a_{z_j}}{a_{\lfloor z_j/p\rfloor}}\pmod{p^K}.
\]
Multiply over all $j\ge0$, stopping when $x_j=0$.
If $d_i\ge K$, no window of length $K$ can meet both boundary
digits. All windows meeting a boundary retain their entries
and multiplicities when the gap is shortened to $K$. The
deleted windows consist entirely of the intervening digit,
which is identical in $N$ and $3N$, so their factors cancel.
More explicitly, a window meeting the lower part and a window
meeting the upper part depend on at most $K-1$ intervening
digits from their respective ends. These are all still present
after the shortening. The remaining windows contained in the
gap number $d_i-K$ before shortening and zero afterwards.
For the bottom exponent $t_1$ the supercongruence in
\cite[Theorem~1.2]{AlinquantOsburn} allows truncation to
$\lfloor(K-1)/3\rfloor$ since every next change has order
at least $3(1+\lfloor(K-1)/3\rfloor)\ge K$.

\emph{The first two tests.}
For each of the $2^{w-1}$ lists of signs ending with $+1$
retain $m\ge2$ and compute $e=2m-b$. Then $2\le e\le7$.
The possible primes divide $81^e-1$ by \eqref{eq:signed-residue}.
The distinct prime factors at least five are
\[
 \begin{array}{c|l}
 e& p\\\hline
 2&5,41\\
 3&5,7,13,73\\
 4&5,17,41,193\\
 5&5,11,61,1181\\
 6&5,7,13,41,73,6481\\
 7&5,29,547,1093,16493
 \end{array}
\]
These follow by dividing out each integer from two upwards as
often as possible, stopping when its square exceeds the remaining
factor and including the latter if greater than one.
For each listed prime take all gap words in $\{1,2\}^{w-1}$
and require
\[
 \sum_{d_i=1}\sigma_i\sigma_{i+1}(30-24q_i)
       \equiv -3b\,\frac{81^{p-1}-1}p\pmod p .
\]
This is \eqref{eq:signed-log} modulo $p^2$, also when the sum
is empty. At each later stage $K$ keep the signs and replace
every gap equal to $K-1$ by either $K-1$ or $K$ independently,
keeping shorter gaps unchanged. This enumerates every possible
refinement at the next precision.

\emph{Calculation at precision three.}
Here $t_1=0$ suffices. For each $\tau$ start at $S_w=1$ and
descend to $S_1$. At $i<w$ put $y_i=\tau p^{d_i}S_{i+1}$,
and put $y_w=0$. Then modulo $p^3$ we have
\[
 a_{\tau N}\equiv\prod_{i=1}^w
 81^{\,\eta_{i-1}(p^{l_i}-1)\tau S_i+\eta_i(1-\tau-\eta_{i-1})}
 F_{\tau-q_i}(\sigma_i y_i).
\]
Indeed the incoming coordinate $\eta_{i-1}$ scales by the first
part of the exponent by Corollary~\ref{cor:orbit-reflected} for
the second coordinate and the usual supercongruence for the first.
For a positive sign take $\tau-q_i$ forward steps at $y_i$.
For a negative sign take these steps at $-y_i$ after applying
$J$, as in \eqref{eq:signed-bwd}. The other initial value has
multiplier divisible by $y_i^3$ by \eqref{eq:shift-recurrence}.
The remaining power of $81$ is exactly the second part of the
exponent. The last block is positive, so only $F_j(0)=a_j$
is needed there. For the evaluation take $F_{-1}(x)=0$,
$F_0(x)=1$ and iterate \eqref{eq:shift-recurrence} at most
three steps, inverting only units.
\par\vspace{0pt plus 1.5\baselineskip}
The complete nonempty rows after precision two are
\[
 \begin{array}{rr|rrr}
 w&p&\text{left at }2&\text{tested at }3&\text{left at }3\\\hline
 4&7&4&14&1\\
 4&11&2&10&0\\
 4&13&1&1&0\\
 4&41&3&6&0\\
 5&5&7&44&4\\
 5&7&9&51&7\\
 5&11&5&44&2\\
 5&13&3&6&0\\
 5&17&6&18&0\\
 5&41&10&37&0\\
 5&1181&1&4&0
 \end{array}
\]

\emph{Calculation at precisions four through six.}
One may directly use the window formula above with exact recurrence
values through $p^K-1$. We give a shorter computation using only
indices below $p^{K-2}$. Write
$H(x)=\operatorname{diag}(1,81^{(p-1)x})$ and
$C(x)=M(x)-H(x)$. By the proof of
Corollary~\ref{cor:orbit-reflected} every entry of $C(X)$ is
in $p^3X^3\mathcal T_p$. Take $x=\tau S_i$ and
$h=x\bmod p^{K-3}$ with least nonnegative representative.
Here $p\nmid x$, hence $h>0$. The lower digits of $x$ are
of the type just described, so $a_h$ is a unit.
Applying the same Dwork congruence to $h$ and $h-1$ with the
same upper multiplier and precision $K-3$ gives
\[
 a_x a_{h-1}\equiv a_{x-1}a_h\pmod{p^{K-3}},
\]
since their quotients on division by $p$ agree and the common
factor $a_{\lfloor h/p\rfloor}$ is a unit. Therefore
$Y(x)\equiv(a_x/a_h)Y(h)\bmod p^{K-3}$.
Also $C(x)\equiv C(h)\bmod p^K$ by factoring the monomial
differences after division by $p^3$. Thus the first dilation is
\[
 Y(px)\equiv H(x)Y(x)+
        \frac{a_x}{a_h}\big(Y(ph)-H(h)Y(h)\big)\pmod{p^K}.
\]
All further dilations at this position need only $H$ since
$C(p^j x)\equiv0\bmod p^6$ for $j\ge1$.
Starting with $Y(\tau)$, dilate by $p^{l_i}$ at block $i$.
For $i>1$ put $v_0=\tau p^{l_i}S_i$. If the next sign
$\sigma_{i-1}$ is positive, take $\tau$ forward steps from
$Y(v_0)$ at argument $v_0$. Otherwise take $\tau$ forward steps
from $JY(v_0)$ at argument $-v_0$ and replace the resulting
column $(u,v')^{\mathsf t}$ by
$(81^{1-\tau}v',81^{-\tau}u)^{\mathsf t}$.
This is $Y(\tau S_{i-1})$ by the reflection calculation in
\eqref{eq:orbit-rows}. After the dilation at $i=1$ read
the first coordinate.

For every refinement try $t_1=0,1$ at each of these precisions,
retaining a sign and gap word if either value passes. The final
rows count both tests in the fourth column and distinct surviving
words in the fifth.
\[
 \begin{array}{rrr|rr}
 w&p&K&\text{tests}&\text{survivors}\\\hline
 4&7&4&4&0\\
 5&5&4&26&4\\
 5&5&5&8&0\\
 5&7&4&34&5\\
 5&7&5&18&3\\
 5&7&6&6&0\\
 5&11&4&8&2\\
 5&11&5&6&0
 \end{array}
\]
The finite loops are supplied in \texttt{signed\_sieve.py}.
Every initial row is exhausted, proving the assertion.
\end{proof}

\section{Binary shifts on both sides and individual exclusions}
\label{app:twosided}
We return to $v=v_2$, $v(0)=+\infty$, $R(n)=a_{3n}/a_n$.
Here we remove families of individual indices from the possible
exceptional set, at arbitrarily large heights.

\subsection{Approach from below}
For positive odd $m$ and $r\ge1$ put
$U_r^-(m)=a_{3\cdot 2^r m-1}/a_{2^r m-1}$.
\begin{lemma}\label{lem:back-limit}
If $v(y)=s\ge1$ and $y>0$ then $v(a_{2y-1}-a_{y-1})\ge s+2$.
Thus $U_\infty^-(m)=\lim_{r\to\infty} U_r^-(m)$ exists and
$v(U_\infty^-(m)-U_r^-(m))\ge r+2$.
\end{lemma}
\begin{proof}
We retain one more factor of two in Lemma~\ref{lem:two-transfer}.
Writing $s_2$ for the binary digit sum, factorial valuations give
\[
 v((3k)!/(k!)^3)=3s_2(k)-s_2(3k)\ge s_2(k)
\]
since $3k=k+2k$. For $k>0$, using also
$\binom{y+k-1}{k}=(y/k)\binom{y+k-1}{k-1}$ puts the valuation
of the summand at least at $1+\max(0,s-v(k))$. For odd indices in
$a_{2y-1}$ this gives $s+2$. Its terms at $2k$ correspond exactly
to $3k<y$. Their multipliers satisfy $W(y,k)-3^y\in2k\mathbb Z_2$
by the coefficient bound of Lemma~\ref{lem:two-transfer}.
Since $3^2-1=8$ and each subsequent squaring adds one to the
valuation of the difference from one, $v(3^y-1)=s+2$.
This treats $k=0$. For $k>0$ the difference has valuation at least
\[
 1+\max(0,s-v(k))+\min(1+v(k),s+2)\ge s+2 .
\]
Sum over $k$, apply the estimate at $y=2^rm$ and $3y$, take the
quotient of units and sum the successive differences.
\end{proof}

\begin{theorem}\label{thm:back-exact}
Let $x=2^rm$, with $m$ positive odd and $r\ge1$.
For $1\le j<2^r$ and $\ell(j)=\lfloor\log_2j\rfloor$ one has
\begin{equation}\label{eq:back-one}
 v\left(81^j\frac{a_{x-1-j}}{a_{x-1}}-a_j\right)=r+2-\ell(j).
\end{equation}
For $h\ge1$ with $3h-1<2^r$,
\begin{equation}\label{eq:back-two}
 v\left(R(x-h)-81^{-2h}U_\infty^-(m)
                    \frac{a_{3h-1}}{a_{h-1}}\right)=r+2-\ell(3h-1).
\end{equation}
For fixed $m,h$ and each target in $\mathbb Q_2$, $R(x-h)$
attains that target at most once in this range.
\end{theorem}
\begin{proof}
Put $b_i=81^i a_{x-1-i}/a_{x-1}$ for $-1\le i\le j$.
Thus $b_0=1$ and $b_{-1}=a_x/(81a_{x-1})$.
Write $F(t)=(2t+1)(7t(t+1)+3)$, so $F(-1-t)=-F(t)$.
Multiplying the recurrence at $x-1-i$ by $81^i/a_{x-1}$
and moving its first term to the opposite side gives
\[
 (i+1-x)^3b_{i+1}=F(i-x)b_i-81(i-x)^3b_{i-1}
 \qquad(0\le i<j).
\]
Use $A,P,S,B,\mathcal L$ from Theorem~\ref{thm:dyadic-shift},
working modulo $z^{j+1}$. Put $C=\sum_{i=0}^j b_i z^i$,
$f=C/A$, $u=-x$ and $\mathcal D=S(\theta+u)$.
The degree-zero and degree-one terms of $z^{-u}\mathcal L(z^u C)$
are $u^3$ and $-81u^3b_{-1}z$. All higher terms through $j$ vanish.
Conjugation by $z^u$ in \eqref{eq:dyadic-shift-factor} replaces
$\theta$ by $\theta+u$ even for negative $u$. Since
$\theta B=S^{-1}-1$, we obtain
\[
 \mathcal D^3(f-\exp(uB))
   =u^3\left(A^2\sqrt P(1-81b_{-1}z)-\exp(uB)\right).
\]
Set $b=r-\ell(j)\ge1$. For $1\le i\le j$ the coefficient of $z^i$
in $uB$ has valuation $r+2-v(i)\ge b+2$ by the computation following
\eqref{eq:dyadic-shift-err}. Terms of exponential degree
$t\ge2$ have valuation at least $t(b+2)-(t-1)\ge2b+3$.
Modulo two the product before subtraction reduces to
$(1-z)^{-2}(1+z)(1-z)=1$, since $b_{-1}$ is a unit.
The right member has zero constant term and is divisible by $2^{3r+1}$.
On positive degrees $\mathcal D^{-1}$ multiplies by $S^{-1}$
and then divides coefficient $i$ by $i-x$. Its valuation loss is at
most $\ell(j)$ since $i<2^r$. No division at $i=x$ occurs.
Three applications give $f-\exp(uB)\equiv0\bmod 2^{3b+1}$.
As $3b+1,2b+3\ge b+3$, multiplication by $A$ yields
\[
 b_j-a_j\equiv\sum_{i=1}^j a_{j-i}u[z^i]B\pmod{2^{b+3}}.
\]
Exactly one summand, at $i=2^{\ell(j)}$, has valuation $b+2$.
This proves \eqref{eq:back-one}.

Apply this computation with $(3x,3h-1)$ and $(x,h-1)$.
Writing their errors as $\epsilon_3,\epsilon_1$, with
$\epsilon_1=0$ if $h=1$, gives
\[
 R(x-h)=81^{-2h} U_r^-(m)
 \frac{a_{3h-1}+\epsilon_3}{a_{h-1}+\epsilon_1}.
\]
Subtracting the unperturbed fraction gives numerator
$a_{h-1}\epsilon_3-a_{3h-1}\epsilon_1$ over a unit.
The first term has strictly smaller valuation because
$3h-1\ge2(h-1)+1$. Moreover $\ell(3h-1)\ge1$, so replacing
$U_r^-$ by $U_\infty^-$ in Lemma~\ref{lem:back-limit}
costs strictly more. This proves \eqref{eq:back-two}. The valuation
of the difference between the target and the fixed limiting value
must equal the strictly increasing right side. If that difference
is zero, equality with the target is impossible.
\end{proof}

\subsection{Integral products of dyadic length}
We divide out powers of two before evaluating the transition
product. Set $Y(n)=(a_n,a_{n-1})^{\mathsf t}$ for $n\ge1$ and
$Y(0)=(1,0)^{\mathsf t}$. For $d\ge0$ put $b_d=2^d$,
\[
 T(X)=\frac{1}{(X+1)^3}
 \begin{pmatrix}(2X+1)(7X(X+1)+3)&-81X^3\\(X+1)^3&0\end{pmatrix},
 \quad L_d(X)=T(b_dX+b_d-1)\cdots T(b_dX).
\]
Thus $L_d(t)Y(b_dt)=Y(b_d(t+1))$ for nonnegative integers $t$.
Define
\[
 Q_d(X)=\prod_{j=1}^{b_d}\big(2^{d-v(j)}X+j/2^{v(j)}\big)^3,
 \qquad P_d=Q_dL_d.
\]
Use the coefficient valuation $w$ of Appendix~\ref{app:uniform-orbits},
now over $\mathbb Q_2$, including its extension to fractions.
Put $D_d(X)=\operatorname{diag}(1,81^{b_dX})$ and
$\widehat L_d(X)=D_d(X+1)^{-1}L_d(X)D_d(X)$.
The exponential is given by $\exp(b_dX\log 81)$.
Here $v(\log 81)=4$ by the logarithm series, so these diagonal
matrices and their inverses are integral restricted series.

\begin{theorem}\label{thm:dyadic-products}
For all $d\ge0$, $P_d$ has integral coefficients and $Q_d(2t)$
is a unit for $t\in\mathbb Z_2$. For $d\ge31$,
\[
 w(\widehat L_{d+1}-\widehat L_d)\ge3d-42,\qquad
 w(L_{d+1}-L_d)=d+4 .
\]
\end{theorem}
\begin{proof}
Since $\sum_{j=1}^{2^d}v(j)=2^d-1$, the normalization divides
the raw numerator and denominator by $2^{3(2^d-1)}$. Splitting
the product into consecutive halves gives
\begin{equation}\label{eq:binary-mat-div}
 P_{d+1}=P_d(2X+1)P_d(2X)/8,\qquad
 Q_{d+1}=Q_d(2X+1)Q_d(2X)/8 .
\end{equation}
Every factor of $Q_d$ is odd at even arguments, and $w(Q_d)=0$.

Start with $P_0=(X+1)^3T(X)$ and $Q_0=(X+1)^3$.
For $d=0,\ldots,30$ keep coefficients modulo $2^{1+3(31-d)}$.
For each of the five polynomials $f=\sum_j f_j X^j$ the coefficients
at arguments $2X$ and $2X+1$ are respectively
\[
 2^i f_i,\qquad 2^i\sum_{j\ge i}\binom ji f_j\quad(i\ge0).
\]
Multiply the lists by convolution, adding the two products
for each matrix entry in \eqref{eq:binary-mat-div}. At every step
the residues of all five product lists modulo eight are zero.
Divide each representative coefficient by eight and discard three
bits. This division is exact at the next precision, including for
coefficients represented by zero. The loop in \texttt{table.py}
performs this finite check with extra precision. It keeps all
degrees for the substitution and division. Truncation at degree
$63$ is used only for the separate output at argument $2X$
modulo $2^{64}$. Thus $w(P_d)\ge0$ through $d=31$.

For $d\ge31$ set $N_d(X)=M_2(2^{d-31}X)$ with the matrix of
Lemma~\ref{lem:two-transfer}. Thus $N_d(0)=I$,
$w(N_d-I)\ge d-30$, and $N_d(x)Y(b_dx)=Y(2b_dx)$ for integers $x>0$.
We claim
\begin{equation}\label{eq:dyadic-intertwine}
 L_{d+1}(X)N_d(X)=N_d(X+1)L_d(X).
\end{equation}
At every such $x$, both sides send $Y(b_dx)$ to $Y(2b_d(x+1))$.
Clear denominators in their difference. If a resulting row were
nonzero, divide out the lowest power of $X$ present in the row.
Evaluate at $2^j$ and $3\cdot2^j$ and let $j$ tend to infinity.
By Lemma~\ref{lem:two-transfer} the two limiting columns have
determinant $8\bmod16$. A nonzero constant row cannot kill both.
This proves the identity. The inverse of $N_d$ is integral by the
geometric series in $I-N_d$. Since translation preserves integrality,
\[
 w(P_{d+1})=w(L_{d+1})\ge w(L_d)=w(P_d).
\]
Here multiplication by $Q_d$ preserves $w$ entry by entry.
This proves integrality at every scale.

Use the matrix $J$ in Lemma~\ref{lem:orbit-transfer}. Multiplying
$T(X)=81JT(-X-1)^{-1}J^{-1}$ in order gives
$L_d(X)=81^{b_d}J L_d(-1-X)^{-1}J^{-1}$.
We deduce
\begin{equation}\label{eq:dyad-mirror}
 N_d(X)=81^{b_dX}J N_d(-X)J^{-1}.
\end{equation}
Indeed let $\widetilde N_d$ be the right side. At $-1-X$,
\eqref{eq:dyadic-intertwine} gives
\[
 L_{d+1}(-1-X)^{-1}N_d(-X)=
 N_d(-1-X)L_d(-1-X)^{-1}.
\]
Conjugating and using $b_{d+1}=2b_d$ proves the connection for
$\widetilde N_d$. Its value at zero is $I$. Thus the difference
of the two solutions kills $Y(0)$ at zero, and its value at
$x+1$ kills $Y(b_d(x+1))$ whenever its value at $x$ kills $Y(b_dx)$,
by the connection. The same two limiting columns give
\eqref{eq:dyad-mirror}.

The first row of $M_*(X)-I$ in Lemma~\ref{lem:two-transfer} has
zero coefficients below degree three and coefficient valuations
at least $-24$. As $N_d(X)=M_*(2^{d-6}X)$, its first row differs
from $(1,0)$ to order at least $3(d-6)-24=3d-42$.
Under $J(\cdot)J^{-1}$ a first row $(a,b)$ supplies the second
row $(b/81,a)$. Therefore \eqref{eq:dyad-mirror} gives
$w(N_d-D_d)\ge3d-42$. Now
$D_{d+1}=D_d^2$, so
$C_d=D_{d+1}^{-1}N_dD_d$ differs from $I$ to that order. Substitution
into the connection yields
\[
 \widehat L_{d+1}C_d=C_d(X+1)\widehat L_d,
\]
giving the first bound by subtraction, since all factors are integral.
Similarly $w(N_d-I)\ge\min(d+4,3d-42)=d+4$, and the original
connection gives $w(L_{d+1}-L_d)\ge d+4$.
Taking determinants telescopes to
$\det L_d=81^{b_d}X^3/(X+1)^3$. The difference of the determinants
has valuation $v(81^{b_d}-1)=d+4$. Any strictly better entrywise
estimate would give a strictly better determinant estimate by
bilinearity in the columns. This proves equality.
\end{proof}

\begin{corollary}\label{cor:dyadic-products}
For odd positive $m$ and $r\ge31$,
\[
 v(U_{r+1}^-(m)-U_r^-(m))=
 v(U_\infty^-(m)-U_r^-(m))=r+5 .
\]
\end{corollary}
\begin{proof}
Apply $N_r$ at $m,3m$. The second coordinates give
$U_{r+1}^-(m)\equiv81^{2^{r+1}m}U_r^-(m)\bmod 2^{3r-42}$.
The scalar differs from one to order $r+5<3r-42$.
The increments have strictly increasing valuations, so the first
also gives the valuation of their sum.
\end{proof}

\subsection{Evaluation at a given precision}
Fix the bit precision $K$. Store $P_d(2X)$ and $Q_d(2X)$ in degrees
less than $K$ modulo $2^K$. Indeed each coefficient of degree $i$
contains $2^i$. For $d\ge\max(31,K-4)$ all further $L_d$ agree
at even arguments to this precision, by Theorem~\ref{thm:dyadic-products}
and oddness of the denominators. For the computations below the
table instead goes all the way to $d=83$, with $K=64$ and initial
precision $64+3\cdot83=313$. The largest retained degree was $20$.
Read the bits of $n$ from the top. Before processing a set bit at
$d$, the index so far is $2^{d+1}t$ with $t=\lfloor n/2^{d+1}\rfloor$.
Multiplication by $L_d(2t)$ advances it by $2^d$. Starting from
$Y(0)$ this computes both coordinates. One may accumulate the
odd denominators and invert just once.

A separate calculation builds short initial lists. With
$\rho_j=a_j/a_{j-1}$ for $j\ge1$ and auxiliary $\rho_0=1$, compute for $j\ge1$
\[
 W_j=(2j-1)(7j(j-1)+3)-81(j-1)^3/\rho_{j-1},\quad
 \rho_j=\frac{W_j/2^{3v(j)}}{(j/2^{v(j)})^3},\quad
 a_j=\prod_{l=1}^j\rho_l .
\]
The coefficient of $1/\rho_0$ vanishes. Starting with $b$ working
bits, each $\rho_j$ has at least $b-3v(j)$ valid bits. In fact
multiplication by $(j-1)^3$ restores the preceding precision loss
before the exact division. An odd inverse is computed by
$u\mapsto u(2-zu)$ for input $z$, starting at $u=z$.
The error $1-zu$ starts at order at least three and is squared
at every step. Products up to $j$ retain $b-3\ell(j)$ bits.

\begin{theorem}\label{thm:both-ends}
Suppose $1\le m,h<2^{24}$, $m$ odd, $r\ge0$. Neither
$n=2^rm+h$ nor $n=2^rm-h$ satisfies $D(n)=0$ when $n>1$.
\end{theorem}
\begin{proof}
For $r<82$ we have $n<2^{107}$ and apply
Theorem~\textup{III.3.2}. Otherwise
$\ell(3h)\le25$, so both \eqref{eq:dyadic-shift-ratio} and
\eqref{eq:back-two} have right side at least $59$.
By Corollary~\ref{cor:dyadic-unique-height} and
Lemma~\ref{lem:back-limit}, the upper ratios at height 57 agree
with the limits modulo $2^{53}$. Equality would therefore require
matching keys in a row of the following table, all taken modulo $2^{53}$.
\[
\begin{array}{c|cc}
 &\text{upper key at }m&\text{lower key at }h\\ \hline
 +&R(2^{57}m)&a_h/a_{3h}\\
 -&U^-_{57}(m)&81^{2h}a_{h-1}/a_{3h-1}
\end{array}
\]
To form the upper list compute $Y(2^{57}t)$ for all odd
$t<3\cdot2^{24}$ by the descending bit rule, using the same
intermediate column for all extensions of a prefix. The highest
position used is $57+25=82$. Compute the lower list by the
$\rho_j$ recursion with $b=128$, giving $128-3\cdot25=53$ bits.

For each sign sort the union with its two origin tags, reading the
53 bits of a key from least to most significant. Keys with the
same first $q$ bits form an interval. If the interval contains both
tags there is a neighboring pair with opposite tags. Thus testing
only such neighbors gives the maximum of the orders of all cross
differences, capped at 53. The calculation in \texttt{ends.cpp}
gives the following counts, maxima and maximizing pairs.
\[
\begin{array}{c|r|r|rr}
 &\text{neighbors}&\text{maximum}&m&h\\\hline
 +&11175248&51&8004131&12771871\\
 -&11177841&50&9340645&6062203
\end{array}
\]
For instance the positive pair gives keys $8151056484453697$ and
$5899256670768449$, differing by $2^{51}$. The negative pair gives
$4425611760588233$ and $3299711853745609$, differing by $2^{50}$.
Both maxima are below 53, excluding all
$2\cdot 2^{23}(2^{24}-1)$ signed pairs.
\end{proof}

\subsection{The odd part}
For $0\le x<2^k$ put $C_k(x)=a_x/a_{\lfloor x/2\rfloor}\bmod 2^k$.
Putting $t=N\bmod 2^k$ and $b=\lfloor N/2^k\rfloor$ in
\eqref{eq:dyadic-dwork} and dividing by an odd coefficient gives
\[
 a_N\equiv C_k(N\bmod 2^k)a_{\lfloor N/2\rfloor}\pmod{2^k}.
\]
Iterating gives a product over successive shifts, with $C_k(0)=1$.
\begin{theorem}\label{thm:odd32}
For every odd $1\le m<2^{32}$ one has $v(U_\infty(m)-1)\le33$.
Equality occurs only at $m=2589594743$. The only positive solution
of $D(n)=0$ with odd part in this range is $n=1$.
\end{theorem}
\begin{proof}
At height four the error from the limit has valuation $16$
by Corollary~\ref{cor:dyadic-unique-height}. Hence form the list
of $m$ with $a_{48m}\equiv a_{16m}\bmod2^{16}$.
For the device calculation precompute
\[
 V(t)=\prod_{j=0}^3 C_{16}(\lfloor t/2^j\rfloor\bmod2^{16})
 \pmod{2^{16}}\qquad(0\le t<2^{19}).
\]
Only $16+3$ low bits occur. For $N=16m,48m$ multiply
$V(\lfloor N/2^{4i}\rfloor\bmod 2^{19})$ for $0\le i<10$.
These forty shifts suffice since $48m<2^{38}$. The initial list
uses $b=64$, retaining $64-3\cdot15=19$ bits.
Enumerate $m=1+2(2^{24}j+i)$ with
$0\le j<128$ and $0\le i<2^{24}$.

For an independent traversal on the host start with the $2^{12}$
prefixes $x$ of length 12, allowing initial zeros. Keep
$(a_x,a_{3x},a_{3x+1},a_{3x+2})$ modulo $2^{16}$.
On appending $e\in\{0,1\}$ the first coordinate has parent $a_x$,
and the other three have parents
$a_{3x+\lfloor(3e+i)/2\rfloor}$ for $i=0,1,2$. Multiply each
parent by $C_{16}$ at the low 16 bits of the new index.
Branch freely on 19 further bits and append a final one,
then append four zeros to the two needed indices.
This uses a separately computed list with $b=96$.

Both traversals give the same $261849$ entries, ranging from
$9949$ to $4294946947$. At height 16 the error has valuation
$52$. Compute $a_{3\cdot2^{16}m}-a_{2^{16}m}$ modulo $2^{64}$
for these entries by Theorem~\ref{thm:dyadic-products}.
All orders are less than 52. Grouping them gives
\[
\begin{array}{c|rrrrrr}
 v&16&17&18&19&20&21\\
 \#&130895&65820&32419&16418&8092&4193\\ \hline
 v&22&23&24&25&26&27\\
 \#&2057&967&506&233&124&67\\ \hline
 v&28&29&30&31&32&33\\
 \#&19&24&8&5&1&1
\end{array}
\]
The last two entries occur at $933279755$ and $2589594743$,
respectively. The initial omissions have order below 16, so
this proves the bound and the equality assertion. A zero of
$D(2^im)$ now requires $3i+4\le33$, hence $i\le9$.
Then $2^im<2^{41}$ and Theorem~\textup{III.3.2}
applies.
\end{proof}

\subsection{Further exclusions by the binary expansion}
\begin{theorem}\label{thm:weight-nine}
Every $n>1$ with $D(n)=0$ has at least ten ones in binary,
in at least five maximal runs of ones.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:seven-ones} there are three tests left for this
assertion. For exactly eight or nine ones use the initial height
$i=v(n)$ followed by $s=7,8$ positive differences between successive
bit positions. For exactly four runs of ones use $i$ followed by
$s=7$ successive positive lengths of alternating runs, beginning
and ending with ones. Set $H_k=\lceil(k-4)/3\rceil$ and let
$c_k=k$ in the first two tests and $c_k=k+1$ in the last.
At even precision $k\ge6$, cap $i$ at $H_k$ and the remaining
coordinates at $c_k$. The proof of Theorem~\ref{thm:seven-ones}
uses the same truncation for any number of differences.
For the last test use Lemma~\ref{lem:run-cap}. In each case
the ratio modulo $2^k$ is unchanged.

Start with $(H_6+1)c_6^s$ tuples. In a transition to $k+2$
retain each coordinate strictly below its cap and replace a
coordinate equal to its cap by each integer from the old to the
new cap inclusive. Take the Cartesian product. Discard tuples
with all coordinates strictly below their caps. Each represents
a single integer $1<n<2^{1+H_k+s c_k}<2^{600}$ for $k\le48$,
already excluded by Theorem~\textup{III.3.2}.
For each other tuple use the capped integer $N$ and retain the
tuple precisely when $a_{3N}\equiv a_N\bmod2^k$. Every possible
solution therefore survives at each stage at which the test is run.

For $k\le22$ use $C_k$, obtained by reducing the table of $C_{22}$
by \eqref{eq:dyadic-dwork}. Computing the latter with $b=128$
retains $128-3\cdot21=65$ bits in the coefficient products.
For larger $k$ put $t=65-k$ and $x=N\bmod2^{64}$. The first $t$
windows for $N$ agree with those for $x$, because the last of
them ends at position $t+k-2=63$. Hence
\[
 a_N\equiv a_x\,a_{\lfloor x/2^t\rfloor}^{-1}
                   a_{\lfloor N/2^t\rfloor}\pmod{2^k}.
\]
Apply this repeatedly until the remaining argument fits in 64
bits, then use its coefficient. Evaluate the short coefficients
by the bit products above. Use the same procedure with $3N$.
The programs store the full representatives before taking windows.

Here are the surviving counts after each precision. A dash means
that the test has already stopped. The numbers generated and discarded
as singletons are also recorded in the computation files.
\[
\begin{array}{r|rrr@{\qquad}r|rrr}
 k & 8 & 9 & \text{runs} & k & 8 & 9 & \text{runs} \\\hline
6&60554&371669&189868&28&13642&72465&1742\\
8&141472&1228283&392999&30&3890&26606&541\\
10&150568&1783048&406246&32&1152&11343&178\\
12&181855&2508182&430255&34&353&3751&70\\
14&198163&2742673&361993&36&175&1407&25\\
16&169716&2156116&214444&38&38&366&7\\
18&181155&1743408&117397&40&16&91&1\\
20&158310&1209889&55192&42&2&23&0\\
22&107571&692119&22747&44&0&9&-\\
24&63156&353914&11596&46&-&2&-\\
26&42112&184440&5913&48&-&0&-\\
\end{array}
\]
At $44,48,42$ bits respectively the lists are empty. This exhausts
the three tests independently of the original lengths and gaps.
\end{proof}

\subsection{All odd parts below \texorpdfstring{$2^{36}$}{2 to the power 36}}
\begin{theorem}\label{thm:odd36}
For every odd $1\le m<2^{36}$ one has $v_2(U_\infty(m)-1)\le40$.
The maximum is attained exactly at $4467203111$ and $11653667317$.
In this entire range of odd parts the only positive solution is $n=1$.
\end{theorem}
\begin{proof}
Use the height-four test of Theorem~\ref{thm:odd32}. The discrepancy
from the limit has valuation $16$, so failure of the test gives a
valuation strictly below $16$. To treat the entire range, enumerate
\[
        m=1+2(2^{24}j+i),\qquad 0\le j<2048,\quad 0\le i<2^{24}.
\]
Division with remainder of $(m-1)/2$ by $2^{24}$ proves that this
enumeration has neither duplicates nor omissions. In the device
calculation replace the ten factors $V$ in that proof by eleven
for both $16m$ and $48m$, since $48m<2^{42}$ and $44$ shifts
suffice. Each omitted factor is $C_{16}(0)=1$.

For a second enumeration on the host, start with every $16$-bit
prefix $x$, including leading zeros. Build $a_j$ for
$0\le j<3\cdot2^{16}$ in increasing order by the product recurrence
modulo $2^{16}$. This supplies all four coordinates at $x$.
Use the two children described in Theorem~\ref{thm:odd32} for
nineteen free bits, followed by a compulsory one. In this last
step the parents for the two indices $2x+1,6x+3$ are $x,3x+1$,
where $x$ now denotes the extended prefix. Appending four zeros
at a resulting index $y$ multiplies by
\[
              \prod_{i=1}^4 C_{16}(2^i y\bmod 2^{16}).
\]
Compare the two residues for equality. The two traversals give
the same sorted list of $4194122$ surviving odd parts, from $9949$
to $68719456387$. For the host table the separate product routine
also checks $a_j\equiv C_{16}(j)a_{\lfloor j/2\rfloor}\bmod2^{16}$
at each of the $65536$ entries.

\par\vspace{0pt plus 2\baselineskip}
At height $16$ compute $a_{3\cdot2^{16}m}-a_{2^{16}m}$ modulo
$2^{64}$ by Theorem~\ref{thm:dyadic-products}. Its valuation is
that of the corresponding ratio minus one, since the denominator
is odd. The error relative to the limiting ratio has valuation
$3\cdot16+4=52$, strictly above every observed order. The complete
frequency table on the retained list is
\[
\begin{array}{c|rrrrr}
 v_2&16&17&18&19&20\\
 \#&2098046&1048280&523579&261723&130836\\\hline
 v_2&21&22&23&24&25\\
 \#&65854&33099&16354&8179&4113\\\hline
 v_2&26&27&28&29&30\\
 \#&2082&950&512&241&143\\\hline
 v_2&31&32&33&34&35\\
 \#&67&43&13&3&2\\\hline
 v_2&36&37&38&39&40\\
 \#&0&1&0&0&2
\end{array}
\]
The last cell gives the two stated values of $m$.
Corollary~\ref{cor:dyadic-unique-height} requires $3i+4\le40$
for $D(2^i m)=0$. Thus $i\le12$ and $2^im<2^{48}$.
Theorem~\textup{III.3.2} finishes the exclusion.
\end{proof}

\subsection{Doubling the range of odd parts}
\begin{theorem}\label{thm:odd37}
For every odd $1\le m<2^{37}$ the valuation $v_2(U_\infty(m)-1)$
is at most $40$. Equality occurs exactly at $4467203111$ and
$11653667317$. For all $i\ge0$ in this range of $m$, the equality
$D(2^im)=0$ holds only at $(i,m)=(0,1)$.
\end{theorem}
\begin{proof}
Use the reduction of Theorem~\ref{thm:odd32}. The height-four
ratio differs from its limit by an element of order $16$. All
coefficients are odd. Hence
\[
 v_2(U_\infty(m)-1)\ge16
 \quad\Longleftrightarrow\quad a_{48m}\equiv a_{16m}\pmod{2^{16}}.
\]
For the finite computation take $m=1+2(2^{24}j+b)$ with
$0\le j<4096$, $0\le b<2^{24}$. These are all $2^{36}$ odd parts
once, by division with remainder. For $y=16m,48m$ the product routine
uses eleven groups. More explicitly define
\[
 V(t)=\prod_{h=0}^3 C_{16}(\lfloor t/2^h\rfloor\bmod 2^{16}).
\]
To compute $V$ one needs only $t\bmod2^{19}$. Evaluate
$\prod_{u=0}^{10}V(\lfloor y/2^{4u}\rfloor\bmod2^{19})$
modulo $2^{16}$. The exponents $4u+h$ run through $0,\ldots,43$
and $y<2^{43}$, so the product recurrence has no further nontrivial
factors to insert. Here and below a terminal factor is exactly one.

A second enumeration starts with all $2^{16}$ prefixes, appends
twenty free bits and ends with a one. At a prefix $x$ use the four
coordinates of Theorem~\ref{thm:odd36}. In passing to $2x$, the
parents of $6x,6x+1,6x+2$ are $3x,3x,3x+1$. For $2x+1$ they are
$3x+1,3x+2,3x+2$. These six floors prove the recursion at every
free bit. At the compulsory bit only $x,3x+1$ are needed. Append
four zeros to both resulting indices as before.

Both lists have $8397283$ entries, from $9949$ to $137438933123$.
Their sorted little-endian files have the same SHA-256 digest.
The direct product evaluator separately checks all $65536$ input
table entries. At height $16$ it evaluates the difference
$a_{3\cdot2^{16}m}-a_{2^{16}m}$ modulo $2^{64}$ for each retained
$m$. The resulting distribution is
\[
\begin{array}{c|rrrrr}
 v_2&16&17&18&19&20\\
 \#&4198727&2099160&1049294&525386&261937\\\hline
 v_2&21&22&23&24&25\\
 \#&131724&65913&32503&16341&8232\\\hline
 v_2&26&27&28&29&30\\
 \#&4077&1964&1005&493&266\\\hline
 v_2&31&32&33&34&35\\
 \#&133&77&37&6&4\\\hline
 v_2&36&37&38&39&40\\
 \#&1&1&0&0&2
\end{array}
\]
The two maximal entries have the odd parts in the statement.
As $40<52=3\cdot16+4<64$, the table gives the orders of the
limiting differences, without ambiguity from either truncation.
By Corollary~\ref{cor:dyadic-unique-height} an equality would require
$3i+4\le40$, whence $i\le12$ and $2^im<2^{49}$.
Theorem~\textup{III.3.2} covers every such index.
\end{proof}

The three reproducible steps in \texttt{checks/odd37/} are
\texttt{scan.cu} on an NVIDIA GeForce RTX 3050 6GB Laptop GPU
(CUDA 12.9), \texttt{traverse.cpp} and \texttt{refine.cpp} on the
CPU. The logs give the common digest, intermediate counts and
every order at least $32$. The two traversals use different
directions of evaluation and the same underlying congruence.

\section*{Code and reproducibility}
The R10 computational supplement is identified by
\href{https://doi.org/10.5281/zenodo.25673406}{doi:10.5281/zenodo.25673406}
\cite{R10Code}. For this article, the directory
\texttt{Paper-V/checks/} contains the local residue-law and shift checks, dyadic and ternary searches, and the extended odd-part computation in \texttt{checks/odd37/}.
The paths to the revision files below are relative to that directory
(unless the \texttt{checks/} prefix is explicitly given).
The README and SHA-256 manifest describe the inputs and replay scope.

The historical version 1 programs and outputs remain in the earlier
Zenodo deposit at\par\noindent\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The older files for this part are in \texttt{ternary\_equality/} of that archive.
References to original computations retain their original paths; the
R10 supplement does not replace or redistribute the historical archive.

\begingroup\raggedright The finite identities and starting heights in
Section~\ref{sec:dyadic-all} are reproduced by
\texttt{mark.py}, \texttt{face.cpp} and \texttt{base.cpp}.
The separate program \texttt{odd\_parts.cpp} gives the counts in
Corollary~\ref{cor:oddparts}. The program
\texttt{verify\_dig\_families.py} checks the binary examples and the
table of admissible weights. The checks for arbitrary shifts are in
\texttt{verify\_shifted.py}. The finite parts of the two-block,
adjacent-coefficient and binary weight arguments are in
\texttt{two\_blocks.cpp}, \texttt{consecutive.py},
\texttt{weights.cpp} and \texttt{refine.cpp}.
The two stages of Theorem~\ref{thm:seven-ones} use
\texttt{seven.cpp} and \texttt{seven\_end.cpp}, respectively.\par\endgroup

The numerical product exclusions in Theorem~\ref{thm:two-sided-exclusion}
use \texttt{ternary\_pairs.cpp}. A second implementation,
\texttt{independent\_pairs.cpp}, uses the integral recurrence for
$(n!)^3a_n$ and a different modulus. Each compares sorted lists
of residues, testing the full ranges without enumerating every pair.
The script \texttt{verify\_shifts.py} checks the defining sums
against the recurrence, $296$ valuations at neighbours,
$258349$ digit interactions, $1055$ reflections, $10448$ shifted
expansions and $8280$ progression valuations. The $497$ sampled
ties in the last test lie outside the valuation formula.
The logs and build commands are included. The sample checks of
general identities are independent of their proofs.

The additional scripts in \texttt{checks/} include
\texttt{verify\_binary\_transfer.py}, which checks the coefficient
reduction through degree $65$, $13666$ digit identities, $1024$
preceding-coefficient congruences, ten determinants and $1425$
shifted columns. The CUDA run under \texttt{checks/transfer/}
includes the indices $X+h,3(X+h)$ for $X=3^s m\le7000$,
$3\le s\le8$, $3\nmid m$ and $h=-1,0,1$.
The $1468$ distinct scalar residues modulo $3^{30}$ agree with
the exact recurrence, and the latter verifies $508$ neighbouring
valuations under \eqref{eq:neighbour-threshold}.

The scripts \texttt{r5\_auto\_checks.py},
\texttt{check\_local\_laws.py} and \texttt{orbit\_checks.py}
test the transfer, the local groups and the exceptional minors.
They provide numerical checks only. The proof of the quantitative
distribution result in Section~\ref{sec:rotation-law} involves
no computational assumption. In \texttt{dyadic/},
\texttt{audit.py} checks the two maximizing pairs and verifies
\eqref{eq:back-one} at $20360$ inputs. The signed tests use \texttt{signed\_blocks.py},
\texttt{signed\_sieve.py} and \texttt{wolstenholme.py}.
For Appendix~\ref{app:twosided}, the directory \texttt{dyadic/}
contains the polynomial construction, the two implementations of
the odd-part search and the exact refinements. The CUDA scan in
\texttt{odd.cu} ran on an NVIDIA GeForce RTX 3050 6GB Laptop GPU
with CUDA 12.9. The CPU traversal in \texttt{tree.cpp} gave the
same SHA-256 digest for the entire sorted list of survivors.
The program \texttt{odd\_verify.cpp} evaluates the survivors,
\texttt{ends.cpp} sorts the two signed lists and
\texttt{classes.cpp} implements the successive refinements.
The finite exclusions use the exhaustive calculations in their
specified ranges. Sample comparisons alone would not suffice.
All these additions belong to the revision supplement.

For Theorem~\ref{thm:odd36}, \texttt{odd/scan.cu} ran on an NVIDIA
GeForce RTX 3050 6GB Laptop GPU with CUDA 12.9. Its sorted output
and that of \texttt{odd/traverse.cpp} have identical SHA-256 digests
on little-endian unsigned eight-byte entries, recorded in the
respective logs. The valuations use \texttt{odd/refine.cpp}.
\paragraph{Extended odd-part scan.} The computation for Theorem~\ref{thm:odd37} is in
\texttt{checks/odd37/}. The device code is \texttt{scan.cu}.
The CPU uses \texttt{traverse.cpp} and \texttt{refine.cpp}.
The script \texttt{verify37.py} checks the logs. Its inputs are in
\texttt{checks/dyadic/}. The large sorted
binary lists are regenerated, not distributed; the verifier checks
the archived logs and the hashes of generated lists when present.
These computations belong to the R10 supplement at the DOI above.

\section*{Provenance statement}
ChatGPT and Codex assisted with the mathematical arguments,
verification programs and exposition. Claude assisted with
an independent verification pass in December 2026, the second
implementation of the original finite checks and the Lucas
calculation. The division of the original manuscript, the
quantitative character estimate and the argument for moving
intervals were developed with assistance from ChatGPT and Codex.
The finite computations have the scope specified in their
proofs. No formal verification of the manuscript is claimed.
Conjecture~\ref{dig:conj:ternary-unique} remains open.

\end{document}